\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=25mm,bottom=25mm,left=28mm,right=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,graphicx,microtype,enumitem,xcolor}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{bracketrightBigg}{005D}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracerightBig}{007D}
  \pdfglyphtounicode{bracerightbigg}{007D}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{radicalbigg}{221A}
  \pdfglyphtounicode{radicalBigg}{221A}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracketlefttp}{23A1}
  \pdfglyphtounicode{bracketleftbt}{23A3}
  \pdfglyphtounicode{bracketrighttp}{23A4}
  \pdfglyphtounicode{bracketrightbt}{23A6}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{hatwide}{005E}
\fi

\DeclareMicrotypeSet[expansion]{romantext}{encoding={T1}}
\UseMicrotypeSet[expansion]{romantext}
\definecolor{refblue}{RGB}{20,76,130}
\usepackage[colorlinks,linkcolor=refblue,citecolor=refblue,urlcolor=refblue,bookmarksopen]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\arabic*)},ref=(\arabic*)}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\EE}{\mathbb E}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\partproof}[1]{\par\noindent\textbf{#1}\enspace}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\sa}{\operatorname{sa}}
\newcommand{\bX}{\mathcal X}
\newcommand{\bZ}{\mathcal Z}
\newcommand{\iu}{\mathrm i}
\newcommand{\sto}{\rightsquigarrow}
\hypersetup{pdftitle={Invariant graphs, sharp regularity and first passage in directed fast-slow networks},pdfauthor={Haibo Lu}}
\begin{document}
\title[Invariant graphs in directed fast--slow networks]{Invariant graphs, sharp regularity and first passage in directed fast--slow networks}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{abstract}
For finite directed fast--slow networks with contracting fast blocks on a common invariant product, we characterize interaction bounds guaranteeing a continuous invariant graph over the slow torus for every admissible field. Each strongly connected component must admit a rate in its prescribed interval, possibly a singleton. Comparing endpoints along directed paths characterizes guaranteed Lipschitz regularity and yields $C^1$ graphs. We determine sharp moduli and vertical decay rates. For bounded diagonal fast losses, uniformly bounded solutions of two matrix inequalities characterize the joint guarantee of uniform Lipschitz bounds and uniform proportional exponential attraction in maximum norm. With local interactions and bounded degrees, comparison row sums, dimensions and radii, this condition gives sharp spatial decay $C\exp(-c k^{1/3})$ at distance $k$. In one transport family, tracking and graph existence can each hold without the other. We compute late crossing times and velocities for prescribed shrinking phases under root splitting or vanishing feedback weights.
\end{abstract}

\maketitle
\section*{Introduction}

A slowly varying input to a chain of stable filters can travel a long time before it returns to its source. When does the resulting feedback preclude an invariant graph expressing the fast variables as functions of the current slow variables? For a fixed smooth system with a compact normally attracting critical manifold given as a graph, persistence gives a nearby graph for sufficiently small time-scale ratio $\eps$~\cite{Fenichel}. The allowable range of $\eps$ can shrink as the network grows. Even a fixed frozen spectral gap permits long transients, as in the large Jordan blocks in~\cite[(3)--(6)]{NM}. The relation of network structure to nonnormality and reactivity is studied in~\cite{Duan}. The question here is what one can decide from bounds on individual interactions.

For finite networks we give a necessary and sufficient test for those bounds to guarantee a continuous invariant graph over the prescribed slow variables. The variables may interact in both directions, and the graph is global over a product of tori. We impose the contraction and interaction bounds on a common invariant product. The test treats each strongly connected component of the directed graph of possible influences separately. The optimal regularity depends on entire paths of components. We also construct analytic networks in which loss of the graph is equivalent to a finite first passage of a phase through zero for specified initial data. The network size can tend to infinity so that every finite system in the sequence has such a passage and the limiting rescaled phase stays positive for all time.

\subsection*{The rate intervals and what they decide}
We use fast time and measure the fast displacement from a given reference graph. In each fast block the field contracts in its own variable. A matrix $-D$ with nonnegative off-diagonal entries and negative spectral abscissa bounds the growth of fast differences with the slow variables held fixed. The fast field at zero displacement is bounded in block lengths by $\eps f$. These data specify an invariant product of radii $\eps D^{-1}f$. On this product let $A$ bound the backward growth of slow differences, and $U,V$ the influence of fast on slow and slow on fast, respectively. In Definition~\ref{def:class} we allow the last influence to grow with the fast displacement. Thus even for uniformly bounded local coefficients the entries of $V$ can reflect forcing received from distant sites.

In a component containing both kinds of variables, restrict all four matrices to that component. Its admissible rates are the $y$ for which
\[
 \rho\big(A+U(D-yI)^{-1}V\big)\le y,\qquad
 0<y<-\sa(-D),
\]
where $\rho$ is the spectral radius and $\sa$ the spectral abscissa. When nonempty these rates form a closed interval $[a,b]$. In a purely slow component use $[\rho(A),\infty)$, and in a purely fast component use $[0,-\sa(-D)]$.

Theorem~\ref{thm:exist} says that an invariant graph is guaranteed exactly when every interval is nonempty. Each mixed interval can be a single point and the intervals can be disjoint. The graph consists of all states admitting a past in the product and attracts exponentially at each fixed network size. We measure attraction vertically, at the instantaneous slow coordinates of the orbit. If one interval is empty, we realize the obstruction with scalar analytic equations having no continuous invariant graph anywhere over these slow variables. An individual field with smaller effective interactions may still have a graph.

Under this existence condition, the bounds guarantee a Lipschitz graph exactly when $a_i<b_j$ for each pair of distinct components with a directed path from $i$ to $j$ (Theorem~\ref{thm:lip}). In this case every graph is $C^1$. We obtain the least matrix of slope bounds and a sharp matrix exponential for the propagation of vertical errors. The sharpness assertions allow one coordinate per slow block and two per fast block.

With weaker separation, an incoming rate on a path is projected onto each successive interval. A decrease of the rate from $\eta$ to $\eta'$ costs a factor $\eta'/\eta$ in the H\"older exponent. The minimum product gives the supremal guaranteed exponent (Theorem~\ref{thm:power}). Several losses can accumulate even if the worst ratio between any two components suggests a larger exponent. At the supremum we compute the exact power of $\log(1/\delta)$ in the worst modulus for phase distance $\delta$. This power can have either sign. Thus the test decides whether the endpoint exponent itself is attained. The same rule gives the sharp modulus from each slow input to each fast output, even for simultaneous changes on different scales (Corollary~\ref{cor:blockmod}).

A second use of this path calculation gives the worst remaining effect of an arbitrary initial fast state in the product. At each fast site the sharp order of the distance from the graph after time $s$ is $s^d e^{-\lambda s}$ with $\lambda>0$ and a possibly nonintegral $d$ (Theorem~\ref{thm:forget}). The same analytic system attains both orders, even when the graph is evaluated at a phase known only up to a prescribed error.

\subsection*{Comparison with graph and reduction theorems}
For skew products over an invertible base, uniform contraction along the fibers gives invariant graphs in the usual compact setting~\cite{Stark}. The trade between growth in the base and contraction in the fibers occurs, for example, in the H\"older estimates of~\cite[Lemma~6.13]{Chen}. In problems with feedback a spectral splitting and a strict gap often yield a graph. Examples include the self-adjoint gap exceeding twice the Lipschitz constant in~\cite[Theorem~2.1]{Zelik}, the weighted estimates for neutral delay equations in~\cite[Theorem~4.4]{Anidel}, and the small Lipschitz remainder relative to a spectral splitting in~\cite[Theorem~18]{BuHa}. For a non-self-adjoint parabolic system, Kostianko and Zelik~\cite[Theorem~1.1]{KZ} give a strict gap condition for an inertial manifold over two copies of the first $n$ modes. Under strict violation they construct a linear perturbation for which a rotating trajectory contradicts injectivity of that projection~\cite[Proposition~4.4 and Remark~4.5]{KZ}.

For dissipative twist maps Sorrentino and Wang~\cite[Theorem~1]{SW} construct perturbations arbitrarily small in $C^{1-\eta}$, for small $\eta>0$, that destroy all continuous invariant graphs. Theorem~\ref{thm:exist} concerns the prescribed projection onto all slow variables. It includes singleton intervals on the existence side. For each failing set of bounds we construct a nonlinear flow in which two distinct points on a putative graph must project to the same slow state.

In the scalar twist map of Huang, Li and Wang~\cite[(4), Theorem~1]{HLW}, the same $1$-periodic $C^1$ perturbation $\phi$ enters both coordinates. For $0<\lambda<1$ and every drift, it follows from Kong, Massetti and Wang~\cite[Theorem~A, (5) and \S2.2]{KMW} that the unique continuous invariant graph is $C^1$ whenever $\norm{\phi}_{C^1}\le(1-\sqrt\lambda)^2$. Indeed, take dimension and regularity index one, $\Lambda_1=\Lambda_2=\lambda$, $\phi_1=\phi_2=\phi$ and $L=1-\sqrt\lambda$. Then $M=\lambda$ and $\Lambda_1\phi_2-M\phi_1=0$. The first inequality reduces to the stated bound and the second to $0\le0$. Both papers use $\norm{\phi}_{C^1}=\max\{\norm{\phi}_\infty,\norm{\phi'}_\infty\}$. Thus the $C^1$ conclusion rules out the nondifferentiable graph claimed at equality in~\cite[Theorem~2]{HLW}.

For finite networks with nonempty intervals, Theorem~\ref{thm:lip} distinguishes two kinds of equality. A singleton $a_i=b_i$ within a mixed component is compatible with the $C^1$ guarantee under strict ordering between distinct reachable components. If $a_i=b_j$ along a directed path from $i$ to $j\ne i$, some admissible analytic system has a graph that fails to be Lipschitz. Logarithms also occur in resonant parametrizations near a fixed point of an analytic map with semisimple linear part~\cite[Theorem~1.1]{KdlL}. The logarithmic powers here describe increments of the graph itself over the prescribed phases.

We compare two pasts with the slow phases prescribed at the terminal time. The positive matrix Riccati equation that arises on a component belongs to the theory of $M$-matrices~\cite[Theorems~2 and~6]{Guo}. It supplies the two rates $a,b$. At $a=b$ a strict exponential estimate for the variation of the slope is unavailable. We use the nonnegative errors in the length inequalities for variational solutions to prove uniqueness at this rate. For the converse we arrange that all slow phases reach a common equilibrium projection at the same time. An integral inequality on the tail of a hypothetical positive orbit would imply an admissible rate. For sharp regularity we must keep both ends of a long but finite history. After exponential weighting, the positive comparison on one component is a transport equation with an internal Markov chain. At a singleton interval this transport has zero mean velocity, which changes the order of the influence of the far boundary. A realization by planar rotations attains the resulting powers and logarithms.

The distinction between a fixed system and estimates uniform in size is important even for strongly dissipative fast dynamics. In directed consensus, for instance, the reduction in~\cite[Theorems~1 and~2]{Mag} allows network-dependent constants. For adaptive phase systems with relaxing edge weights~\cite{KM}, the straightened normal generator in~\cite[Proposition~4.5]{KMS} is $-I$. Theorems~4.13 and~5.7 there give an invariant graph and control the reduced dynamics for step approximations under uniform bounds. Transmission between fast sites changes this problem. Infinite-dimensional slow-manifold theory uses semigroup and gap estimates on suitable splittings~\cite[\S5]{HK}. Spectral modification in an auxiliary problem can give approximate semiconjugacy~\cite[Theorem~4.12]{KS}. Here we study exact graphs of the original equations.

\subsection*{Uniformity and spatial decay}
For families of finite networks with bounded diagonal fast losses we characterize two uniform guarantees by a pair of matrix inequalities (Theorem~\ref{thm:uniform}). One is a common Lipschitz bound. The other bounds the maximum vertical error at time $s$ by $M e^{-cs}$ times the initial maximum error, with $M,c$ common to the family. With bounded degree, local interactions and uniform bounds on row sums, dimensions and radii, changes beyond distance $k$ then affect a graph value by at most $C e^{-c k^{1/3}}$. The exponent is optimal even for an analytic chain of scalar variables (Theorem~\ref{thm:local}). The proof expands the comparison in integrals along walks. Confining all intermediate times to an interval of length $k^{1/3}$ costs an exponentially small fraction of the integral for a walk of length $k$. The cost of ignoring the earlier past is of the same order.

For rooted limits with locally convergent phases and $C^1$ convergence of the local fields, graph values converge at each fixed site (Corollary~\ref{cor:limit}). We also treat countable networks directly. With the stated local bounds we use a bounded positive solution of $Dh=f$ to set the radii and allow block dimensions one and two. The same matrix test characterizes common estimates over the admissible fields even on a single countable network (Theorem~\ref{thm:countable}). The proof tests fields with only finitely many nonlinear rows and recovers the full steady response by exhaustion.

The two inequalities alone allow a limit graph that fails to be differentiable. In Theorem~\ref{thm:tails} we characterize uniform decay of the sharp comparison bound for truncating a variational history by the tails of a nonnegative matrix series. Vanishing tails and a common modulus of continuity for the field derivatives suffice for $C^1$ limit graphs in the supremum norm and sitewise convergence on bounded, locally convergent directions. A selected family can have identically zero graph derivatives even when the tails fail this test.

Now fix finite data guaranteeing $C^1$ graphs and suppose the first derivatives of the fields are H\"older continuous. If every mixed interval has positive length, the graph derivatives are H\"older continuous. At a singleton the sharp guaranteed modulus of the derivative is $1/\log(1/d)$ at distance $d$. In this case Theorem~\ref{thm:criticalmod} gives the truncation error as a computable rational matrix function of the history length up to an exponentially small remainder. The same loss can occur uniformly in a growing family with only strict intervals.

\subsection*{Tracking, first passage and the large-network limit}
Tracking asks whether a trajectory started on the reference graph stays close to it on a bounded interval of slow time. For the class this is decided by a finite-time integral of $e^{-sD}f$. For example, suppose $D\one\ge0$ and let $R$ be the largest steady response to unit forcing. For the single slow block and bounded observation of Section~\ref{sec:length}, the graph threshold is of order $R^{-3/2}$ as $R\to\infty$. Tracking requires precisely $\eps R\to0$.

In the family of Theorem~\ref{thm:gddelay}, a tree with terminals at a common depth transmits a phase-dependent frequency to rotating fast sites. Every transport site can reach the observed site, whose signal returns to the phase. The graph threshold is given by an exponential moment of an absorption time for a Markov chain running against the transmission arrows. Tracking depends on $R$ and the depth of the tree. By varying the two lengths we obtain tracking without any continuous graph, and also an attracting $C^1$ graph whose values stay away from the critical graph at some phases.

Start the phase at $0<x_0<\pi/2$, every tree variable at $\sin x_0$ and the transport variables at zero. With the driven oscillators on their periodic responses, a finite first zero occurs precisely on the side without a graph (Theorem~\ref{thm:gpzero}). Starting the oscillators at their frozen equilibria gives the same test for $R\sin x_0\le1$ and sufficiently small $\eps$.

For either preparation let $R\to\infty$, $x_0=A/R$ with fixed $0<A\le1$, and $\eps R^{3/2}\to\lambda$. Suppose the depth divided by $R$ tends to a finite delay and the absorption time divided by $R$ converges in law to a random variable of positive mean. Then $R x(Ru)$ converges on compact intervals of $u$ to a solution of a nonlinear equation with memory.

What does this limit say about the graph threshold? For each finite delay and admissible limiting law, Theorem~\ref{thm:attain} gives a closed interval of possible subsequential limits of $b\eps_c^2 R^3$, where $b$ is the feedback strength and $\eps_c$ the largest parameter allowing a graph. Its upper endpoint is the first-zero threshold for the limiting equation. Every nonempty closed subset of the interval can occur as the set of subsequential limits, even with fixed topology and fixed response to unit forcing at each size. We give the sharp depth condition under which this interval collapses for all laws of a given mean (Corollary~\ref{cor:depth}). In Theorem~\ref{thm:branch} an exponentially small change in a single row changes graph existence at every size beyond a specified bound, with identical frozen spectra and exponentially close absorption laws in total variation.

When $b\lambda^2$ lies strictly between the limiting graph threshold and the first-zero threshold of the limiting equation, we can prescribe the limiting slow time of the first zero (Corollary~\ref{cor:clock}). For the same shrinking phases we compute the time and velocity near a double root inside the range of bounded exponential moments and for feedback of vanishing weight with a slower exponential decay. Under the mixture and decay hypotheses of Theorem~\ref{thm:raretime} one scalar equation gives the first time up to an additive $o(1)$ even if the root splitting and the weight tend to zero at unrelated rates. The roots merge inside the stable half-plane. For comparison, the first return to a fixed tube at a spectral crossing in fixed dimension is studied in~\cite[Theorem~2.5]{LuTransfer}.

\noindent\textbf{Organization.}
Section~\ref{sec:criteria} states the class criteria. Section~\ref{sec:components} constructs the graph and Section~\ref{sec:obstruction} proves the obstruction. Sections~\ref{sec:slopes} and~\ref{sec:powers} establish sharp regularity and attraction estimates. The matrix bounds yield the uniform and local results of Section~\ref{sec:uniform}. Section~\ref{sec:length} connects the graph test to transport lengths. Section~\ref{sec:gtdelay} treats individual systems, Section~\ref{sec:gdpassage} compares the first-zero thresholds and characterizes the possible limits, and Section~\ref{sec:times} estimates first passage at diverging rescaled times.

\noindent\textbf{Conventions and notation.}
Write $\T=\R/(2\pi\Z)$. Within blocks we use Euclidean norms and the corresponding operator norms. Complex coordinates represent real pairs. Vector and matrix inequalities are entrywise unless specified, with $>0$ meaning strict positivity in every entry. Write $\one$ for the column of ones, $\norm{\cdot}_\infty$ for the maximum norm or its induced matrix norm, and $\sym M=(M+M^t)/2$. Time $s$ is fast time, $\eps s$ is slow time and $t$ denotes elapsed time into the past in the graph comparisons. For positive quantities, $u\asymp v$ means that $u/v$ stays bounded above and away from zero. Constants in finite-network estimates may depend on all fixed data. Uniform estimates specify the quantities held bounded.

\section{What the block bounds guarantee}\label{sec:criteria}

We first specify the displacement and derivative information available at each site. An estimate for displacements answers the tracking question directly. The derivative bounds give a different test for existence of a graph because a change in the slow motion can return through the network.

\subsection{Displacements from a reference graph}\label{sec:class}
Fix positive integers $p,m$. There are $p$ slow blocks $x_a\in\T^{k_a}$ and $m$ fast blocks $z_i\in\R^{q_i}$, with positive finite dimensions. Write $\bX$ for the product of the tori and $\abs z$ for the column of block lengths. For two slow states write $\mathrm d(x,\tilde x)$ for the column of shortest flat distances. In fast time $s$ the equations are
\begin{equation}\label{eq:model}
 x'_a=\eps F_a(x,z),\qquad z'_i=G_i(x,z),\qquad \eps>0 .
\end{equation}
The fields may depend on $\eps$. For a reference graph $y=h_0(x)$, the coordinates $z=y-h_0(x)$ give a term $-\eps Dh_0 F$ in $G$. We study both the size of $z$ and the existence of an exact graph in these same coordinates.

Let $\Gamma=\diag(\gamma_i)$ with $\gamma_i>0$, let $B\ge0$ have zero diagonal, and assume
\begin{equation}\label{eq:D}
 D=\Gamma-B,\qquad d=-\sa(-D)>0 .
\end{equation}
Here $\sa$ denotes the spectral abscissa. Since $-D$ has nonnegative off-diagonal entries, $e^{-sD}\ge0$ for $s\ge0$, by the exponential series after a scalar shift. For $y<d$,
\begin{equation}\label{eq:inv}
 (D-yI)^{-1}=\int_0^\infty e^{ys}e^{-sD}\dd s\ge0 .
\end{equation}
An entry is positive exactly when there is a directed path from its column to its row in $B$, including paths of length zero.

Fix $f>0$ and set $h=D^{-1}f>0$. We use the closed product of balls
\[
 \bZ=\{z:\abs z\le\eps h\}.
\]
Let $L,P,u$ be nonnegative matrices of sizes $p\times p$, $p\times m$, $m\times p$, with $L_{aa}>0$. For each $a$ fix a nonnegative $m\times m$ matrix $C_a$. We require $(C_a)_{ij}=0$ when $i\ne j$ and $B_{ij}=0$. This allows the slow state to change the local fast dynamics as well as the transmissions on directed edges.

\begin{definition}\label{def:class}
For these data consider all $C^1$ fields on a neighborhood of $\bX\times\bZ$ satisfying on the closed product
\begin{equation}\label{eq:class}
\begin{aligned}
 &\abs{G_i(x,0)}\le\eps f_i,\qquad
 \sym D_{z_i}G_i\le-\gamma_i I,\qquad
 \norm{D_{z_j}G_i}\le B_{ij}\quad (j\ne i),\\
 &\norm{D_{x_a}G_i}\le\eps u_{ia}+(C_a\abs z)_i,\\
 &\sym D_{x_a}F_a\ge-L_{aa}I,\qquad
 \norm{D_{x_c}F_a}\le L_{ac}\quad(c\ne a),\qquad
 \norm{D_{z_i}F_a}\le P_{ai}.
\end{aligned}
\end{equation}
The symmetric parts are ordered as quadratic forms. An invariant graph is the graph of a continuous function $\psi:\bX\to\bZ$ invariant under the flow in both time directions. For fixed data, a guarantee means that the conclusion holds for every field satisfying~\eqref{eq:class} on this product and for every choice of block dimensions unless they are specified.
\end{definition}

Even forward invariance of such a graph suffices. At a fixed positive time its slow projection, as a map of the initial slow variable, lifts to $\xi\mapsto\xi+r(\xi)$ with bounded continuous periodic $r$. For any target $\eta$, Brouwer's theorem applied to $\xi\mapsto\eta-r(\xi)$ on a large ball gives a preimage. Together with uniqueness of solutions, this gives complete orbits in the graph.

The one-sided bounds in~\eqref{eq:class} act in opposite directions of time. The first line alone gives forward invariance of $\bX\times\bZ$ and
\begin{equation}\label{eq:track}
 \abs{z(s)}\le e^{-sD}\abs{z(0)}+\eps D^{-1}(I-e^{-sD})f,\qquad s\ge0 .
\end{equation}
Indeed differentiation of block lengths, using the segment from $0$ to $z$, gives the upper right derivative bound $-D\abs z+\eps f$. At a face $\abs{z_i}=\eps h_i$ it is nonpositive. To justify invariance, in a small neighborhood project each fast block radially to its ball. At an exceeding or active block the radial derivative at the projected state is nonpositive. The difference of the two fields is bounded by a constant times the maximum excess. Gronwall's inequality for that excess proves invariance. Integration of the length inequality gives~\eqref{eq:track}.

For any absolute monotone norm $E$ on the block lengths, tracking from $z(0)=0$ means that $\sup_{0\le s\le T/\eps}\norm{\abs{z(s)}}_E\to0$ for a fixed slow horizon $T>0$. Along any sequence of data, the necessary and sufficient condition for this convergence uniformly over the class is
\begin{equation}\label{eq:trackiff}
 \eps\norm{D^{-1}(I-e^{-TD/\eps})f}_E\longrightarrow0 .
\end{equation}
In fact the forcing term in~\eqref{eq:track} is nondecreasing, and the scalar system $z'=-Dz+\eps f$, $F=0$ attains equality throughout. For initial errors $\abs{z(0)}\le w\le\eps h$ one needs in addition $\max_{0\le s\le T/\eps}\norm{e^{-sD}w}_E\to0$, by the same system. If $F$ has common Lipschitz bounds in the chosen slow and fast norms, Gronwall's inequality on the slow interval also gives convergence to the motion generated by $F(x,0)$ with the same initial phases.

\subsection{The component intervals}\label{sec:intervals}
For two histories in the product, the derivative of $G_i$ in $x_a$ costs at most $\eps K_{ia}$ per unit change of phase, where
\begin{equation}\label{eq:blocks}
 K_{ia}=u_{ia}+(C_a h)_i,\qquad A=\eps L,\qquad U=\eps P,\qquad V=\eps K .
\end{equation}
All three matrices $A,U,V$ refer to fast time. When a forward invariant product is given directly we shall also use these letters for nonnegative derivative bounds in fast time, still with $A_{aa}>0$.

\begin{definition}\label{def:interval}
Form the directed graph on slow and fast blocks with an edge from column to row for every positive entry of
\[
 \begin{pmatrix}A&U\\V&B\end{pmatrix}.
\]
Order its strongly connected components topologically, with sources first. Write $i\sto j$ for a path from component $i$ to a \emph{different} component $j$. Subscripts on the block matrices will indicate restrictions to components. In particular $D_j$ is the principal fast submatrix in component $j$, and $V_j$ is taken after computing $h$ on the full network.

A component containing both kinds of blocks is called mixed. On a mixed component $j$ let
\begin{equation}\label{eq:test}
 W_j(y)=\begin{pmatrix}A_j-yI&U_j\\ V_j&-D_j+yI\end{pmatrix},
 \qquad I_j=\{y\in\R:\sa(W_j(y))\le0\}.
\end{equation}
When nonempty, $I_j=[a_j,b_j]$. For a purely slow component put $a_j=\rho(A_j)$, $b_j=\infty$, and for a purely fast component put $a_j=0$, $b_j=-\sa(-D_j)$. Here $\rho$ denotes the spectral radius.
\end{definition}

Lemma~\ref{lem:interval} below proves the interval assertion. Equivalently the test for a mixed component is
\begin{equation}\label{eq:resolvent}
 \rho\big(A_j+U_j(D_j-yI)^{-1}V_j\big)\le y,\qquad
                0<y<-\sa(-D_j).
\end{equation}
For one slow and one fast block with losses and couplings $A,U,V,D>0$, this becomes $A+2\sqrt{UV}\le D$ after optimization. At equality the only rate is $(D+A)/2$.

We now give the criterion for an invariant graph. For the error at the current phase write
\[
 e(s)=\abs{z(s)-\psi(x(s))}.
\]

\begin{theorem}\label{thm:exist}
For the fixed data, a necessary and sufficient condition that every system in Definition~\ref{def:class} have an invariant graph is
\begin{equation}\label{eq:exist}
 I_j\ne\varnothing\quad\text{for each mixed component }j.
\end{equation}
When~\eqref{eq:exist} holds, the graph is unique and consists exactly of the points with an entire past in the product. There are $C,c>0$ depending only on the given data and block dimensions such that $\norm{e(s)}_\infty\le Ce^{-cs}$ throughout the product for $s\ge0$.
If~\eqref{eq:exist} fails, there is a real analytic system satisfying~\eqref{eq:class} globally, with one real coordinate in every block, which has no continuous invariant graph over $\bX$ anywhere.
\end{theorem}

The positive conclusions still hold for any forward invariant product of closed balls of positive radii with the derivative bounds in~\eqref{eq:class}, using $\norm{D_{x_a}G_i}\le V_{ia}$ in place of the second line. The forcing bound and the particular formula for $V$ enter the class converse. The same distinction applies to the regularity results below.

\subsection{Regularity and sharp bounds}\label{sec:results}
The additive error estimate in Theorem~\ref{thm:exist} permits a graph with very low regularity. To bound the error in proportion to the initial discrepancy, we shall use a comparison of rates along paths between components.

\begin{theorem}\label{thm:lip}
Assume~\eqref{eq:exist}. The data guarantee a Lipschitz invariant graph for every system in Definition~\ref{def:class} if and only if
\begin{equation}\label{eq:sep}
 a_i<b_j\qquad (i\sto j).
\end{equation}
Under~\eqref{eq:sep} the graph is $C^1$, even when $a_j=b_j$ inside one or more mixed components. There is a least nonnegative solution $S$ of
\begin{equation}\label{eq:ric}
 DS=V+SA+SUS .
\end{equation}
With $H=D-SU$ one has $\sa(-H)<0$ and
\begin{equation}\label{eq:sharp}
 \abs{\psi(x)-\psi(\tilde x)}\le S\,\mathrm d(x,\tilde x),\qquad
 e(s)\le e^{-Hs}e(0)\quad(s\ge0).
\end{equation}
A single analytic system attains the two right sides to first order in every nonnegative direction of the initial distances, at each fixed $s$ in the second estimate. When~\eqref{eq:sep} fails, the graph of some real analytic system is not Lipschitz at an equilibrium. The sharpness and failure assertions here allow two real coordinates per fast block and one per slow block.
\end{theorem}

All interval configurations allowed by Definition~\ref{def:interval} can occur. Take $\eps=f_i=1$, $C_a=0$. For a mixed interval $[a,b]$ with $0<a\le b<\infty$ use one block of each type and set
\[
 A=a/2,\qquad D=a+b-A,\qquad U=V=\sqrt{(a-A)(b-A)}
\]
within the component. Then~\eqref{eq:resolvent} is equivalent to $(y-a)(y-b)\le0$. Pure intervals use just the corresponding scalar $A$ or $D$. Entries from earlier to later components can be chosen positive on any specified edges of a directed acyclic graph. The fast matrix remains triangular with positive diagonal.

For example, two mixed components can have singleton intervals $\{1\}$ and $\{3\}$. With an edge from the first to the second,~\eqref{eq:sep} holds despite the absence of a common rate. Reversing the edge preserves~\eqref{eq:exist} but can reduce the H\"older exponent to $1/3$ in the sense of the next theorem.

\begin{definition}\label{def:path}
For a directed path of components starting at a component $i$ with slow blocks, begin with $(\eta,r)=(a_i,1)$. At each subsequent component $j$ replace the pair by
\begin{equation}\label{eq:path}
 \eta'=\max\{a_j,\min\{b_j,\eta\}\},\qquad
 r'=r\min\{1,\eta'/\eta\}.
\end{equation}
Let $r_*$ be the minimum of $1$ and all final values of $r$ for paths ending at components with fast blocks.
\end{definition}

Each decrease of $\eta$ can reduce the exponent. For instance, take four successive pure blocks, slow, fast, slow, fast, on a directed path. Let the slow rates be $4,6$ and the fast rates $2,3$ in that order. The successive pairs on the full path are
\[
 (4,1),\quad (2,1/2),\quad (6,1/2),\quad (3,1/4).
\]
Here $r_*=1/4$, strictly smaller than any ratio $b_j/a_i$ for an individual pair with $i\sto j$ and $a_i>0$.

To decide regularity at $r_*$ we also need the order of the logarithmic factor. There are two ends to a history. A resonance can increase the estimate near one end, whereas a repeated rate within a single component imposes a restriction from the opposite end. The three logarithmic powers below correspond to the left end, the interior and the right end of a backward time interval, after removing the exponential dependence on time. The scalar solution of~\eqref{eq:twoend} in Section~\ref{sec:powers} explains the two initial triples in Definitions~\ref{def:log} and~\ref{def:faststart}.

\begin{definition}\label{def:log}
On each path of Definition~\ref{def:path}, carry three more numbers $(d_L,d_M,d_R)$. Start with $(0,0,0)$ if $a_i<b_i$ and $(0,0,-1)$ if $a_i=b_i$. When entering a component with endpoints $a,b$, use the \emph{incoming} rate $\eta$ in the following table, simultaneously with~\eqref{eq:path}.
\begin{equation}\label{eq:logtable}
\begin{array}{c|c|ccc}
 &\text{condition}& d_L' & d_M' & d_R'\\ \hline
 a<b & \eta<a & d_L & d_L & d_L\\
 &\eta=a & d_L & d_M+1 & d_M+1\\
 &a<\eta<b & d_L & d_M & d_R\\
 &\eta=b & d_M+1 & d_M+1 & d_R\\
 &\eta>b & bd_R/\eta & bd_R/\eta & bd_R/\eta\\ \hline
 a=b &\eta<a & d_L & d_L & d_L-1\\
 &\eta=a & d_M+1 & d_M+2 & d_M+1\\
 &\eta>a & ad_R/\eta-1 & ad_R/\eta & ad_R/\eta
\end{array}
\end{equation}
Among paths ending at a component with fast variables and giving $r=r_*$, let $d_*$ be the largest final $d_L$. Paths of length zero are included. If there is no path from a slow to a fast variable, set $d_*=0$.
\end{definition}

For a slow block of rate $a$ feeding a fast block of the same rate,~\eqref{eq:logtable} gives $(r_*,d_*)=(1,1)$. If the starting block is replaced by a mixed component with singleton interval $\{a\}$ and the fast rate is $b<a$, we obtain $(b/a,-b/a)$. Thus a negative power of the logarithm can also be sharp.

\begin{theorem}\label{thm:power}
Assume~\eqref{eq:exist}. Write $\delta=\norm{\mathrm d(x,\tilde x)}_\infty$. For all sufficiently small $\delta>0$, every system in Definition~\ref{def:class} satisfies
\begin{equation}\label{eq:holder}
 \norm{\abs{\psi(x)-\psi(\tilde x)}}_\infty
       \le C\delta^{r_*}\big(\log(1/\delta)\big)^{d_*},
\end{equation}
where $C$ and the range of $\delta$ can be chosen for the given data and block dimensions. If some slow variable reaches a fast variable, a single real analytic system with one coordinate per slow block and two per fast block attains the reverse inequality with a positive constant for all sufficiently small $\delta$ along $x=\delta\one$, $\tilde x=0$, with $0$ an equilibrium phase. Otherwise every graph is constant.

Consequently $r_*$ is the supremal guaranteed H\"older exponent in $(0,1]$. It is attained if and only if $d_*\le0$.
\end{theorem}

In particular $r_*=1$ when $a_i\le b_j$ for all $i\sto j$. Theorem~\ref{thm:lip} then distinguishes Lipschitz regularity from a logarithmic loss without using the table.

The same calculation gives the sharp order at each fast site, even if the input distances have different orders of magnitude. For a slow block $a$ and a fast block $i$ let $r_{ia}$ and $d_{ia}$ be obtained by restricting the paths to those from the component of $a$ to the component of $i$. For $0<v<1$ put
\[
 \omega_{ia}(v)=v^{r_{ia}}(\log(1/v))^{d_{ia}}
\]
if such paths exist, with $\omega_{ia}(0)=0$. Otherwise set $\omega_{ia}\equiv0$.

\begin{corollary}\label{cor:blockmod}
Under~\eqref{eq:exist}, for sufficiently small phase distances $\delta_a=\mathrm d_a(x,\tilde x)$ we have
\begin{equation}\label{eq:blockmod}
 \abs{\psi_i(x)-\psi_i(\tilde x)}\le C\max_a\omega_{ia}(\delta_a).
\end{equation}
The analytic system in Theorem~\ref{thm:power} satisfies the reverse bound with a positive constant at $\tilde x=0$, $x=(\delta_a)_a$, simultaneously for all $i$ and every sufficiently small nonnegative column of phase distances.
\end{corollary}

We can also determine how long initial fast information persists. In this calculation the input is at the other end of a history. The same updates apply with a different initialization.

\begin{definition}\label{def:faststart}
Take paths starting at a component $j$ with fast variables, beginning with
\begin{equation}\label{eq:faststart}
 (\eta,r)=(b_j,b_j),\qquad
 (d_L,d_M,d_R)=
 \begin{cases}
 (0,0,0),&a_j<b_j,\\
 (-1,0,0),&a_j=b_j .
 \end{cases}
\end{equation}
Use~\eqref{eq:path} and~\eqref{eq:logtable} on the remaining components. Among paths ending at the component of fast block $i$, let $\lambda_i$ be the smallest final $r$ and $d_i$ the largest final $d_L$ at that minimum. Include the path of length zero. For $s\ge1$ put
\[
 E_i(s)=e^{-\lambda_i s}s^{d_i}.
\]
\end{definition}

We allow an error in the terminal phase at which the graph is evaluated. This gives one estimate for uncertainty in the current slow variables and for the effect of an unknown initial fast state.

\begin{theorem}\label{thm:forget}
Assume~\eqref{eq:exist}. For any trajectory in the product and any phase $\tilde x$ let $\delta_a=\mathrm d_a(x(s),\tilde x)$. For all sufficiently large $s$ and sufficiently small $\max_a\delta_a$,
\begin{equation}\label{eq:forget}
 \abs{z_i(s)-\psi_i(\tilde x)}
 \le C\max\left\{E_i(s),\,\max_a\omega_{ia}(\delta_a)\right\}
 \qquad(1\le i\le m).
\end{equation}
The constants and ranges depend only on the fixed data and dimensions. In a single analytic system with one real coordinate per slow block and two per fast block, for every such $s$ and nonnegative column $(\delta_a)_a$ there is a trajectory attaining the reverse bounds with a common positive constant, simultaneously for all $i$, with $x(s)=(\delta_a)_a$ and $\tilde x=0$.
\end{theorem}

In particular $E_i(s)$ is the sharp order of the absolute vertical error in Theorem~\ref{thm:exist}, by taking $\tilde x=x(s)$. A single mixed component with $a=b$ gives $e^{-bs}/s$. This extra factor $1/s$ concerns the absolute error over the whole product at large times. The proportional estimate in~\eqref{eq:sharp} is sharp at each fixed time in the limit of small initial error.

Even the power of $s$ need not be integral. Take a chain of four pure components with intervals $[0,2],[0,2],[6,\infty),[0,3]$. The first two give $r=2$ and $(d_L,d_M,d_R)=(1,1,0)$ on the path from the first. The slow component raises the rate to $6$ with powers $(1,1,1)$, and the final projection halves $r$ and $d_R$. At the last site the resulting order $s^{1/2}e^{-s}$ dominates the contributions $e^{-s}$ and $e^{-3s}$ from the other fast starts.

Under the weak ordering $a_j\le b_k$ for every $j\sto k$, $\lambda_i$ is the least $b_j$ among fast-containing components that can reach the component of $i$, including itself. Indeed up to the first increase of $\eta$, the pair satisfies $r=\eta$, the running minimum of the right endpoints. At an increase, $\eta$ becomes a left endpoint no larger than any later right endpoint. Thus no further decrease can occur.

The path calculation does not require listing the paths. Suppose the endpoints on $q$ components with $e$ edges between them are given. Then $O(q(q+e))$ scalar operations and comparisons suffice for the global pair $(r_*,d_*)$ or for one fixed starting component and all destinations. It also suffices for the pairs $(\lambda_i,d_i)$ of Definition~\ref{def:faststart}, recorded once per component containing fast variables. In topological order keep one record per possible current rate $\eta$ at each component. Only finite positive endpoints can occur. At a fixed rate keep the least $r$ and, among ties, the three coordinatewise maxima of the logarithmic powers. Indeed the next multiplier of $r$ is fixed by $\eta$ and the target interval. Each entry of~\eqref{eq:logtable} is an increasing affine function of a single old entry, so taking these maxima commutes with each update even if different paths give the maxima. Merge the records and the permitted starts in arrays indexed by endpoints. An edge and an incoming rate require only one update, giving the stated bound. This calculation assumes exact comparisons of endpoints.

We begin the proofs on one component at a time because the intervals in~\eqref{eq:exist} can be disjoint.

\section{Rates and comparison on a single component}\label{sec:components}

We work first on one mixed component and suppress its index. An admissible rate controls the slow variables backwards and the fast variables forwards. Two different rates enter the comparison when the interval has positive length. We obtain both from a single nonnegative matrix.

\subsection{The two endpoints}
For a matrix with nonnegative off-diagonal entries we use Perron--Frobenius theory after adding a large scalar multiple of the identity. In particular, irreducibility gives positive left and right eigenvectors at the spectral abscissa and a simple eigenvalue there, strictly dominant in real part.

\begin{lemma}\label{lem:interval}
On a mixed component $\Lambda(y)=\sa(W(y))$ is strictly convex on $\R$ and tends to $+\infty$ at both ends. The condition $\Lambda(y)\le0$ is equivalent to~\eqref{eq:resolvent}. If $I=[a,b]\ne\varnothing$, then $0<a\le b<d$ with $d=-\sa(-D)$ on this component. At both endpoints $W(y)$ has a strictly positive null vector.
\end{lemma}

\begin{proof}
The slow and fast principal blocks of $W(y)$ have spectral abscissae $\rho(A)-y$ and $y-d$. Here $d>0$ since the spectral abscissa of a principal submatrix of $-D$ cannot exceed that of the full matrix. Each of the two principal bounds is strictly smaller than $\Lambda(y)$ by irreducibility. This gives the limits and the strict restrictions on $y$.

For the convexity we use~\cite[Corollary~1.1]{Nuss}. For a fixed irreducible nonnegative matrix, the spectral abscissa after addition of a real diagonal matrix is convex in the diagonal. Equality on an interior convex combination requires that the diagonals differ by a scalar matrix. Take the off-diagonal part of $W(0)$ as the fixed matrix. The change in the diagonal between two distinct rates has both signs, giving strict convexity.

For $0<y<d$, let $R=A+U(D-yI)^{-1}V$. Its slow graph is strongly connected by replacing each run through fast sites with a single edge, by~\eqref{eq:inv}. For a positive Perron vector $p$ of $R$, $z=(D-yI)^{-1}Vp>0$ since every fast site can be reached from a slow one. Consequently
\[
 W(y)\binom{p}{z}=\binom{(\rho(R)-y)p}{0}.
\]
Pairing with the positive left eigenvector of $W(y)$ proves the equivalence. Continuity gives $\Lambda=0$ at both endpoints, including a singleton.
\end{proof}

For $y\in I$ the block matrix $-W(y)$ has nonpositive off-diagonal entries and spectrum in the closed right half-plane. It is an irreducible $M$-matrix, with a positive vector mapped into the nonnegative cone. The minimal nonnegative solution is known in this setting~\cite[Theorem~2]{Guo}. Indeed the diagonal blocks $yI-A,D-yI$ and the off-diagonal blocks $-U,-V$ in that order give precisely~\eqref{eq:ric}, since the two scalar shifts cancel. We use an integral iteration that also applies to positive histories and identifies both endpoint rates.

\begin{lemma}\label{lem:ric}
On a mixed component passing~\eqref{eq:exist}, there is a least nonnegative solution $S$ of~\eqref{eq:ric}. It is strictly positive. Both $T=A+US$ and $-H=-D+SU$ are irreducible, and
\begin{equation}\label{eq:rates}
 \sa(T)=a,\qquad \sa(-H)=-b,\qquad
 \norm{e^{Tt}}\le C e^{at},\qquad \norm{e^{-Ht}}\le C e^{-bt}
 \quad(t\ge0).
\end{equation}
\end{lemma}

\begin{proof}
We construct $S$ by an iteration which will also give lower bounds for positive solutions. Starting at $S_0=0$, put
\begin{equation}\label{eq:iterate}
 T_k=A+US_k,\qquad S_{k+1}=\int_0^\infty e^{-Dt}V e^{T_k t}\dd t .
\end{equation}
For $y=a$ or $b$, let $(p_y,z_y)>0$ span the nullspace of $W(y)$. If $S_k p_y\le z_y$, then $T_k p_y\le y p_y$. Hence $e^{T_k t}p_y\le e^{yt}p_y$ and
\[
 S_{k+1}p_y\le (D-yI)^{-1}V p_y=z_y .
\]
This proves convergence of each integral and the bound by induction. The iterates increase by positivity of the matrix exponentials and converge to a finite $S$. By monotone convergence, $S$ satisfies~\eqref{eq:iterate} with $T=A+US$ in the integrand. Integrating the derivative of that integrand gives~\eqref{eq:ric}, since $Tp_a\le a p_a$ and $a<d$. For any nonnegative solution $R$ of~\eqref{eq:ric} the identity
\[
 R=e^{-Dt}R e^{(A+UR)t}+\int_0^t e^{-Du}V e^{(A+UR)u}\dd u
\]
gives $S_k\le R$ successively, by first restricting the integral in~\eqref{eq:iterate} to finite times.

Every path from a slow block to a fast block gives a positive entry of $S$. Indeed
\[
 S=D^{-1}V+D^{-1}SA+D^{-1}SUS .
\]
A path with a single change of type uses $V$, possibly preceded by slow edges and followed by fast edges. These are covered by the first two terms and~\eqref{eq:inv}, by induction on length. A path with more changes splits at a fast-to-slow edge into two shorter slow-to-fast paths, giving the third term. Thus $S>0$. The slow paths through fast sites give edges of $US$ between their slow ends, and the fast paths through slow sites give edges of $SU$ between their fast ends. It follows that $T$ and $-H$ are irreducible.

Write $\lambda=\rho(T)\le a$. For a positive eigenvector $p$ at $\lambda$,~\eqref{eq:ric} gives $W(\lambda)\binom{p}{Sp}=0$. Thus $\lambda=a$ and $Sp_a=z_a$. If $a<b$ the vector $z_b-Sp_b\ge0$ is nonzero, since otherwise $T p_b=b p_b$. By~\eqref{eq:ric},
\[
 H(z_b-Sp_b)=b(z_b-Sp_b).
\]
Therefore $\sa(-H)=-b$.

If $a=b$, multiply $A,U,V$ by $\tau<1$ tending upwards to one. The spectral abscissa of $W(a)$ decreases strictly under this change by irreducibility. The two new endpoints converge to $a$ by compactness and strict convexity. The corresponding least solutions increase and are bounded above by $S$, by~\eqref{eq:iterate}. Their limit solves the original Riccati equation and hence equals $S$ by minimality. Continuity gives the asserted spectral abscissa of $-H$. The semigroup bounds in~\eqref{eq:rates} follow from simplicity and strict dominance in real part.
\end{proof}

A pure component has an empty rectangular matrix $S$. Only $T=A$ for a slow component or $H=D$ for a fast one remains in~\eqref{eq:rates}. The corresponding bound follows in the same way.

\subsection{Comparison with data at opposite ends of an interval}
In this subsection and in the regularity arguments, $t$ measures time \emph{backwards} from the terminal phase. Consider two histories in the product. Denote their columns of slow and fast distances on the component by $X(t),Z(t)$. Contributions to the two estimates from earlier components are denoted by $F_0,G_0$. In component $j$ they are the nonnegative columns
\begin{equation}\label{eq:external}
 F_0=\sum_{i<j}(A_{ji}X_i+U_{ji}Z_i),\qquad
 G_0=\sum_{i<j}(V_{ji}X_i+B_{ji}Z_i).
\end{equation}
The derivatives in~\eqref{eq:class} give, almost everywhere,
\begin{equation}\label{eq:diff}
 X'\le AX+UZ+F_0,\qquad Z'\ge DZ-VX-G_0 .
\end{equation}
Indeed we use shortest phase segments and straight fast segments between the states. At a positive slow distance use a minimizing lift at that time. Its length is a local upper bound touching the distance, so at differentiability times the derivatives agree. A nonnegative distance has zero derivative almost everywhere on its zero set. The second inequality follows from the forward length estimate for fast differences, with the sign reversed. The same argument applies to lengths of solutions of the variational equation.

The signs in~\eqref{eq:diff} prescribe the data for comparison. We bound $X$ from its value at $0$ and $Z$ from a value deep in the past.

\begin{lemma}\label{lem:comp}
Suppose the component passes~\eqref{eq:exist}, with $S,T,H$ as in Lemma~\ref{lem:ric} or the pure component convention. For nonnegative absolutely continuous $X,Z$ satisfying~\eqref{eq:diff} on $[0,L_0]$ let
\[
 R(t)=e^{-H(L_0-t)}Z(L_0)
          +\int_t^{L_0}e^{-H(u-t)}(G_0+S F_0)(u)\dd u .
\]
Then
\begin{equation}\label{eq:comp}
 \begin{aligned}
 Z(t)&\le SX(t)+R(t),\\
 X(t)&\le e^{Tt}X(0)+\int_0^t e^{T(t-u)}(F_0+UR)(u)\dd u .
 \end{aligned}
\end{equation}
For bounded histories on $[0,\infty)$ one may take $L_0=\infty$ and omit the terminal term in $R$.
\end{lemma}

\begin{proof}
By~\eqref{eq:ric} and~\eqref{eq:diff}, $Y=Z-SX$ satisfies
\[
 Y'\ge H Y-G_0-S F_0 .
\]
Integrating from the right with $e^{-Ht}\ge0$ and using $Y(L_0)\le Z(L_0)$ gives the first estimate. Substitution into the first inequality of~\eqref{eq:diff} and integration from the left give the second. Estimate~\eqref{eq:rates} justifies the infinite interval.
\end{proof}

\subsection{Construction by terminal phases}
Existence of a past uses compactness of the product. The component estimates are needed for uniqueness, since projection onto the slow variables could otherwise identify quite different pasts.

\begin{proof}[Proof of the sufficiency in Theorem~\ref{thm:exist}]
Fix a terminal phase. On a finite interval $[-L_0,0]$ in forward time start from an arbitrary fixed fast state in the product. The map of initial to final slow phase is onto by the bounded-displacement argument following Definition~\ref{def:class}. Take solutions through the prescribed terminal phase with $L_0\to\infty$. Compactness of the states and boundedness of their velocities give a locally uniformly convergent subsequence by diagonal extraction. The limiting solution has the required past.

For two such histories use Lemma~\ref{lem:comp} on the infinite interval. On the first component $F_0=G_0=0$ and $X(0)=0$, so $X=Z=0$. Applying the same argument in topological order proves equality of the two pasts. This proof includes pure components, for which only one of the estimates is needed. Compactness of histories on bounded intervals and uniqueness give continuity of the fast state $\psi$ at the endpoint as a function of the phase. Translation of a past and forward continuation in the product give invariance. Every point of any invariant graph has such a past.

To see the rate of attraction, compare a trajectory of length $L_0$ with the graph trajectory having the same terminal phase. In backward time all distances are bounded independently of $L_0$. Inductively suppose the distances on earlier components are at most $C e^{-c L_0}$ on $0\le t\le\theta L_0$, with $c,\theta>0$. At the first component start with $\theta=1$ and zero inputs. Use Lemma~\ref{lem:comp} on $[0,\theta L_0]$. By~\eqref{eq:rates} the function $R$ is bounded by $C'e^{-c'L_0}$ on $[0,\theta L_0/2]$ for some $c'>0$, since the right endpoint term decays over at least $\theta L_0/2$. The second estimate of~\eqref{eq:comp} starts at zero. On $[0,\theta' L_0]$, with $0<\theta'<\theta/2$, it costs at most a factor $C(1+L_0)e^{a_j\theta' L_0}$ on the exponentially small inputs. Choosing $\theta'$ small enough preserves exponential smallness for $X$ and hence $Z$. For a pure fast component only $R$ is needed, and for a pure slow one only the estimate for $X$. After finitely many components the bound at $t=0$ is the asserted estimate on $e(L_0)$.
\end{proof}

\section{When every continuous graph can be excluded}\label{sec:obstruction}

Suppose one mixed component fails~\eqref{eq:exist}. We construct a system for which trajectories above and below the zero phase must arrive there with opposite fast displacements. With several slow phases, an extra issue is to arrange that they reach zero simultaneously. We first isolate the obstruction to remaining in the positive region.

\subsection{An exponentially weighted tail estimate}\label{sec:tail}
For a mixed component write $W(y)$ as in~\eqref{eq:test}. If the interval is empty, then $\min_{\R}\sa(W(y))>0$. This property persists under small perturbations of the four blocks preserving the signs and the strongly connected support. Indeed the lower bounds by the two principal spectral abscissae are coercive uniformly for nearby data.

\begin{lemma}\label{lem:tail}
Let $W$ have this empty interval. There are no bounded strictly positive columns $x(s),Y(s)$, locally absolutely continuous on a half-line, satisfying in forward time
\begin{equation}\label{eq:tail}
 \binom{-x'}{Y'}\ge W(0)\binom{x}{Y}
\end{equation}
almost everywhere there.
\end{lemma}

\begin{proof}
Put $q=(x,Y)$ as a column and move the initial time to zero. Let $\alpha$ be the supremum of the real $y$ for which $\int_0^\infty e^{ys}\norm{q(s)}_1\dd s$ is finite. Boundedness gives $\alpha\ge0$. The estimate $Y_i'\ge-\gamma_iY_i$ gives $\alpha<\infty$. For $y<\alpha$ and $S_0\ge0$ integrate~\eqref{eq:tail} with weight $e^{y(s-S_0)}$ up to arbitrarily late times along which $e^{ys}q(s)\to0$. Integration by parts gives
\[
 W(y)\int_{S_0}^\infty e^{y(s-S_0)}q(s)\dd s
     \le\binom{x(S_0)}{-Y(S_0)} .
\]
A positive left eigenvector $v$ of $W(\alpha)$ at its spectral abscissa satisfies $v^t W(y)\ge c\one^t$ with some $c>0$ for all $y$ close to $\alpha$. Thus for such $y<\alpha$,
\[
 J_y(S_0)=\int_{S_0}^\infty e^{ys}\norm{q(s)}_1\dd s
 \le C e^{y S_0}\norm{q(S_0)}_1=-C J_y'(S_0)
\]
with $C$ independent of $S_0$ and $y$. Hence $J_y(S_0)\le J_y(0)e^{-S_0/C}$. Summing over successive unit intervals gives convergence at $y+1/(2C)$, a contradiction as $y\uparrow\alpha$.
\end{proof}

\subsection{A scalar analytic realization}
We use one circle per slow block and one real fast variable at every site. Let $\mathcal A,\mathcal I$ be the sets of slow and fast sites in the failing component. Only the phases in $\mathcal A$ will move. Define
\begin{equation}\label{eq:saturate}
 H_0(x)=\tfrac12\sin(2x),\quad
 \chi(x)=1-\sin^4 x,\quad
 \phi_\sigma(x)=\sigma\tanh(\sin x/\sigma),\quad
 \beta_\sigma(v)=\sigma\tanh(v/\sigma).
\end{equation}
The last two functions are bounded in modulus by $\sigma$, with derivatives bounded by one and equal to one at the origin. For small $\sigma>0$ set, on the full fast network,
\begin{equation}\label{eq:shift}
 D_\sigma=D+\sigma\sum_{a\in\mathcal A}C_a,\qquad
 f_\sigma=f-\sigma\sum_{a\in\mathcal A}u_{\cdot a},\qquad
 z_*=\eps D_\sigma^{-1}f_\sigma .
\end{equation}
The fast equation is
\begin{equation}\label{eq:scalar}
 z'=-D_\sigma z+\eps f_\sigma+
      \sum_{a\in\mathcal A}\phi_\sigma(x_a)
                (\eps u_{\cdot a}+C_a z).
\end{equation}
For $a\in\mathcal A$ take
\begin{equation}\label{eq:slow}
 F_a=-L_{aa}H_0(x_a)-\chi(x_a)
 \left(\sum_{c\in\mathcal A\setminus\{a\}}L_{ac}\phi_\sigma(x_c)
       +\sum_{i\in\mathcal I}P_{ai}\beta_\sigma(z_i-z_{*,i})\right),
\end{equation}
and let $F_a=0$ otherwise.

The entries of the fast coefficient matrix off the diagonal are between $B_{ij}-2\sigma\sum_{a\in\mathcal A}(C_a)_{ij}$ and $B_{ij}$. For small enough $\sigma$ they are nonnegative with the same support as $B$. The diagonal entries are at most $-\gamma_i$, and the forcing lies between $0$ and $\eps f$. In particular~\eqref{eq:shift} gives $z_*>0$ and $z_*\to\eps h$ as $\sigma\downarrow0$. All bounds in~\eqref{eq:class} hold globally. For the slow diagonal bound use
\[
 1-H_0'(x)=2\sin^2 x,\qquad
 \abs{\chi'(x)}\le4\sin^2 x
\]
and take $\sigma$ small enough that the parentheses in~\eqref{eq:slow} have modulus at most $L_{aa}/2$ for each $a$.

Let $Y=z-z_*$. Its equation is
\begin{equation}\label{eq:center}
 Y'=M(x)Y+\sum_{a\in\mathcal A}\phi_\sigma(x_a) V^\sigma_{\cdot a},
 \quad M(x)=-D_\sigma+\sum_{a\in\mathcal A}\phi_\sigma(x_a)C_a,\quad
 V^\sigma_{\cdot a}=\eps u_{\cdot a}+C_a z_* .
\end{equation}
The linear propagator for $M(x)$ is nonnegative and bounded by $e^{-D(s-s_0)}$ from $s_0$ to $s\ge s_0$. Thus on any bounded complete trajectory $Y$ is given by integration of the source from $-\infty$. Also $\abs z\le\eps h$ by~\eqref{eq:track} from the past. Using every fast site in~\eqref{eq:shift} is essential for $V^\sigma_{\cdot a}\to V_{\cdot a}$ when a transmission into the component depends on an exterior fast value.

A fast site outside $\mathcal I$ that can reach $\mathcal I$ by fast edges has zero displacement $Y$ on these histories. Otherwise some active slow site could reach it through a source and fast edges, putting it in the same strongly connected component. Within $\mathcal I$ every fast site is reached by such a path. If $0<x_a\le\pi/2$ for all active phases throughout the past, then $Y_i>0$ for every $i\in\mathcal I$. This follows by successive integration along the path, using the positive lower bounds on the nonzero transmissions. The same strict sign holds at a first zero of a phase by integration over earlier times.

\subsection{Simultaneous arrival of the phases}
We now show that an entire family of trajectories from one corner must reach a coordinate face in finite time. Varying the starting phases then gives a trajectory reaching all those faces at once.

\begin{proof}[Proof of the necessity in Theorem~\ref{thm:exist}]
Assume there is a continuous invariant graph. It is compact, so all its trajectories have the bounded histories just described. We work in three steps.

\partproof{Step 1. Starting near the upper corner.}
Write $d_0=\pi/2$. For $x_a$ in a sufficiently small interval $[d_0-\xi,d_0]$, the velocity satisfies
\[
 -x'_a\ge c(d_0-x_a),\qquad x'_a=0\ \text{at }x_a=d_0 .
\]
Indeed $H_0$ vanishes simply at $d_0$, whereas $\chi$ vanishes at least quadratically and the other inputs are bounded. Thus any history ending in this corner remains there backwards and tends to the upper corner. Fix the inactive phases and use the graph states at
\begin{equation}\label{eq:simplex}
 x_a(0)=d_0-\xi t_a,\qquad t_a\ge0,\qquad\sum_{a\in\mathcal A} t_a=1 .
\end{equation}
A coordinate with $t_a=0$ remains on its upper face. Every other active phase decreases strictly until the first zero of any active phase, by~\eqref{eq:slow} and the sign of $Y$.

\partproof{Step 2. A first zero exists.}
If no phase reaches zero, all those starting below $d_0$ tend to zero, by the term $L_{aa}H_0$. Suppose at least one phase remains at $d_0$. A directed path from such a phase to a decreasing one has a segment from an upper phase to a decreasing phase through fast sites alone, or a single slow edge. In the first case,~\eqref{eq:center} gives a positive lower bound at late times along the segment by integration on successive intervals of fixed length. In either case the receiving phase has velocity bounded above by a negative constant near zero, a contradiction.

Thus all active phases tend to zero, and $Y\to0$ by stability in~\eqref{eq:center}. Restrict to the failing component, with no external $Y$ input. For each small $\tau>0$, at all sufficiently late times,
\[
 \binom{-x'}{Y'}\ge
 \begin{pmatrix}
 (1-\tau)A &(1-\tau)U\\
 (1-\tau)V^\sigma&-D_\sigma
 \end{pmatrix}\binom{x}{Y}.
\]
Here the matrices on the right are restricted to the component. The estimate follows from the derivatives at zero in~\eqref{eq:saturate}, $\chi(0)=1$ and $M(x)\ge-D_\sigma$ along this trajectory. Choose $\sigma$ at the outset, and then $\tau$, sufficiently small that the perturbed interval remains empty. Lemma~\ref{lem:tail} excludes this positive tail.

\partproof{Step 3. The common slow point.}
At the first zero some hitting phase has strictly negative velocity. Indeed the set of hitting phases is a proper nonempty subset of the mixed component and has an incoming edge from outside that subset within the component. Its sender is a positive phase or a strictly positive fast displacement. Thus~\eqref{eq:slow} gives transversality for the receiver. The first hitting time depends continuously on the simplex parameter. Positivity on compact intervals strictly before the hit gives lower semicontinuity, and a crossing of the transverse coordinate gives upper semicontinuity.

Let $E_a$ be the closed set of parameters for which $a$ hits at the first time. At every parameter at least one hitting label has $t_a>0$, by~\eqref{eq:simplex}. It follows that $\bigcap_a E_a\ne\varnothing$. Indeed each $E_a$ contains its vertex, and if the intersection were empty the distances to the $E_a$, divided by their sum, would give a continuous self-map of the simplex. At a Brouwer fixed point all hitting labels would have zero coordinate, a contradiction. This is the simplex argument of the Knaster--Kuratowski--Mazurkiewicz lemma.

The resulting trajectory arrives over zero active phases with $Y_i>0$ on $\mathcal I$. Starting from the negative corner gives another with $Y_i<0$. To check the latter argument replace $x,Y$ by $-x,-Y$. The slow equation has the same form, and $M(x)$ in~\eqref{eq:center} is replaced by $M(-x)$, with the same uniform edge bounds. On a tail tending to zero, the lower right block in Step~2 can now be taken as $-D_\sigma-\tau\sum_{a\in\mathcal A} C_a$ since $\phi_\sigma(x_a)\to0$. This perturbation preserves the obstruction for small $\tau$. The inactive phases were fixed identically in the two constructions. The opposite fast displacements above the same slow state contradict the graph property.
\end{proof}

\section{Differentiability and the exact slope matrix}\label{sec:slopes}

By Theorem~\ref{thm:exist}, a graph exists whenever the component intervals are nonempty. To control its slope we must propagate variations through the edges between components. The possible resonances are different for an edge between components and for a repeated endpoint in one component.

\subsection{Assembly along the directed graph}
Suppose~\eqref{eq:exist} and~\eqref{eq:sep} hold. For each component take the matrices $S_j,T_j,H_j$ of Lemma~\ref{lem:ric}. We obtain a global slope matrix by solving linear equations for the off-diagonal blocks.

\begin{lemma}\label{lem:assembly}
There is a nonnegative solution $S$ of~\eqref{eq:ric} with diagonal blocks $S_j$ and off-diagonal blocks $S_{ji}=0$ unless $i\sto j$. Then $T=A+US$ and $H=D-SU$ are block lower triangular with diagonal blocks $T_j,H_j$, and $\sa(-H)<0$. Every graph satisfies~\eqref{eq:sharp} with this $S$.
\end{lemma}

\begin{proof}
Construct the nonempty blocks $S_{ji}$ with $i\sto j$ in increasing order of $j-i$. The equation for such a block reads
\begin{equation}\label{eq:sylvester}
 H_j S_{ji}-S_{ji}T_i=R_{ji}.
\end{equation}
Here
\[
 R_{ji}=V_{ji}+\sum_{k=i}^{j-1}B_{jk}S_{ki}
       +\sum_{k=i+1}^j S_{jk}A_{ki}
       +\sum_{i\le l\le k\le j}{}' S_{jk}U_{kl}S_{li}.
\]
The prime omits $(k,l)=(i,i),(j,j)$, which account for the two corrections on the left of~\eqref{eq:sylvester}. All terms are known and nonnegative. Blocks with no connecting path have zero right side by the support condition on products. By~\eqref{eq:rates} and $a_i<b_j$,
\begin{equation}\label{eq:cross}
 S_{ji}=\int_0^\infty e^{-H_jt}R_{ji}e^{T_i t}\dd t
\end{equation}
is finite and nonnegative. Differentiation of the integrand proves~\eqref{eq:sylvester}. The spectral assertion follows from the diagonal blocks.

Apply the proof of Lemma~\ref{lem:comp} to the full matrices and two graph histories, with no external terms. Since $e^{-Ht}\to0$ it gives $Z(t)\le SX(t)$, proving the first bound in~\eqref{eq:sharp}. To see the second, at each time $s$ start a graph trajectory at the current phase $x(s)$. Over a short forward interval of length $v$ the phase discrepancy is at most $vUe(s)+o(v)$. The fast distance to this moving graph trajectory is at most $e(s)-vDe(s)+o(v)$ by the forward length inequality, since the initial phases agree. The first bound thus gives $D^+ e\le(-D+SU)e$ for the upper right derivative, proving the result by positive comparison.
\end{proof}

\subsection{Variational histories at a double endpoint}\label{sec:critical}
We continue to assume~\eqref{eq:sep}. A strict difference between the rates within a component usually permits a change of exponential weight when taking derivatives. When $a_j=b_j$, we instead prove uniqueness of the variational history at that very rate.

For pairs of graph histories measured backwards as in~\eqref{eq:diff}, the global comparison gives
\begin{equation}\label{eq:growth}
 X(t)\le e^{Tt}X(0),\qquad Z(t)\le S X(t).
\end{equation}
Choose finite $r_j$ with $a_j<r_j<b_j$ if $a_j<b_j$, and $r_j=a_j$ if $a_j=b_j$, so that $r_i<r_j$ whenever $i\sto j$. To do this, proceed in topological order, keeping $r_j$ strictly below every $b_k$ with $j\sto k$. When the interval has positive length, the maximum of $a_j$ and the chosen predecessor rates is strictly below $b_j$ and all those $b_k$ by~\eqref{eq:sep} and the previous choices. At a singleton the predecessor rates are strictly smaller than $a_j$, which itself satisfies the remaining inequalities.

By~\eqref{eq:growth} and triangularity,
\begin{equation}\label{eq:varbound}
 \norm{X_j(t)}+\norm{Z_j(t)}\le C e^{r_j t}\norm{X(0)} .
\end{equation}
Indeed the diagonal slow exponential is bounded by $C e^{a_j t}$, and each input from a predecessor is bounded inductively by $C e^{r_i t}\norm{X(0)}$. Integration against $e^{r_j(t-u)}$ gives~\eqref{eq:varbound} since $r_i<r_j$. The second inequality of~\eqref{eq:growth} then applies also on pure fast components.

\begin{lemma}\label{lem:uniqvar}
Along a graph history, at most one solution of the variational equation has prescribed slow value at $t=0$ and growth $O(e^{r_j t})$ in each component as $t\to\infty$ backwards.
\end{lemma}

\begin{proof}
Take a difference with zero terminal slow value and work in component order, assuming earlier components have vanished. Let $X,Z$ be the lengths within the current component. The exterior terms in~\eqref{eq:diff} vanish. If $r_j<b_j$, the terminal term of Lemma~\ref{lem:comp} tends to zero by~\eqref{eq:rates}, so the difference vanishes. This includes the pure cases with the empty blocks omitted.

Suppose $r_j=a_j=b_j=a$ and suppress the component index. Set $f_0=AX+UZ-X'\ge0$ and $g_0=Z'-DZ+VX\ge0$. Then $Y=Z-SX$ satisfies
\begin{equation}\label{eq:slack}
 X'=TX+UY-f_0,\qquad Y'=HY+g_0+S f_0 .
\end{equation}
If $Z(0)\ne0$, take a positive left eigenvector $q$ of $H$ at $a$. Then $q^t e^{-at}Y(t)$ is positive, nondecreasing and bounded. In particular $e^{-at}(g_0+S f_0)$ is integrable, and so is $e^{-at} f_0$ since $S>0$.

Choose lengths $L_0\to\infty$ along which the averages
\[
 \frac1{L_0}\int_0^{L_0}e^{-at}Y(t)\dd t
\]
converge to some $v$. The second equation of~\eqref{eq:slack}, integrated after multiplication by $e^{-at}$ and division by $L_0$, gives $(H-aI)v=0$. Since $q^t v>0$, the simple Perron eigenspace of $-H$ gives $v>0$. For a positive left eigenvector $p$ of $T$ at $a$, integration of the first equation gives
\[
 \frac1{L_0}p^t[e^{-at}X(t)]_0^{L_0}=
 \frac1{L_0}\int_0^{L_0} e^{-at}p^t(UY-f_0)\dd t .
\]
The left side tends to zero and the right side tends to $p^t Uv$. This is impossible because $U\ne0$. Hence $Z(0)=0$, and uniqueness for the linear initial value problem concludes the induction.
\end{proof}

The uniqueness in Lemma~\ref{lem:uniqvar} identifies all limits of difference quotients along the bounded pasts.

\begin{proposition}\label{prop:c1}
Under~\eqref{eq:exist} and~\eqref{eq:sep} the invariant graph is $C^1$.
\end{proposition}

\begin{proof}
Take terminal phases $\xi,\xi+\delta v$, with $\norm v=1$, and divide the differences of the graph histories by $\delta$. On each bounded backward interval the slow differences have consistent short lifts for all sufficiently small $\delta$ by~\eqref{eq:varbound}. The quotients are bounded and equicontinuous there by the differential equations. If $\xi$ and $v$ converge as $\delta\downarrow0$, every locally uniform subsequential limit solves the variational equation at the limiting base point with the limiting terminal direction. This follows by integrating the derivatives along the segments between the two histories. Estimate~\eqref{eq:varbound} passes to the limit.

Lemma~\ref{lem:uniqvar} gives uniqueness for each direction. By linearity of the variational equation and uniqueness, the value of the fast variation at $t=0$ is linear in the terminal slow direction. Compactness of the unit sphere in this fixed dimension gives Fr\'echet differentiability. The same uniform bounds and compactness applied to variational histories as the base point varies give continuity of the derivative.
\end{proof}

\subsection{Analytic systems attaining the bounds}\label{sec:rotation}
The scalar construction~\eqref{eq:scalar} approximates the desired derivative matrix as $\sigma\to0$. To attain the matrix exactly, we now take two real coordinates per fast block, written as a complex number. A change of angle at a point of maximal length permits a nonzero tangential derivative.

Use~\eqref{eq:saturate} on every slow site. For a nonnegative list $c=(c_a)$ write $\Phi(c)=\sum_a c_a\phi_\sigma(x_a)$, and write $C_{ij}$ for the list $((C_a)_{ij})_a$. Take
\begin{equation}\label{eq:rotate}
\begin{aligned}
 G_i={}&(-\gamma_i+\iu\Phi(C_{ii}))z_i
  +\sum_{j:B_{ij}>0} B_{ij} e^{\iu\Phi(C_{ij})/B_{ij}}z_j
  +\eps f_i e^{\iu\Phi(u_{i\cdot})/f_i},\\
 F_a={}&-L_{aa}H_0(x_a)
   -\chi(x_a)\left(\sum_{c\ne a}L_{ac}\phi_\sigma(x_c)
      +\sum_i P_{ai}\beta_\sigma(\im z_i)\right).
\end{aligned}
\end{equation}
The bounds~\eqref{eq:class} hold globally for small $\sigma$, by differentiation and the slow diagonal estimate after~\eqref{eq:slow}. The equilibrium $(0,\eps h)$ belongs to the graph by Theorem~\ref{thm:exist}. Its variational equation in backward time decouples the real fast variations. For the phase and imaginary variations $\xi,\eta$ it is exactly
\begin{equation}\label{eq:exactvar}
 \xi'=A\xi+U\eta,\qquad \eta'=D\eta-V\xi .
\end{equation}

Suppose first that~\eqref{eq:sep} holds. For terminal phase variation $v$ the solution with zero real variation and
\[
 \xi(t)=e^{Tt}v,\qquad \eta(t)=S e^{Tt}v
\]
satisfies~\eqref{eq:exactvar} by~\eqref{eq:ric} and has the rates in~\eqref{eq:varbound}. Thus Lemma~\ref{lem:uniqvar} and Proposition~\ref{prop:c1} give $D\psi(0)v=\iu S v$. This proves sharpness of the first estimate in~\eqref{eq:sharp}. For any nonnegative fast column $w$, start at zero phase with
\[
 z_i(0)=\sqrt{(\eps h_i)^2-\delta^2 w_i^2}+\iu\delta w_i
\]
for small $\delta>0$. The first-order real variation vanishes. In forward time the linearized imaginary error $\eta-S\xi$ solves $(\eta-S\xi)'=-H(\eta-S\xi)$ with initial value $w$. Therefore $e(s)/\delta\to e^{-Hs}w$ at each fixed $s\ge0$. This proves the second sharpness assertion.

To prove minimality, iterate $R\mapsto D^{-1}(V+RA+RUR)$ from zero on the full network. The iterates increase and are bounded by every nonnegative solution, in particular by $S$. Their limit $\widehat S$ solves~\eqref{eq:ric}, with $\sa(-D+\widehat S U)\le\sa(-H)<0$. Hence the proof of Lemma~\ref{lem:assembly} gives~\eqref{eq:sharp} also with $\widehat S$. The derivative just computed implies $S\le\widehat S$.

\subsection{Failure of Lipschitz regularity across components}
To treat equality across components we use positivity of special histories of~\eqref{eq:rotate}. This will also give the nonlinear lower estimates for the H\"older exponents.

\begin{lemma}\label{lem:positive}
Assume~\eqref{eq:exist}. For all sufficiently small $\sigma>0$, the graph history of~\eqref{eq:rotate} through any terminal phase in $[0,\pi/2]^p$ satisfies, in backward time,
\[
 0\le x_a(t)\le\pi/2,\qquad x'_a(t)\ge0,\qquad
 \im z_i(t)\ge0,\qquad \abs{z_i(t)-\eps h_i}\le\sigma\eps (D^{-1}K\one)_i .
\]
\end{lemma}

\begin{proof}
On $[0,L_0]$ in backward time prescribe an arbitrary continuous path of phases in the cube. Solve for $z$ from $\eps h$ at $L_0$ towards $0$, that is, in forward physical time. Estimate~\eqref{eq:track} gives $\abs z\le\eps h$. In the equation for $z-\eps h$ the extra terms relative to the unrotated equation have lengths bounded by $\sigma\eps K\one$ since $\abs{e^{\iu v}-1}\le\abs v$. Positive comparison gives the stated distance bound. Choose $\sigma$ small enough that all real parts are positive and the off-diagonal rotation angles and source angles lie in $[0,\pi/2]$. The equations for the imaginary parts then have nonnegative off-diagonal terms and nonnegative sources, including the terms involving the real parts. Thus $\im z_i\ge0$.

With this $z$ path solve the phases backwards from their specified values at $0$. The cube is invariant in that direction, since the derivative is nonnegative in the cube and vanishes at the upper face of each coordinate. This defines a continuous map of the space of cube-valued paths into itself, with a common Lipschitz bound on its outputs at the given index. Composing with piecewise linear interpolation on a finite grid gives a fixed point on the interpolated paths by Brouwer's theorem. As the mesh tends to zero the interpolation errors of the outputs tend uniformly to zero. Compactness then gives a fixed point for the original map. Finally let $L_0\to\infty$ and use local compactness and uniqueness from Theorem~\ref{thm:exist}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:lip}]
It remains to exclude guaranteed Lipschitz regularity when~\eqref{eq:sep} fails. Suppose the graph of~\eqref{eq:rotate} is Lipschitz at zero. Take terminal phases $\delta\one$, subtract the equilibrium and divide by $\delta$. The initial variations are bounded by hypothesis. By continuous differentiability of the flow on each finite interval, a subsequence gives a solution of~\eqref{eq:exactvar} on the entire backward half-line. Lemma~\ref{lem:positive} gives $\xi,\eta\ge0$ there, and $\xi(0)=\one$.

On each mixed component, suppressing the component index, we claim $\eta\ge S\xi$ for the local $S$. Indeed the external terms from~\eqref{eq:external} with $\xi,\eta$ in place of $X,Z$ give
\begin{equation}\label{eq:positivevar}
 \xi'=A\xi+U\eta+F_0,\qquad \eta'=D\eta-V\xi-G_0 .
\end{equation}
Integrating the second equation from the right and discarding nonnegative terms yields
\[
 \eta(t)\ge\int_0^\infty e^{-Ds}V\xi(t+s)\dd s .
\]
If $\eta\ge S_k\xi$, the first equation gives $\xi(t+s)\ge e^{T_k s}\xi(t)$. By~\eqref{eq:iterate} we obtain $\eta\ge S_{k+1}\xi$ and hence the claim.

Now let $i\sto j$ with $a_i\ge b_j$. Component $i$ has slow blocks and $j$ has fast blocks. Every slow coordinate in $i$ is bounded below by a positive multiple of $e^{a_i t}$, since $\xi_i(t)\ge e^{T_i t}\one$ and $\one$ dominates a positive multiple of the Perron vector. The same holds for the fast coordinates there by $S_i>0$ if $i$ is mixed. Such bounds propagate to every coordinate on the path at sufficiently late times. For a slow receiver integrate its equation over $[t-1,t]$, and for a fast receiver integrate from $t+1$ to $t$, retaining its diagonal factor $e^{-\gamma_k s}$ and the indicated incoming edge. Each operation preserves the lower bound up to a fixed positive factor.

In component $j$, the nonnegative vector $Y=\eta_j-S_j\xi_j$ satisfies
\[
 Y'=H_jY-G_0-S_jF_0 .
\]
For a pure fast component take $Y=\eta_j$ and only $G_0$. A positive left eigenvector $q$ of $H_j$ at $b_j$ satisfies $q^t(G_0+S_jF_0)\ge c e^{a_i t}$ at late times by the last edge into $j$. Consequently
\[
 \frac{\mathrm d}{\mathrm dt}\big(e^{-b_jt}q^tY(t)\big)
       \le-c e^{(a_i-b_j)t},
\]
contradicting nonnegativity on the half-line. This includes $a_i=b_j$.
\end{proof}

\section{The exact modulus of continuity along a path}\label{sec:powers}

An incoming difference can become order one far back in the history. Its influence at the terminal phase depends on both the time of that transition and the shape of the difference before the transition. For Theorems~\ref{thm:power} and~\ref{thm:forget} we estimate the response to inputs on a finite interval, with slow data at the left and fast data at the right. When only one rate is admissible, retaining both boundary conditions will be essential even for the order of the logarithm.

\subsection{Response on a finite interval}
Fix one component satisfying~\eqref{eq:exist}. In backward time on $[0,R]$ consider the linear system
\begin{equation}\label{eq:twoend}
 v'=Av+Uw+F,\qquad w'=Dw-Vv-G,\qquad v(0)=v_0,\quad w(R)=w_R ,
\end{equation}
with the local matrices. Write $\mathcal L_R$ for the map from these data to $(v,w)$, including only the variables present. Inputs are piecewise continuous. The map exists, is positive and bounds every pair satisfying~\eqref{eq:diff} with the same or smaller data. Indeed the positive parts of the differences satisfy~\eqref{eq:diff} with zero inputs, by the signs of the off-diagonal terms. Lemma~\ref{lem:comp} then applies. For existence, the linear map from $w(0)$ to $w(R)$ with the other data zero has zero kernel by comparison in both directions. It is therefore onto. For nonnegative data with $w_R=0$, lengthening the interval with nonnegative inputs can only increase the solution on the original interval.

The two boundary inputs already differ when $A=U=V=1$, $D=3$ and $F=G=0$. The only admissible rate is $2$. Put $(\bar v,\bar w)=e^{-2t}(v,w)$. Then $\bar v'=\bar w'=\bar w-\bar v$ is constant. Imposing both boundary conditions gives
\[
 \binom{\bar v(t)}{\bar w(t)}
 =\frac{v_0}{1+R}\binom{1+R-t}{R-t}
  +\frac{e^{-2R}w_R}{1+R}\binom{t}{1+t}.
\]
After removing $v_0$, the first column has maximum norm $(1+R-t)/(1+R)$. Its order is one near the left end and in the middle third, and $R^{-1}$ within bounded distance of the right end. For the second column, after removing $e^{-2R}w_R$, the factor is $(1+t)/(1+R)$. Thus the first column starts with $(d_L,d_M,d_R)=(0,0,-1)$ in Definition~\ref{def:log}, the second with $(-1,0,0)$ in Definition~\ref{def:faststart}.

Starting from the first column with $(\eta,r)=(2,1)$, let the next interval be $[0,1]$ (purely fast), $\{1\}$ or $\{2\}$. By~\eqref{eq:path}--\eqref{eq:logtable}, the corresponding tuples $(r',d_L',d_M',d_R')$ on these paths are
\[
 (\tfrac12,-\tfrac12,-\tfrac12,-\tfrac12),\qquad
 (\tfrac12,-\tfrac32,-\tfrac12,-\tfrac12),\qquad
 (1,1,2,1).
\]
In both drops to rate $1$ the right power $d_R=-1$ is halved. For $\{1\}$ the left power falls by one more unit. At $\{2\}$ the left power rises to $d_M+1=1$. Thus for $\ell=\log(1/\delta)$ the three paths contribute orders $\delta^{1/2}\ell^{-1/2}$, $\delta^{1/2}\ell^{-3/2}$ and $\delta\ell$, respectively, before comparison with other paths. The second column starts with $(\eta,r)=(2,2)$ and $d_R=0$, so the continuation to $[0,1]$ gives $(1,0,0,0)$.

For a mixed component put
\begin{equation}\label{eq:green}
 \begin{aligned}
 J_R(t,u)&=
 \begin{cases}
 1,& a<b,\\
 \dfrac{(1+\min(t,u))(1+R-\max(t,u))}{1+R},& a=b ,
 \end{cases}\\
 P_R(t,u)&=J_R(t,u)
   \begin{cases} e^{a(t-u)},&u\le t,\\ e^{b(t-u)},&u>t .\end{cases}
 \end{aligned}
\end{equation}
The factor $J_R$ describes how the opposite boundary limits growth at a double rate.

\begin{lemma}\label{lem:green}
There are $K,C,c>0$ independent of $R\ge2K+2$ with the following properties for a mixed component. For an input equal to one in a single row of $F$ or $G$ on $[u,u+1]\subset[0,R]$ and zero other data, each output at $t$ is at most $C P_R(t,u)$. It is at least $c P_R(t,u)$ if $t$ and the input interval belong to $[K,R-K]$. For boundary data $v_0=\one$ or $w_R=\one$ alone the same estimates hold with $u=0$ or $u=R$ respectively, requiring only $K\le t\le R-K$ for the lower bounds.
\end{lemma}

\begin{proof}
We reduce the system to exit and occupation probabilities, then estimate the expected time spent in a unit interval. The process is a finite-state Markov-modulated fluid as in~\cite[\S8]{LN}. We give the estimates with constants uniform in the interval length.

\partproof{Step 1. The weighted equations and exits.}
Let $p>0$ satisfy $W(a)p=0$, let $E=\diag(p)$ and set $Q=E^{-1}W(a)E$. This is an irreducible Markov generator. A particle in state $i$ moves with velocity $s_i=-1$ in a slow state and $s_i=1$ in a fast state. Its state changes with generator $Q$. Stop on reaching the left boundary in a slow state or the right boundary in a fast state. The expected stopping time for each fixed interval is finite, since an interval of time $R$ without a jump suffices and has a uniformly positive probability at fixed $R$.

The column $f(t)=e^{-at}E^{-1}\binom{v(t)}{w(t)}$ satisfies
\[
 \diag(s) f'(t)+Q f(t)=-e^{-at}E^{-1}\binom{F(t)}{G(t)} .
\]
Thus $f_i(t)$ is the expected boundary datum in these coordinates plus the expected integral of the positive source on the right with the minus sign removed. Indeed integrating one row along its straight flight with factor $e^{Q_{ii}v}$ at elapsed time $v$ gives the identity up to the first jump or exit. Iteration gives the assertion by finite mean exit time and bounded jump rates. In particular a solution with zero source is the expectation of its boundary values. This holds on any subinterval.

Write $\pi_R(t,i)$ for the probability of exit at the right. If $a<b$, the positive harmonic column $e^{(b-a)t}E^{-1}p_b$, where $W(b)p_b=0$, gives
\[
 \pi_R(t,i)\le C e^{-(b-a)(R-t)} .
\]
It gives the reverse inequality up to a constant for $t\ge K$ by subtracting the bounded left boundary term. For $t\le R-K$ the left exit probability is at least $1/2$ for large fixed $K$.

If $a=b$, let $\pi$ be the stationary row of $Q$. Differentiating the simple Perron eigenvalue of $W(y)$ at its minimum gives $\pi s=0$, since $W'(a)=\diag(s)$. Hence $Qh=-s$ has a solution. The harmonic column $t\one+h$ gives the zero-drift exit identity of~\cite[Lemma~8.3]{LN} in this setting. In particular
\begin{equation}\label{eq:ruin}
 \abs{R\pi_R(t,i)-t}\le 2\norm h_\infty .
\end{equation}
Thus the probabilities of exiting at the two ends are bounded above by constants times $(1+R-t)/(1+R)$ and $(1+t)/(1+R)$ respectively. The lower estimates hold away from the opposite ends. Undoing the weights gives the boundary assertions in both cases.

\partproof{Step 2. Time spent near a source.}
Starting at the unit interval $I=[u,u+1]$, count visits as follows. A visit lasts until exit from the band $[u-D_0,u+1+D_0]$ or from the full interval, whichever comes first. After leaving the band a new visit begins at the next return to $I$. Take $D_0$ fixed and sufficiently large for the exit estimates of Step~1. Each visit has bounded mean duration by the no-jump estimate at this fixed length. When the band lies strictly inside $[0,R]$, the expected time during a visit spent in $I$ in any prescribed state is bounded below by a positive constant. Indeed from any state one can reach a state moving towards the center within time $1/16$ with uniformly positive probability by irreducibility. A flight to within $1/8$ of the center, followed by a switch to the prescribed state within $1/16$ and no jumps for $1/8$, suffices. When already within $1/8$ of the center it suffices to switch directly to the prescribed state on that time scale. Such switches can use a finite sequence of jumps, each of which can occur within an arbitrarily short positive time with positive probability.

In the strict case there is a probability bounded below of leaving the band on the left and never returning to $I$, or exiting the full interval first. To see this, switch to a left-moving state in unit time and keep that state long enough to travel across the band. After leaving it, return before left exit has probability at most $C e^{-(b-a)D_0}$ by Step~1. Hence the expected number of visits is bounded.

In the critical case put $d_I=1+\min(u,R-u-1)$. The probability of no further visit is at least $c/d_I$. Choose the nearer end and use a flight as in the strict case towards it. If the full interval extends beyond the band on that side,~\eqref{eq:ruin} on the intervening interval gives the lower bound, taking $D_0>2\norm h_\infty+1$. If the band lies strictly inside, the probability of no further visit is also at most $C/d_I$, by~\eqref{eq:ruin} after either band exit. These conditional bounds apply at every visit. Summing the geometric bounds gives at most $C d_I$ visits in expectation and at least $c d_I$ for an interior band. For the latter bound use the first visit alone if $C/d_I\ge1$. Multiplying the conditional time estimates per visit by the probabilities of starting the successive visits gives the same orders for expected occupation.

Lastly, from $t<u$ the probability of reaching $I$ is the right exit probability on $[0,u]$. From $t>u+1$ it is the left exit probability on $[u+1,R]$. It is one in $I$ itself, apart from immediate stopping at a boundary. In the critical case multiplication by $d_I$ gives, for example when $t<u$,
\[
 d_I\frac{1+t}{1+u}\asymp\frac{(1+t)(1+R-u)}{1+R}.
\]
From the right the analogous factors are $d_I(1+R-t)/(1+R-u)$. In the strict case the factors are $e^{-(b-a)(u-t)}$ from the left and one from the right. Here each comparison from below is used only in the stated interior range. Since the weight at the source varies by at most $e^a$ across $I$, multiplication by $e^{a(t-u)}$ gives~\eqref{eq:green} and proves the lemma.
\end{proof}

On a pure component we use the corresponding one-sided exponential in~\eqref{eq:green}, with $J_R=1$, and zero on the unused side. Indeed~\eqref{eq:twoend} then uses $e^{A(t-u)}$ for $u\le t$ or $e^{-D(u-t)}$ for $u\ge t$. Each entry has the indicated upper bound and a matching lower bound at separation at least one, by irreducibility and the simple dominant eigenvalue.

\subsection{Propagation of the powers and logarithms}
We now evaluate the response to an incoming difference. We use $Q$ for a scalar function in the remainder of this section. Take a large parameter $\ell$ and put $\delta=e^{-\ell}$. For phase increments $\delta$ will be their size, while for initial fast errors $\ell$ will be the elapsed time. To write the estimates for Definitions~\ref{def:path} and~\ref{def:log}, set
\begin{equation}\label{eq:indexchange}
 g=d_R,\qquad k=d_M-d_L,\qquad l=d_M-d_R .
\end{equation}
The table preserves $k,l\in\Z_{\ge0}$. Define
\begin{equation}\label{eq:profile}
 h_Q=\frac{r\ell-g\log\ell}{\eta},\qquad
 Q(t)=\begin{cases}
 e^{-\eta(h_Q-t)}
    \left(\dfrac{1+t}{1+h_Q}\right)^k(1+h_Q-t)^l & 0\le t\le h_Q,\\
 1 & t>h_Q .
 \end{cases}
\end{equation}
Here $h_Q\asymp\ell$, the functions are uniformly bounded, and their values at times a bounded distance apart are comparable. In particular
\begin{equation}\label{eq:profilezero}
 Q(0)\asymp\delta^r\ell^{g+l-k}=\delta^r\ell^{d_L}.
\end{equation}
More generally, $e^{-\eta t}Q(t)$ has order $\delta^r\ell^{d_M}$ in the middle third of $[0,h_Q]$ and $\delta^r\ell^{d_R}$ within a fixed distance of $h_Q$. All constants in these comparisons are independent of $\delta$. There are only finitely many component paths.

\begin{lemma}\label{lem:profile}
At a starting component use the initial indices to define $Q_+$. Give~\eqref{eq:twoend} the data $v_0=\delta\one$ for a slow start (Definition~\ref{def:path}) or $w_R=\one$ for a fast start (Definition~\ref{def:faststart}). At a subsequent component with incoming function $Q$ use~\eqref{eq:path} and~\eqref{eq:logtable} to define $Q_+$, and give a single row of $F$ or $G$ the input $Q$ from any fixed time $t_0\ge0$ onwards. All other data are zero. In both cases set $R=h_{Q_+}$.
\begin{enumerate}
\item Every output is at most $C Q_+(t)$ on $[0,R]$ and at least $c Q_+(t)$ on $[K_1,R-K_1]$ for some fixed $K_1,c,C>0$.
\item Data $w_R=\one$ alone, when present, yield outputs at most $C Q_+(t)$. The same upper bound holds with zero boundary data and input $Q_+^{3/2}$ in all rows.
\end{enumerate}
\end{lemma}

\begin{proof}
\partproof{(1)}
For slow starts,~\eqref{eq:green} gives the comparison with $\delta e^{at}$ if $a<b$ and with $\delta e^{at}(1+R-t)/(1+R)$ if $a=b$. These are comparable to~\eqref{eq:profile} with the stated initial indices. For a fast start $R=\ell$ and the corresponding expressions are $e^{-b(R-t)}$ and $e^{-b(R-t)}(1+t)/(1+R)$, respectively. They agree with~\eqref{eq:profile} by~\eqref{eq:faststart}.

For a subsequent component write $h=h_Q$. From the table, $R\le h$ for large $\ell$ and $R\asymp h\asymp\ell$. By Lemma~\ref{lem:green} it suffices for the upper bound to estimate
\begin{equation}\label{eq:propint}
 \int_0^R P_R(t,u)Q(u)\dd u .
\end{equation}
Indeed on each unit interval both factors vary by bounded ratios for a mixed component. A final partial interval can be covered by the last unit interval. For a lower bound use only whole unit intervals after $t_0$ and away from the two ends. For pure components use the appropriate half of the integral, retaining separation at least one for lower bounds. The following estimates give both comparisons, with $K_1$ chosen large enough for the indicated lower integrations.

\partproof{Case 1. $\eta<a$ or $\eta>b$.}
If $\eta<a$,~\eqref{eq:propint} is bounded by a constant times
\[
 e^{at} Q(0) J_R(t,0).
\]
Indeed $Q(u)\le Q(0)e^{\eta u}(1+u)^k$, $J_R(t,u)\le (1+u)J_R(t,0)$, and the residual exponential is at most $e^{-(a-\eta)u}$. Integration on one fixed interior unit interval before $t$ gives the lower estimate. The factor $J_R(t,0)$ is one in the strict case and $(1+R-t)/(1+R)$ in the critical case. Substitution of~\eqref{eq:profilezero} gives the first row in each group of~\eqref{eq:logtable}.

If $\eta>b$, then $R=h$. The corresponding expression is
\[
 e^{-b(R-t)}J_R(t,R).
\]
Here $Q(u)\le e^{-\eta(R-u)}(1+R-u)^l$ and the residual exponential is at most $e^{-(\eta-b)(R-u)}$. Use $J_R(t,u)\le(1+R-u)J_R(t,R)$ and take a fixed interior unit interval a bounded distance from $R$ for the lower bound. At $a=b$ the extra factor is $(1+t)/(1+R)$. Since $e^{-bR}=\delta^{rb/\eta}\ell^{gb/\eta}$, this gives the last row in each group.

\partproof{Case 2. $a<\eta<b$.}
Again $R=h$. After division by $Q(t)$ the integrand is bounded by a polynomial in $1+|u-t|$ times an exponential decaying in $|u-t|$. The lower estimate uses a unit interval at bounded distance from $t$ on an available side. Thus the indices are unchanged.

\partproof{Case 3. Exactly one endpoint equals $\eta$.}
For $\eta=a<b$ the part $u\le t$ is bounded above by a constant times
\[
 e^{-a(h-t)} (1+t)^{k+1}\ell^{l-k}.
\]
This is a lower bound up to a constant on the interior by integrating over $t/4\le u\le t/2$. The other side, when present, satisfies the upper bound by $b>a$. Since $R=h-(l+1)\log\ell/a$, the expression is comparable to $Q_+(t)$ with $(g',k',l')=(g+l+1,k+1,0)$ by~\eqref{eq:indexchange}.

For $\eta=b>a$ we have $R=h$. The part $u\ge t$ is bounded by a constant times
\[
 e^{-b(R-t)}(1+R-t)^{l+1},
\]
with the reverse bound on the interior by using the middle half of $[t,R]$. The part $u<t$, if present, satisfies the upper bound by $b>a$. This gives $(g',k',l')=(g,0,l+1)$.

\partproof{Case 4. $\eta=a=b$.}
Here $R=h-(l+1)\log\ell/a$. After extracting $e^{-a(h-t)}$ the integral is bounded by
\[
 C (1+t)(1+R-t)\ell^l .
\]
Indeed $J_R(t,u)\le(1+t)(1+R-t)/(1+R)$. On $R/3\le u\le 2R/3$ this last bound for $J_R$ is comparable to its actual value, and $(1+u)/(1+h)\asymp1$, $1+h-u\asymp\ell$. This gives the lower estimate and $(g',k',l')=(g+l+1,1,1)$.

\partproof{(2)}
Write $(\bar\eta,\bar r,\bar g,\bar k,\bar l)$ for the indices of $Q_+$. We have $a\le\bar\eta\le b$. In the strict case with $\bar\eta=b<\infty$ we have $\bar k=0$. At a singleton $\bar k\le1$. Thus the right boundary estimate follows from $P_R(t,R)\le C Q_+(t)$, using exponential decay to absorb $(1+R)/(1+t)\le1+R-t$ when $\bar\eta<b$.

For the distributed source divide the integrand in~\eqref{eq:propint}, with $Q_+^{3/2}$ in place of $Q$, by $Q_+(t)$. For $u\le t$, $P_R(t,u) Q_+(u)/Q_+(t)$ is bounded by $(1+R-u)^{\bar l+1}$ since $\bar\eta\ge a$. For $u\ge t$ and $a<b$ the ratio is bounded. Indeed either $b>\bar\eta$ absorbs $(1+u-t)^{\bar k}$ or $\bar k=0$. For $u\ge t$ and $a=b$, the factor $(1+t)/(1+R)$ in $J_R$ absorbs $((1+u)/(1+t))^{\bar k}$, leaving at most $1+R-u$. In all cases the remaining factor
\[
 Q_+(u)^{1/2}\le e^{-\bar\eta(R-u)/2}(1+R-u)^{\bar l/2}
\]
gives a bounded integral independently of $R$.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:power}]
We estimate~\eqref{eq:diff} in component order. A component with no slow ancestor, including itself, has zero distances by Lemma~\ref{lem:comp} on the infinite interval. On every other component we bound all distances by a constant times the sum of~\eqref{eq:profile} over the paths arriving there, including local starts. All distances are bounded independently of $\delta$ by the product dimensions and radii.

Use~\eqref{eq:twoend} up to the smallest of the arriving horizons $R=h_{Q_+}$. The boundary value of $Z$ at this time is bounded by a constant, so Lemma~\ref{lem:profile}\textup{(2)} bounds its contribution using a minimizing path. For each input and local start take the solution with zero right boundary and extend its interval to its own horizon, which can only increase the result. Now apply Lemma~\ref{lem:profile}\textup{(1)} to the external terms~\eqref{eq:external} and to the local terminal phases. Beyond $R$ the minimizing path already contributes one. This proves the induction. Equation~\eqref{eq:profilezero} at the fast sites gives~\eqref{eq:holder}, since any larger power of $\delta$ absorbs a fixed power of $\ell$.
\end{proof}

\subsection{A matching analytic lower bound}
We return to the single analytic system~\eqref{eq:rotate}. Reducing all its linear gains by a fixed factor could alter the endpoint rates. Instead we estimate the nonlinear errors by powers strictly larger than one and use Lemma~\ref{lem:profile}\textup{(2)}.

Use histories with terminal phase in $[0,\pi/2]^p$, write $y=\im z$, and recall Lemma~\ref{lem:positive}. We first bound the loss in the real parts in terms of the imaginary parts. The matrices in the next lemma are those of the full network.

\begin{lemma}\label{lem:gain}
One can fix $\sigma>0$ small enough in~\eqref{eq:rotate} so that on these histories
\begin{equation}\label{eq:realcontrol}
 |z_i-\eps h_i|\le C\sqrt{y_i}.
\end{equation}
There are constants $C_0>0$ and $c_0>0$ such that, with $v=\min(u,c_0)$ and $g_0(u)=v-C_0 v^{3/2}$ for $u\ge0$, the function $g_0$ is nonnegative and nondecreasing and
\begin{equation}\label{eq:realclip}
 \begin{aligned}
 x'_a&\ge (A g_0(x)+U g_0(y))_a &&\text{when }x_a\le c_0,\\
 -y'_i&\ge-\gamma_i y_i-C_0 y_i^{3/2}+(B g_0(y)+V g_0(x))_i .
 \end{aligned}
\end{equation}
The function is applied entrywise and derivatives are in backward time.
\end{lemma}

\begin{proof}
Choose $0<\tau<1$ sufficiently close to one that $\Gamma-B/\tau$ has all eigenvalues in the open right half-plane. Then choose $\sigma$ so small that $\re z_i\ge\eps h_i/2$ by Lemma~\ref{lem:positive} and the cosines of the off-diagonal rotation angles are at least $\tau$. The sines of the source and edge angles are bounded below by a fixed positive multiple of their arguments, and $\phi_\sigma(x)\ge c x$ on $[0,\pi/2]$. Integrating the imaginary equations from the past, and using the length comparison with $(0,\eps h)$ for the second estimate, gives
\begin{equation}\label{eq:positiveconv}
 \begin{aligned}
 y(t)&\ge c\int_0^\infty e^{(-\Gamma+\tau B)s} V x(t+s)\dd s ,\\
 \abs{z(t)-\eps h}&\le\int_0^\infty e^{(-\Gamma+B)s} V x(t+s)\dd s .
 \end{aligned}
\end{equation}
Each entry of $e^{(-\Gamma+B)s}$ is at most the geometric mean of the corresponding entries with $B$ replaced by $\tau B,B/\tau$. Indeed after a common diagonal shift, an entry of the exponential with $\theta B$ has a series in $\theta$ with nonnegative coefficients. Apply Cauchy--Schwarz to the series. A second Cauchy--Schwarz inequality in the sum and integral of~\eqref{eq:positiveconv} gives~\eqref{eq:realcontrol}, since the integral with $B/\tau$ is uniformly bounded.

For a slow row let $m=(Ax+Uy)_a$ and $P=x'_a$. For a fast row let $m=(By+Vx)_i$ and $P=-y'_i+\gamma_i y_i$. In either case $P\ge c m$ for a fixed $c>0$, in the slow case for $x_a$ sufficiently small. We also have
\begin{equation}\label{eq:gainerror}
 P\ge m-C m^{3/2}-C e^{3/2},
\end{equation}
where $e=0$ on the slow row and $e=y_i$ on the fast row. On the slow row this follows from~\eqref{eq:saturate}, since $A_{aa}>0$. On the fast row the imaginary input from $j\ne i$ is
\[
 B_{ij}\big(y_j\cos\theta+\re z_j\sin\theta\big),\qquad
 \theta=\Phi(C_{ij})/B_{ij}
\]
when $B_{ij}>0$. Both $y_j$ and each phase occurring in $\theta$ are bounded by a constant times $m$, since $h_j>0$. Taylor's inequality and~\eqref{eq:realcontrol} give an error $O(m^{3/2})$ from its linear part. The source angle has the same estimate. The diagonal frequency gives in addition $O(m\sqrt{y_i})$, bounded by $C(m^{3/2}+y_i^{3/2})$. This proves~\eqref{eq:gainerror}.

Choose $m_0>0$ such that $m-C m^{3/2}$ is increasing on $[0,m_0]$. Truncate each input in $m$ at $c_0$ and denote the result by $\tilde m$. For $m\le m_0$ we can replace $m$ by $\tilde m$ in~\eqref{eq:gainerror}. For $m>m_0$ use $P\ge c m$ and take $c_0$ so small that $\tilde m\le c m_0$. For a row with weights $w_j$,
\[
 \left(\sum_j w_j v_j\right)^{3/2}
 \le\left(\sum_j w_j\right)^{1/2}\sum_j w_j v_j^{3/2}.
\]
Taking $C_0$ sufficiently large and decreasing $c_0$ further for monotonicity gives~\eqref{eq:realclip}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:power}]
We prove along any single path that all its current coordinates $x_a,y_i$ are bounded below by a positive multiple of the current function $Q(t)$ for $t$ above some fixed time. Constants and this time can depend on the path.

In a starting component let $v,w$ be the response to the initial slow data of Lemma~\ref{lem:profile}. At a subsequent component choose an edge from the preceding one. By induction and monotonicity of $g_0$, this edge supplies at least $c Q(t)$ to its receiving row in~\eqref{eq:realclip} once $t\ge t_0$ for a fixed $t_0$. Here $Q$ denotes the incoming function, which is uniformly bounded, and $g_0(u)\ge c\min(u,c_0)$. Use the response $v,w$ to $Q$ in this row from $t_0$ onwards as in Lemma~\ref{lem:profile}.

In either case write $Q_+$ for the new function and $R=h_{Q_+}$. Let $\tilde v,\tilde w$ be the solution of~\eqref{eq:twoend} with zero boundary data and all input entries equal to $Q_+^{3/2}$. For a constant $C_1$ and a small $\lambda>0$ compare the actual history to
\begin{equation}\label{eq:subsolution}
 (\hat v,\hat w)=\lambda(v,w)-C_1\lambda^{3/2}(\tilde v,\tilde w).
\end{equation}
We claim that $x\ge\hat v$, $y\ge\hat w$ on the component. Indeed $\hat v,\hat w$ are bounded above by $C\lambda Q_+\one$ by positivity and Lemma~\ref{lem:profile}. Choose $\lambda$ small enough that this upper bound is below $c_0$ and the actual boundary and external data dominate the scaled data. For an internal coordinate $z_0$ of the nonnegative columns $x,y$ with comparison value $v_*$ from~\eqref{eq:subsolution},
\[
 v_*-g_0(z_0)\le (v_*-z_0)_+ + C' \lambda^{3/2}Q_+^{3/2}.
\]
This follows by monotonicity and by using the formula for $g_0$ up to $(v_*)_+$. Where $\hat w_i>y_i$, the term $C_0 y_i^{3/2}$ has the same error bound. Taking $C_1$ larger than the sums of these error constants in every row, the positive parts $(\hat v-x)_+,(\hat w-y)_+$ therefore satisfy~\eqref{eq:diff} with zero inputs. The correction in~\eqref{eq:subsolution} subtracts $C_1\lambda^{3/2} Q_+^{3/2}$ from each source. At zero the derivatives of the positive parts vanish almost everywhere. Both boundary discrepancies have zero positive part. Lemma~\ref{lem:comp} proves the claim.

With this fixed $C_1$, Lemma~\ref{lem:profile} gives a lower bound $c\lambda Q_+$ in every row on $[K_1,R-K_1]$ by further decreasing $\lambda$. At $R-K_1$ the bound is uniformly positive. If slow variables are present, they retain that lower bound by monotonicity. Each fast variable in a mixed component is reached from a slow variable by a final sequence of fast edges, so~\eqref{eq:positiveconv} extends the positive lower bound to all later times. In a pure fast component $R=h_Q$, so the incoming coordinate itself stays bounded below for $t\ge R-K_1$. Integrating the imaginary equations from $t+1$ to $t$ along the incoming and internal fast edges, with the positive coefficients used in~\eqref{eq:positiveconv}, gives the same conclusion. This completes the induction.

Take a path attaining $r_*,d_*$ and a fast site $i$ in its last component. At a fixed $t_*$ we have $y_i(t_*)\ge c Q(t_*)$ for the final function. All imaginary inputs in forward time are nonnegative, so
\[
 \abs{z_i(0)-\eps h_i}\ge y_i(0)\ge e^{-\gamma_i t_*}y_i(t_*)
                   \ge c' Q(0).
\]
Equation~\eqref{eq:profilezero} gives the matching lower estimate. If there is no such path the upper-bound induction gave zero distances. The assertion on H\"older exponents follows since every positive power of $1/\delta$ dominates every fixed power of $\log(1/\delta)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:blockmod}]
For the upper estimate first vary just one slow block $a$. The upper-bound induction now has starts only at its component. It gives the asserted bound at $i$, including zero if no path arrives. Changing the slow blocks one at a time and using the triangle inequality gives~\eqref{eq:blockmod} with a factor at most the number of blocks.

For the lower estimate take the terminal phases to be the entire column $(\delta_a)_a$. Fix $a$ with $\delta_a>0$. We have $x_a(t)\ge\delta_a$ throughout the past. At a fixed time $t_0$ all slow coordinates in its component are at least $c\delta_a$, independently of the other terminal phases in the cube. Indeed a lower bound $c\delta_a$ for all times beyond a fixed one passes along each fast input edge by integration from $t+1$ to $t$ in the imaginary equations. For a slow receiver,~\eqref{eq:realclip} gives a derivative at least $c'\delta_a$ until the receiver reaches $c_0$, and we can integrate over one unit of backward time. Strong connectivity proves the assertion.

Start the lower-bound induction at $t_0$ using size $\delta_a$ with the multiplier $\lambda$ in~\eqref{eq:subsolution} decreased if necessary. All omitted inputs are nonnegative. The fixed time translation changes the final lower bound only by a constant, by integration to time zero on the last fast coordinate. This gives the lower bound for each reachable pair. Taking the maximum proves the simultaneous assertion.
\end{proof}

\subsection{Sharp decay from the initial fast variables}
The two ends of~\eqref{eq:twoend} play different roles at a singleton interval. In the estimate from $w_R$ it is the factor $1+t$ that is small near the phase at which the error is measured. This accounts for the initial power $-1$ in~\eqref{eq:faststart}.

\begin{proof}[Proof of Theorem~\ref{thm:forget}]
We first give the upper estimate. For the lower estimate we construct one finite history and compare it separately with every path from either end.

\partproof{Step 1. Upper estimate.}
By Corollary~\ref{cor:blockmod} it suffices to estimate the error at $x(s)$. Compare the trajectory with the graph trajectory through that phase. In backward time $X(0)=0$ and $Z(s)$ is bounded by twice the column of radii. Use $\ell=s$ and only fast starts in the upper-bound induction of Theorem~\ref{thm:power}. Indeed a component with fast variables now has its own start of horizon $s$, and each subsequent horizon along a path is no larger than the preceding one by Lemma~\ref{lem:profile} and its proof. Thus we may use the shortest arriving horizon as before, bounding the right boundary there by the product diameters. With no arriving path a pure slow component has zero difference. By~\eqref{eq:profilezero} the sum at site $i$ and $t=0$ is at most $C E_i(s)$.

\partproof{Step 2. A finite positive history.}
Use~\eqref{eq:rotate} on $0\le t\le s$ in backward time. Prescribe
\[
 x_a(0)=\delta_a,\qquad z_i(s)=\eps h_i e^{\iu\omega}
\]
for a fixed sufficiently small $\omega>0$. As in Lemma~\ref{lem:positive}, a finite history exists in the cube with $x'\ge0$ and $y=\im z\ge0$. In fact the length comparison for a prescribed phase path has just the additional term $e^{-D(s-t)}|z(s)-\eps h|$. This is uniformly small with $\omega$, so the same argument for positive real parts, imaginary parts and the fixed point applies.

Lemma~\ref{lem:gain} holds on this interval with constants independent of $s$ and the terminal phases. In~\eqref{eq:positiveconv} truncate both integrals at $s-t$ and add respectively
\[
 e^{(-\Gamma+\tau B)(s-t)} y(s),\qquad
 e^{-D(s-t)}\abs{z(s)-\eps h}.
\]
The same Cauchy--Schwarz estimate applies to the extra terms, since $|z_i(s)-\eps h_i|^2/y_i(s)$ is bounded and $e^{(-\Gamma+B/\tau)(s-t)}$ is bounded. This proves~\eqref{eq:realcontrol} and hence~\eqref{eq:realclip} here. Also $y_i(t)\ge e^{-\gamma_i(s-t)}y_i(s)$, so all $y_i$ are uniformly positive on the last unit of the interval.

\partproof{Step 3. Lower estimates from both ends.}
For a fast start take the data $w_R=\one$, $R=\ell=s$ in Lemma~\ref{lem:profile}. For a slow start with $\delta_a>0$, first pass to the fixed time $t_0$ in the proof of Corollary~\ref{cor:blockmod}. That argument only uses a fixed number of unit intervals and holds for all large $s$. Shift the origin to $t_0$ and use $\ell=\log(1/\delta_a)$. Denote the remaining length by $S_0$, equal to $s$ for a fast start and $s-t_0$ for a slow one.

Along either kind of path, form the subsolution~\eqref{eq:subsolution} at each component on its full prescribed interval $[0,R]$. Compare only on $[0,\min(R,S_0)]$. The left data are dominated by construction. If $R<S_0$, the right comparison value is zero. If $R\ge S_0$, each actual fast value $y_i$ at the right end is the fixed positive $\eps h_i\sin\omega$, whereas the subsolution is at most $C\lambda Q_+\le C'\lambda$. Thus a sufficiently small $\lambda$ gives the right boundary comparison even when the history ends before the prescribed horizon. The proof with positive parts after~\eqref{eq:subsolution} now gives the lower bound $c Q_+$ on $[K_1,\min(R-K_1,S_0)]$.

When $S_0>R-K_1$, the bound extends to $S_0$ as in Theorem~\ref{thm:power}. Slow phases remain nondecreasing. For fast sites at least one unit before $S_0$, integrate along the final fast edges using only that unit, subdividing it among the edges if needed. In a pure fast component the incoming bound is uniformly positive there since $R=h_Q$, and in a mixed component the internal slow phases already have a positive lower bound. Within one unit of $S_0$ use Step~2. This proves the induction up to the available time. All fixed lower cutoffs can be met by taking $s$ large and the nonzero $\delta_a$ small, since there are finitely many paths.

As in the proof of Theorem~\ref{thm:power}, integrate the last fast coordinate back to $t=0$ from a fixed time. For each $i$ this gives all the lower estimates from~\eqref{eq:profilezero} on the same trajectory. Since $\psi(0)=\eps h$, they imply the reverse of~\eqref{eq:forget}.
\end{proof}

\section{Uniform estimates and limits of local networks}\label{sec:uniform}

The constants of Theorem~\ref{thm:exist} alone say little as the network grows. The sharpness in Theorem~\ref{thm:lip} permits an exact test with constants common to a family. We use maximum norms of block lengths throughout this section. Attraction refers to error above the instantaneous phase, without a change of phase.

\subsection{A pair of matrix inequalities}
Consider any family of finite data in Definition~\ref{def:class}, with $\sup_i\gamma_i$ bounded uniformly over the family. We include the size and the value of $\eps$ in the index. We first impose no restriction on the number of incident edges. For infinite interconnections the small-gain conditions in~\cite[Theorems~6.2 and~6.5]{MKG} give sufficient tests for input-to-state stability in terms of subsystem estimates and a comparison system. Here a converse for the invariant graph uses the extremal analytic fields of Section~\ref{sec:rotation}.

\begin{theorem}\label{thm:uniform}
The following are equivalent.
\begin{enumerate}
 \item At every index, every system in the class for that index has an invariant graph, with a common Lipschitz bound and common constants $M,c>0$ in
 \begin{equation}\label{eq:uniform}
  \norm{e(s)}_\infty\le M e^{-cs}\norm{e(0)}_\infty
          \qquad(s\ge0)
 \end{equation}
 throughout the product.
 \item For each index there are a nonnegative matrix $R$ and column $w\ge0$ with uniformly bounded $\norm R_\infty$ and $\norm w_\infty$ such that
 \begin{equation}\label{eq:super}
  DR\ge V+RA+RUR,\qquad (D-RU)w\ge\one .
 \end{equation}
 \item The partial sums of the nonnegative matrices $R_k$ and columns $w_k$ below have uniformly bounded maximum row sum and maximum entry respectively. The bounds are common to all indices and all truncation orders. Use $R_0=0$, $w_0=\Gamma^{-1}\one$ and, for $k\ge1$,
 \begin{equation}\label{eq:radius}
 \begin{aligned}
  \Gamma R_k&=\one_{\{k=1\}}V+BR_{k-1}+R_{k-1}A
                    +\sum_{l+j=k-1}R_l U R_j,\\
  \Gamma w_k&=B w_{k-1}+\sum_{l+j=k-1} R_l U w_j .
 \end{aligned}
 \end{equation}
\end{enumerate}
In this case all the graphs are $C^1$. The sums in \textup{(3)} equal $S$ and $H^{-1}\one$ from Theorem~\ref{thm:lip}. The coefficient of order $k$ at a site depends only on matrix entries along incoming walks of length at most $k$.
\end{theorem}

\begin{proof}
\partproof{$(1)\Rightarrow(2)$.}
Theorems~\ref{thm:exist} and~\ref{thm:lip} require~\eqref{eq:exist} and~\eqref{eq:sep} at every index. In~\eqref{eq:rotate} the derivative at zero attains $S$ on the all-ones direction. The small fast perturbations with $w=\one$ there likewise show $\norm{e^{-Hs}}_\infty\le M e^{-cs}$, since the exponential is nonnegative. Use $R=S$ and $w=\int_0^\infty e^{-Hs}\one\dd s$, so $\norm w_\infty\le M/c$.

\partproof{$(2)\Rightarrow(1)$.}
Put $H_R=D-RU$. Since $\gamma_i w_i\ge1$, all entries of $w$ have a common positive lower bound. If $\norm w_\infty\le K$, then $H_R w\ge K^{-1}w$. Consequently $e^{-H_Rs}w\le e^{-s/K}w$ by positive comparison. With $\gamma^*=\sup\gamma_i$ over the family we obtain
\[
 \norm{e^{-H_Rs}}_\infty\le \gamma^* K e^{-s/K}.
\] The full version of~\eqref{eq:diff} gives
\begin{equation}\label{eq:supercomp}
 (Z-RX)'\ge H_R(Z-RX)+(DR-V-RA-RUR)X\ge H_R(Z-RX).
\end{equation}
Integrating from the right proves $Z\le RX$ on bounded pasts. For a common terminal phase, $X(0)=0$ and $X'\le(A+UR)X$, giving uniqueness. The compactness construction in Section~\ref{sec:components} gives the graph. The proof of Lemma~\ref{lem:assembly} gives~\eqref{eq:sharp} with $R,H_R$, and hence~\eqref{eq:uniform}. This implication uses only the derivative bounds and forward invariance.

\partproof{$(2)\Rightarrow(3)$.}
By induction the partial sums through order $k$ are bounded by $R,w$ of~\eqref{eq:super}. Indeed after summation of~\eqref{eq:radius}, all quadratic terms are bounded by using both partial sums through $k-1$ in the corresponding products. The walk assertion follows by induction since each middle factor $U$ adds one edge to the two walks being concatenated.

\partproof{$(3)\Rightarrow(2)$.}
Sum~\eqref{eq:radius} to infinity by nonnegativity. The sums solve~\eqref{eq:super} with equality. They are bounded by every supersolution by the preceding implication. By minimality of $S$ and uniqueness of the solution of $Hw=\one$, the sums equal $S,H^{-1}\one$.
\end{proof}

Here the data for the walk calculation include $V$, which may already depend on the entire fast network via $h$. The test needs no uniform separation of the two endpoints of a mixed component. In particular a bound on the largest real part of the frozen fast spectrum alone cannot substitute for~\eqref{eq:super}.

\subsection{How far a change in the network can affect a graph value}\label{sec:local}
For flows on lattices with a prescribed decay function, Blazevski and de la Llave~\cite[Theorem~3]{BdlL} parametrize localized stable fibers of an analytic whiskered torus under decay and hyperbolicity hypotheses. For coupled diffusions on sparse graphs, the locality estimate in~\cite[Lemma~1]{ORS} compares trajectories on a finite time interval with common driving noises. A graph value here depends on an entire past with a prescribed terminal phase. We control distant inputs directly on that past.

Let the slow and fast sites be the vertices of a graph of bounded degree. Use the undirected distance for neighborhoods. All inputs are at distance at most one, and every nonzero entry of the off-diagonal comparison blocks or off-diagonal part of $A,B$ also has this property. Suppose~\eqref{eq:super} holds with uniform bounds as in Theorem~\ref{thm:uniform}. Assume in addition uniform bounds on all the row sums of $A,U,V,B$, on the block dimensions and on the radii of the fast balls. We allow the invariant products and derivative bounds of the paragraph following Theorem~\ref{thm:exist}.

To compare two networks, identify their balls of radius $k\ge1$ about fast roots, preserving block types, dimensions and fast balls. At a site at distance $<k$ let the two rows of the fast-time vector field differ by at most $\lambda$ uniformly on the common local product. Suppose that the terminal phase distances on the ball are at most $\delta$. We estimate the effect at the root, allowing arbitrary changes outside the ball.

\begin{theorem}\label{thm:local}
Under the stated bounds the two graph values at the roots differ by at most
\begin{equation}\label{eq:local}
 C\big(\delta+\lambda+e^{-c k^{1/3}}\big)
\end{equation}
with uniform $c,C>0$. The exponent $1/3$ is optimal even for analytic scalar systems on paths with $\delta=\lambda=0$. If~\eqref{eq:super} holds with uniform bounds also after multiplying $A,U,V,B$ by a common $1+\theta>1$ and keeping $\Gamma$ fixed, one can replace $e^{-c k^{1/3}}$ by $(1+\theta)^{-k}$.
\end{theorem}

The power $1/3$ comes from two estimates on a past of length $L$. Fast boundary data cost $O(e^{-cL})$. To see a change at distance $k$ through the interior requires $k$ integrations with all intermediate times in $[0,L]$. We estimate the loss from this restriction by comparing the volumes of the integration domains at $L$ and at $3L$.

\begin{proof}
We first expand the comparison along directed walks. A change of variables in the integrals gives the upper bound, and a chain of alternating slow and fast variables gives the reverse estimate.

\partproof{Step 1. Positive integrals.}
Use backward time on $[0,L]$ and the matrices of the first network. For a nonnegative column $q=(X,Z)$ of functions define
\begin{equation}\label{eq:walkop}
 (\mathcal P_L q)_a(t)=\int_0^t(AX+UZ)_a(v)\dd v,\qquad
 (\mathcal P_L q)_i(t)=\int_t^L e^{-\gamma_i(v-t)}(VX+BZ)_i(v)\dd v
\end{equation}
on slow and fast rows respectively. The columns of graph distances on the common ball are bounded by a fixed $M$. At distance $<k$,~\eqref{eq:diff} gives $q\le g+\mathcal P_Lq$, with
\[
 g_a(t)=\delta+\lambda t,\qquad
 g_i(t)=M e^{-\gamma_i(L-t)}+\lambda\int_t^L e^{-\gamma_i(v-t)}\dd v .
\]
Indeed the row discrepancy can be estimated at the state of the second network, after which we use the first network for differences. Extend $q$ by zero outside the ball. At the fast root $o$, iteration gives
\begin{equation}\label{eq:walksum}
 Z_o(0)\le\left(\sum_{j=0}^{k-1}\mathcal P_L^j g\right)_o(0)
             + M(\mathcal P_L^k\one)_o(0).
\end{equation}
Only interior row comparisons are needed, since every integration moves at most one edge.

To bound the sum put $H_R=D-RU$ with $R$ from~\eqref{eq:super}. Define nonnegative columns $Y,\bar X,\bar Z$ by
\[
 \begin{aligned}
 Y(t)&=M e^{-H_R(L-t)}\one+
  \lambda\int_t^L e^{-H_R(v-t)}(\one+R\one)\dd v,\\
 \bar X'&=(A+UR)\bar X+U Y+\lambda\one,\qquad \bar X(0)=\delta\one,
 \qquad \bar Z=R\bar X+Y .
 \end{aligned}
\]
Then $\bar Z'\le D\bar Z-V\bar X-\lambda\one$ by~\eqref{eq:super}, and $\bar Z(L)\ge M\one$. Hence $\bar q=(\bar X,\bar Z)\ge g+\mathcal P_L\bar q$, so the sum in~\eqref{eq:walksum} at the root is at most
\[
 \bar Z_o(0)\le C(\delta+\lambda+e^{-cL}).
\]
The same calculation with $\delta=M=0$ and $\lambda$ the maximum combined row sum in~\eqref{eq:walkop} gives
\begin{equation}\label{eq:walkmass}
 (\mathcal P_L^j\one)_o(0)\le C\qquad(j\ge1,\ L>0),
\end{equation}
since $\mathcal P_L\one\le g$. With the enlarged bounds, apply~\eqref{eq:walkmass} to $(1+\theta)\mathcal P_L$ and let $L\to\infty$ in~\eqref{eq:walksum} to obtain the exponential assertion.

\partproof{Step 2. Restricting all intermediate times.}
Take $L=k^{1/3}$, with $k$ large. Expand $(\mathcal P_L^k\one)_o(0)$ over walks starting at $o$ and following inputs. For a given walk let $u_j\ge0$ be the length of the $j$th integration step. From a fast row the time increases by $u_j$, and from a slow row it decreases by $u_j$. Starting at zero, all successive times must lie in $[0,L]$. The integral uses Lebesgue measure in the $u_j$ with weight
\[
 \prod_{j\ {\rm increasing}} e^{-\gamma_{i_j}u_j}
\]
where $i_j$ is the row at that step, multiplied by the product of the matrix entries on the walk. In particular the weight is independent of the lengths of the decreasing steps.

Let $F$ be the sum of the increasing lengths. When $F\le c_0 k$, the total length is at most $2c_0k$ by nonnegativity of the final time. The sum of all these contributions is at most
\[
 M_0^k(2c_0 k)^k/k!\le (2e M_0 c_0)^k
\]
where $M_0\ge1$ bounds the combined row sums. Fix $c_0>0$ making this exponentially small.

For $F>c_0k$ fix the walk and the increasing lengths. We show that the volume of the remaining lengths for $[0,L]$ is at most $C e^{-cL}$ times their volume for $[0,3L]$. We may assume a path in the smaller interval exists. Each increasing length is then at most $L$. Partition the steps into successive blocks, ending a block as soon as its total increase reaches $L^2$. Disregard the last incomplete block. The number $q_0$ of complete blocks satisfies
\[
 q_0\ge(F-L^2)/(L^2+L)\ge c_1 L .
\]
In block $j$ let $m_j$ be the number of decreasing steps and $T_j$ their total length. The two endpoint times give
\[
 L^2-L\le T_j\le L^2+2L.
\]
In particular $m_j\ge1$. Choose $J\le q_0/2$ such that $m_J\le 4k/q_0$, using $\sum m_j\le k$. The partition and $J$ depend only on the walk and the fixed increasing lengths.

For any pair of blocks $j,j+1$ with $J\le j<q_0$, multiply all decreasing lengths in block $j$ by $1-2L/T_j$ and in block $j+1$ by $1+2L/T_{j+1}$. The time increases by $2L$ at the join, by an amount in $[0,2L]$ elsewhere in the pair, and is unchanged outside. The map is injective, as it translates the totals and preserves proportions. Its Jacobian is $e^{b_j}$ where
\[
 b_j=(m_j-1)\log(1-2L/T_j)+(m_{j+1}-1)\log(1+2L/T_{j+1}).
\]
Indeed in the coordinates of total length and proportions the volume factor for $m$ lengths is $T^{m-1}$.

Figure~\ref{fig:walk} illustrates this change in a walk with $L=4$. The two blocks start and end at $7/2$. Each originally consists of six repetitions of a decrease and an increase by $8/3$. The new decreasing steps have lengths $4/3$ and $4$ in the first and second blocks respectively. The lines join consecutive integration times.

\begin{figure}
\centering
\includegraphics[width=\linewidth]{figures/walk.pdf}
\caption{Changing the decreasing steps raises the time at the join by $2L$ while preserving both outer times.}
\label{fig:walk}
\end{figure}

Choose any subset of the pairs with even $j$ and apply these maps together. The images for different subsets are disjoint, since the join times of the chosen pairs are in $[2L,3L]$ and those of the other even pairs are in $[0,L]$. The Jacobians multiply. The same argument applies to the odd pairs separately. Writing $\Omega_L$ for the domain of decreasing lengths, we obtain
\begin{equation}\label{eq:volume}
 2|\Omega_{3L}|\ge
 \int_{\Omega_L}\left(\prod_{j\ {\rm even}}(1+e^{b_j})
                  +\prod_{j\ {\rm odd}}(1+e^{b_j})\right)\dd u ,
\end{equation}
where both products are restricted to $J\le j<q_0$.

For $a_j=(m_j-1)/T_j$ we have $a_J\le C$ and
\[
 b_j\ge 2L(a_{j+1}-a_j)-C(m_j+m_{j+1})/L^2 .
\]
Thus $\sum_{j=J}^{q_0-1}b_j\ge-C(L+k/L^2)\ge-C' q_0$. Convexity of $\log(1+e^x)$ gives
\[
 \sum_{j=J}^{q_0-1}\log(1+e^{b_j})\ge c_2 q_0
\]
since $q_0-J\ge q_0/2$. At least one product in~\eqref{eq:volume} is at least $e^{c_2 q_0/2}$ at every point. This proves the volume comparison. Integrating the unchanged weights over the increasing lengths and summing over walks gives
\[
 (\mathcal P_L^k\one)_o(0)\le (2e M_0 c_0)^k+
             C e^{-c L}(\mathcal P_{3L}^k\one)_o(0).
\]
Now~\eqref{eq:walksum} and~\eqref{eq:walkmass} imply~\eqref{eq:local}.

\partproof{Step 3. Sharpness on a path.}
Take $\eps=1$, $n+1$ scalar sites of each type indexed from zero, and
\begin{equation}\label{eq:localchain}
 x_j'=-H_0(x_j)-\chi(x_j)z_j,\quad
 z_j'=-3z_j+\sin x_{j+1}\quad(0\le j<n),
 \qquad z_n'=-3z_n ,
\end{equation}
in forward time, with the same slow equation also at $j=n$. Use $f=\one$, $C_a=0$, $A=U=I$, $D=3I$ and $u=V$ the shift $(Vx)_j=x_{j+1}$ with last row zero. The radius is $1/3$, and~\eqref{eq:saturate} gives the slow diagonal bound on this product. The undirected graph is the path $x_0,z_0,x_1,z_1,\ldots,x_n,z_n$. The matrices
\[
 R=I-\sqrt{I-V},\qquad w=\tfrac12\one
\]
satisfy~\eqref{eq:super}. Indeed the series for $1-\sqrt{1-v}$ has nonnegative coefficients summing to one, truncates at $V^{n+1}=0$ on substitution, and $2R=V+R^2$. Thus $\norm R_\infty\le1$ and $(3I-R)w\ge\one$.

In backward time take the graph history with terminal phase zero except for $x_n(0)=\sigma=e^{-2L}/L$, now with $L=n^{1/3}$. The zero phase has graph value zero. The phases of the chosen history stay in $[0,\pi/2]$ and the fast values are nonnegative. Indeed $z_n=0$ and $x_n$ solves the scalar backward equation. Descending in $j$, integrate $z_j$ from the past against the nonnegative input $\sin x_{j+1}$ and solve the slow equation back into the invariant interval. By $Z\le RX$ and $X'\le(I+R)X$ for differences from zero, every coordinate is at most $\sigma e^{2t}\le1/L$ for $0\le t\le L$.

Write $f_j(t)=e^{-2t}x_j(t)$, $g_j(t)=e^{-2t}z_j(t)$, $r=1+L^{-2}$ and $\theta=1-L^{-2}$. On this interval $H_0(x),\sin x\ge\theta x$ and $\chi(x)\ge\theta$. Hence $f_n\ge\sigma e^{-rL}$ and, for $j<n$,
\[
 f_j(t)\ge\theta\int_0^t e^{-r(t-u)}g_j(u)\dd u,\qquad
 g_j(t)\ge\theta\int_t^L e^{-r(u-t)}f_{j+1}(u)\dd u .
\]
The composition of the two integral operators without $\theta$ takes $f$ to the solution $v$ of
\[
 -v''+r^2v=f,\qquad v(0)=0,\qquad v'(L)+rv(L)=0 .
\]
For $f(t)=\sin(\pi t/L)$ this gives $v\ge f/(r^2+\pi^2/L^2)$, since the difference is a positive multiple of $\sinh(rt)$ by the right boundary condition. Iteration to $f_1$ and integration on $[0,1]$ for $g_0(0)$ give, for large $n$,
\[
 z_0(0)\ge \frac{c\sigma e^{-rL}}{L}
       \left(\frac{\theta^2}{r^2+\pi^2/L^2}\right)^{n-1}
       \ge e^{-C n^{1/3}} .
\]
The two terminal phase lists agree within distance $k=2n-2$ of $z_0$ and the vector fields are identical. This proves optimality of the power in~\eqref{eq:local}.
\end{proof}

\subsection{Rooted limits}
A sequence of networks rooted at fast sites converges locally if the balls of each fixed radius eventually agree up to consistent identifications, with convergence of the marks. The marks are the block types and dimensions, the radii, the entries of $\Gamma,A,U,V,B$ and the local vector fields. A limiting edge coefficient may vanish. Adjacency for identifying the balls is retained separately from the marks. Suppose the limiting radii are positive and the rows converge in $C^1$ on neighborhoods of their local products, with common bounds on values and first derivatives there. We retain the connected component of the root. On a possibly infinite limit we use the supremum of the block distances. Invariance of a graph includes complete histories on the graph through all its points.

\begin{corollary}\label{cor:limit}
Under the hypotheses of Theorem~\ref{thm:local}, every such limit has a unique invariant graph in its product. It is Lipschitz and obeys the uniform attraction estimate from~\eqref{eq:super}. If terminal phases converge locally, the finite graph values and their complete histories converge at every fixed site, uniformly on compact time intervals for the histories.
\end{corollary}

\begin{proof}
The limiting inequalities~\eqref{eq:super} follow by passing each finite sum in~\eqref{eq:radius} to the limit and then summing. Indeed $1/\gamma_i$ is uniformly bounded by $\norm w_\infty$, and the partial sums are uniformly bounded. The resulting nonnegative kernels are bounded operators in the supremum norm. Products and identities hold row by row by monotone summation.

The limit equations have unique forward solutions in the product. For instance, extend the rows by projecting fast inputs radially to their balls. The extended lift is uniformly Lipschitz in the supremum norm by the common bounds and finite degree. The face inequalities pass to the limit by approximation of the local states. With the projected inputs an exceeding fast length cannot increase, proving invariance. For two histories the proof of~\eqref{eq:supercomp} remains valid. To justify integration one can use the integral inequalities in each row, shift the diagonal by a common constant and iterate the nonnegative kernel on a finite interval. The remainder tends to zero by the exponential series and the uniform bounds. Thus $Z\le RX$ on bounded pasts. For a common terminal phase the integral inequality for $\norm{X}_\infty$ gives uniqueness. Once existence is proved, $Z\le RX$ gives the Lipschitz estimate. To obtain~\eqref{eq:uniform} apply the short-time argument of Lemma~\ref{lem:assembly} in each row. The remainders in the estimates for the two flows are uniform in the sites by the uniform bounds on velocities and their Lipschitz constants. Thus the bounded kernel $R$ preserves these remainders. The resulting inequality for the vertical error integrates by the same row iteration.

Approximate arbitrary terminal phases by phases on growing finite balls, extending them freely elsewhere on the finite graphs. By bounded velocities and compactness in each fixed block, every subsequence of finite graph histories has a further locally uniformly convergent subsequence on all compact intervals and all finite balls. The limiting integral equations hold by locality. This proves existence of the bounded history, and uniqueness gives convergence of the whole sequence. As before, translation gives invariance.
\end{proof}

\subsection{An exact criterion on countable networks}\label{sec:countable}
The preceding limit argument starts from finite systems satisfying common estimates. We can also ask whether the estimates for a given infinite network imply the matrix test. Restricting the equations to a finite region changes the response to the forcing, and hence the slow-to-fast derivative bounds. We use two different restrictions to handle the two directions of the test.

We now allow individual networks in a family to have countably infinitely many sites, with at least one site of each type. At such an index replace~\eqref{eq:D} and $h=D^{-1}f$ by
\begin{equation}\label{eq:countdata}
 D=\Gamma-B,\qquad Dh=f>0,\qquad h>0,\qquad \norm h_\infty<\infty ,
\end{equation}
keeping the sign and support conditions of Definition~\ref{def:class}. Take $h$ as given. We assume the uniform degree, locality, radius and row bounds of Section~\ref{sec:local}, including the upper bound on $\gamma_i$, but initially neither~\eqref{eq:super} nor invertibility of $D$. Allow all choices of block dimensions one or two, or up to any fixed larger bound. Use the supremum metric and the class of Definition~\ref{def:class} with local rows. For each system require that the values and first derivatives of the fast-time rows be bounded uniformly over its sites on neighborhoods of their local products. This bound may depend on the system. Matrices on countable sets act by row sums and have bounded absolute row sums.

\begin{theorem}\label{thm:countable}
Under these assumptions conditions \textup{(1)}--\textup{(3)} of Theorem~\ref{thm:uniform} are equivalent, even for a family consisting of one countable network. When they hold, $D$ is invertible on the supremum space, and the graph in the product is unique. For $S=\sum_{k\ge1}R_k$, $H=D-SU$, the two estimates in~\eqref{eq:sharp} hold with the least possible nonnegative matrices, entry by entry, at each fixed time. Their maximum row sums, interpreted as suprema, give the optimal scalar bounds in the supremum norm. Theorem~\ref{thm:local} holds also for comparisons involving countable networks.
\end{theorem}

\begin{proof}
The equivalence of \textup{(2)} and \textup{(3)} follows exactly as in Theorem~\ref{thm:uniform}, since products of nonnegative kernels can be summed in either order. In particular the sums solve~\eqref{eq:super} with equality.

\partproof{$(2)\Rightarrow(1)$.}
On increasing finite sets exhausting the sites, fix every exterior phase and fast variable at zero and retain the interior rows of the given field. The face inequalities still hold on the restricted product. The restrictions of $R,w$ satisfy~\eqref{eq:super} for the restricted matrices. Indeed, on writing the left sides with $\Gamma$ in place of $D$ and moving all other terms to the right, restriction only removes nonnegative summands on the right. The derivative bounds use the restriction of the given $V$, since we keep the original radii. The sufficiency proof of Theorem~\ref{thm:uniform} therefore gives the finite estimates. The compactness and uniqueness argument of Corollary~\ref{cor:limit} applies directly, with eventual equality of the local rows at each fixed site. It gives~\eqref{eq:sharp} by using the sums from \textup{(3)} in~\eqref{eq:supercomp}. The spatial estimate passes from finite restrictions by first retaining the entire common ball and then exhausting both networks.

\partproof{$(1)\Rightarrow(3)$.}
Let $I$ run through an increasing finite exhaustion, always containing sites of both types. Denote restrictions by a subscript $I$. Since $D_I h_I\ge f_I>0$, the matrix $-D_I$ has negative spectral abscissa by positive comparison. Recompute the response and the derivative bound on $I$ as
\[
 h^{I}=D_I^{-1}f_I\le h_I,\qquad
 V^{I}_{ia}=\eps\big(u_{ia}+((C_a)_I h^{I})_i\big)
                   \quad(i,a\in I).
\]
Use the finite systems of Sections~\ref{sec:obstruction} and~\ref{sec:rotation} with these data, omitting all exterior inputs to $I$. Outside $I$ take $F_a=0$, $G_i=-\gamma_i z_i$. These fields satisfy the full bounds on the original product, since the finite constructions satisfy~\eqref{eq:class} globally. They have the required row regularity because only finitely many rows are nonlinear.

Any invariant graph restricts at fixed exterior phases to an invariant graph for the finite system. Its active fast values belong to the smaller balls of radii $\eps h^I$ by~\eqref{eq:track} from the infinite past. Its exterior fast values vanish by the diagonal equations. Consequently the finite obstruction requires~\eqref{eq:exist} on $I$, and the analytic system~\eqref{eq:rotate} requires~\eqref{eq:sep} there. Denote the resulting matrices by $S^{I},H^{I}=D_I-S^{I}U_I$. Testing the first variations of~\eqref{eq:rotate} with constant exterior phases and zero exterior fast states gives
\begin{equation}\label{eq:finiteinfinite}
 \norm{S^{I}}_\infty\le C,\qquad
 0\le e^{-sD_I}\le e^{-sH^{I}},\qquad
 \norm{e^{-sH^{I}}}_\infty\le M e^{-cs}.
\end{equation}
Here $C,M,c$ are the constants from \textup{(1)}.

By a common scalar shift, the nonnegative series for $e^{-sD_I}$ increases entrywise to that for $e^{-sD}$, extending finite matrices by zero. Thus $\norm{e^{-sD}}_\infty\le M e^{-cs}$, so $D$ has bounded inverse $\int_0^\infty e^{-sD}\dd s$ on the supremum space. By monotone convergence $h^I\uparrow D^{-1}f=h$ and $V^I\uparrow V$. Now each finite sum of~\eqref{eq:radius} with $V^I$ increases entrywise to the corresponding sum for the full data. The row norm bounds $C,M/c$ follow from~\eqref{eq:finiteinfinite} by Theorem~\ref{thm:uniform} and monotone convergence. This proves \textup{(3)}.

Finally $S^I\uparrow S$ by summing over all orders, and $e^{-sH^{I}}\uparrow e^{-sH}$ by the same scalar shift and nonnegative series. Any matrices valid in~\eqref{eq:sharp} must dominate their finite counterparts on $I$, by the single-coordinate perturbations of the equilibrium of~\eqref{eq:rotate}. For scalar constants use the all-ones tests on $I$ and pass to the limit of the row sums. This proves both optimality assertions.
\end{proof}

The argument gives the sharp estimates on countable products by approximation with finite perturbations. It does not use differentiability of the limiting graph. We next examine when such differentiability follows.

\subsection{When the derivatives pass to the limit}\label{sec:derivatives}
Theorem~\ref{thm:local} controls graph values even at a double endpoint. Derivatives can have a different dependence on distant data. To measure it, keep a finite length $L$ of the history in the linear comparison~\eqref{eq:twoend}. Use the full matrices, $F=G=0$, and define
\[
 S_L v_0=w(0)\qquad\text{for }v(0)=v_0,\quad w(L)=0 .
\]
The comparison and solvability argument for~\eqref{eq:twoend} works on the full network by~\eqref{eq:supercomp}. Thus $S_L$ is nonnegative and increases with $L$. For $T=A+US$, the pair $(e^{Tt}v_0,S e^{Tt}v_0)$ solves the two differential equations. Consequently $S_L\le S$, and for $v_0\ge0$ the response at time zero to the data
\begin{equation}\label{eq:pastloss}
 v(0)=0,\qquad w(L)=S e^{TL}v_0
\end{equation}
is exactly $(S-S_L)v_0$.

On a family of finite networks as in Theorem~\ref{thm:local} define
\[
 \Delta(L)=\sup\norm{S-S_L}_\infty .
\]
For a family of fields let $\Omega(d)$ be the supremum of the operator norm of differences of $D\psi$ at phases at maximum distance at most $d$, over the family. Use flat coordinates and the maximum norm. When specified, $\omega$ is a common nondecreasing modulus of continuity of the derivatives of the fast-time vector fields on their products, with $\omega(0+)=0$.

\begin{theorem}\label{thm:tails}
The following statements hold with constants uniform over the family.
\begin{enumerate}
\item In the variational equation along a graph history, prescribe the slow variation at $0$ and set the fast variation to zero at backward time $L$. The resulting map to the fast variation at $0$ differs from $D\psi$ in block norms by at most $S-S_L$. For the class of Definition~\ref{def:class} the bound is attained simultaneously at every $L$.
\item With $R_j$ from~\eqref{eq:radius},
\begin{equation}\label{eq:tailtest}
 \lim_{L\to\infty}\Delta(L)=0
 \quad\Longleftrightarrow\quad
 \lim_{m\to\infty}\sup\norm{\sum_{j\ge m}R_j}_\infty=0 .
\end{equation}
Under the enlarged bounds of Theorem~\ref{thm:local}, $\Delta(L)\le C e^{-cL}$.
\item If the field derivatives have common modulus $\omega$, then
\begin{equation}\label{eq:uppermod}
 \Omega(d)\le 2\Delta(L)+C e^{CL}\omega(Ce^{CL}d).
\end{equation}
Suppose at every index there is an equilibrium phase $x_*$ and a tangent direction $v$ with $\abs v=\one$ such that
\[
 \abs{D\psi(x_*)v}=S\one ,
\]
as in~\eqref{eq:rotate}. Then, even without a common $\omega$,
\begin{equation}\label{eq:lowermod}
 \Delta(L)\le \Omega(d)+C e^{-cL}/d \qquad(0<d<1).
\end{equation}
\item If the limits in~\eqref{eq:tailtest} vanish and $\omega$ exists, the graphs on rooted limits in Corollary~\ref{cor:limit} are Fr\'echet $C^1$ in the supremum norm. The finite derivatives applied to uniformly bounded directions converge at each fixed site when the phases and directions converge locally. If also $\omega(d)\le C d^\alpha$ for some $\alpha>0$ and the enlarged bounds hold, the finite and limiting derivatives have a common positive H\"older exponent.
\end{enumerate}
\end{theorem}

\begin{proof}
\partproof{(1)}
The linear boundary problem is uniquely solvable. Indeed the homogeneous problem has zero solution by applying~\eqref{eq:diff} and~\eqref{eq:supercomp} to lengths, so the same square linear map argument as for~\eqref{eq:twoend} applies. For a slow direction of block lengths $v_0$, the true fast variation at $L$ is bounded by $S e^{TL}v_0$ by~\eqref{eq:growth}. Comparison on the difference with~\eqref{eq:pastloss} gives the bound. In~\eqref{eq:rotate} the phase and imaginary variations at equilibrium satisfy exactly~\eqref{eq:twoend} by~\eqref{eq:exactvar}. Thus the difference of the maps on a real direction $v_0$ is $\iu(S-S_L)v_0$.

\partproof{(2)}
We relate the order of a term in~\eqref{eq:radius} to the number of integrations in~\eqref{eq:walkop}. Write $E=\binom I0$ for the constant matrix embedding the slow columns. For a matrix of functions use subscript $z$ to select the fast rows. Then
\begin{equation}\label{eq:sumwalk}
 S_L=\sum_{j\ge0}(\mathcal P_L^j E)_z(0),\qquad
 R_j=(\mathcal P_\infty^j E)_z(0).
\end{equation}
For the first identity iterate the integral equation with data $E$. Its solution on $[0,L]$ is bounded in row norm by $C e^{CL}$ by comparison with $(e^{Tt},S e^{Tt})$. After $m$ integrations the remainder at zero in the fast rows is bounded by
\begin{equation}\label{eq:remainder}
 C e^{CL-c m^{1/3}}\qquad (m\ge L^3,\ m\ge1)
\end{equation}
by Step~2 of Theorem~\ref{thm:local}, enlarging the interval to $[0,m^{1/3}]$ in the positive walk integral.

For the second identity form the formal series $R(z)=\sum_{j\ge1}z^j R_j$. With $A,U,V,B$ multiplied by $z$, it solves~\eqref{eq:ric} by~\eqref{eq:radius}. Hence
\[
 v(t)=e^{z(A+UR(z))t},\qquad w(t)=R(z)v(t)
\]
solve~\eqref{eq:twoend} with the scaled matrices and zero inputs, prescribing only $v(0)=I$. Each coefficient is polynomial in $t$. Integrating each fast equation from the right against $e^{-\gamma_i(u-t)}$ therefore leaves no boundary term at infinity. The coefficient at order zero is $E$ and each next coefficient is $\mathcal P_\infty$ of the preceding one, proving~\eqref{eq:sumwalk}.

At any fixed order $j$ the finite terms converge uniformly in row norm to the infinite ones. Indeed an omitted walk must have total increase at least $L$. With $\gamma_*=\inf_i\gamma_i>0$, replacing $\Gamma$ by $\Gamma/2$ bounds the omitted mass by $e^{-\gamma_*L/2}$ times the unrestricted mass for those new holding rates. That mass at order $j$ is $2^j R_j$ by homogeneity of~\eqref{eq:radius}. The same formal calculation works for these coefficients regardless of convergence of their sum. Since the terms are nonnegative, uniform convergence of the tails on the right of~\eqref{eq:tailtest} gives that on the left. Conversely
\[
 \sup\norm{\sum_{j\ge m}R_j}_\infty
 \le\Delta(L)+C e^{CL-c m^{1/3}}\qquad(m\ge\max(1,L^3))
\]
by~\eqref{eq:remainder}. First take $L$ large and then $m$ large. Under the enlarged bounds use $\Gamma/(1+\theta)$ instead of $\Gamma/2$. The new coefficients $(1+\theta)^j R_j$ have uniformly bounded sums. Summing the omitted mass bound yields exponential decay with $c=\gamma_*\theta/(1+\theta)$.

\partproof{(3)}
Take two histories with terminal phases at distance at most $d$. Their distances on $[0,L]$ are at most $C e^{CL}d$ by~\eqref{eq:growth}. The two truncated variations of part~(1) with the same unit terminal direction are bounded by $C e^{CL}$ by comparison with the full positive solution. In their difference equation the change in the linearized coefficients thus gives inputs of norm at most $C e^{CL}\omega(C e^{CL}d)$. Both boundary differences vanish. The estimate at time zero follows by integrating~\eqref{eq:supercomp} with these inputs as in Step~1 of Theorem~\ref{thm:local}. Part~(1) gives~\eqref{eq:uppermod}.

For the reverse estimate compare $x_*$ and $x_*+d v$ in flat coordinates. For the two graph histories on $[0,L]$ the fast discrepancy at zero is bounded above by
\[
 d S_L\one + C e^{-c L}\one .
\]
Indeed the first term is the response to the slow data and the second bounds the fast boundary contribution by~\eqref{eq:supercomp}. Taylor's formula gives the lower bound $d S\one-d\Omega(d)\one$. This proves~\eqref{eq:lowermod} since the row sums of $S-S_L$ are nonnegative.

\partproof{(4)}
Equation~\eqref{eq:uppermod} gives $\Omega(d)\to0$. The secant quotients with step $d>0$ in directions of norm at most one are within $\Omega(d)$ of the finite derivatives in those directions. For any limiting phase and direction, approximate both on increasing balls. For fixed $d$, the secants converge sitewise by Corollary~\ref{cor:limit}. Thus the finite derivative values in the given directions have a limit at each site, independent of the approximations, by letting $d\downarrow0$. The resulting operator is bounded and linear by the finite estimates and simultaneous approximation of directions. Its error in the limiting secant quotient is at most $\Omega(d)$ at every site, uniformly in the direction. This proves Fr\'echet differentiability. Simultaneously approximating two phases with their distance preserved gives the same continuity bound on the derivative. For the last assertion take $L$ to be a sufficiently small positive multiple of $\log(1/d)$ in~\eqref{eq:uppermod} and use part~(2).
\end{proof}

The tail condition in~\eqref{eq:tailtest} has a local interpretation. For each fast root $o$ record the single number $(S\one)_o$. Use local convergence of just the graph and the matrix marks $\Gamma,A,U,V,B$. Then~\eqref{eq:tailtest} with zero limits is equivalent to
\[
 (S\one)_o\longrightarrow(S_\infty\one)_{o_\infty}
\]
along every convergent sequence of these rooted networks, where $S_\infty$ is the sum in~\eqref{eq:radius} on the limit. Indeed each finite partial row sum converges by locality and the uniform bound on $\Gamma^{-1}$. The full sum at the limit is bounded by the same uniform constant. Thus the tail condition suffices. Conversely if it fails, choose roots with tail at least $\eta>0$ at orders tending to infinity. By compactness of the bounded marks and bounded degree, pass to a locally convergent subsequence along which the recorded numbers converge. Their limit exceeds every limiting partial row sum by at least $\eta$, contradicting the asserted convergence.

There is a direct consequence for a countable network in Theorem~\ref{thm:countable}. If
\[
 \lim_{m\to\infty}\norm{\sum_{j\ge m}R_j}_\infty=0
\]
and the row derivatives have a common modulus in the supremum norm, then the graph is Fr\'echet $C^1$. Indeed the finite restrictions with exterior variables fixed at zero inherit the same modulus and have each coefficient in~\eqref{eq:radius} bounded by the corresponding restricted coefficient of the full network. Apply Theorem~\ref{thm:tails}\textup{(4)} to this exhaustion. The argument works simultaneously on all connected components, since the estimates are uniform in the sites.

\subsection{A sharp boundary for H\"older continuity of the derivative}\label{sec:criticalmod}
For fixed finite data we can separate the terms in the truncation error that decay algebraically from those that decay exponentially. This determines what regularity beyond $C^1$ is guaranteed at a singleton rate. We use $S,H,T=A+US$ from Section~\ref{sec:slopes}.

Assume~\eqref{eq:exist} and~\eqref{eq:sep}, and let $\mathcal J$ be the set of components with $a_j=b_j$. For each $j\in\mathcal J$ choose nonnegative columns $v_j,w_j$ on the full fast and slow sets, respectively, satisfying
\begin{equation}\label{eq:criticaldiag}
 H v_j=a_j v_j,\qquad w_j^t T=a_j w_j^t.
\end{equation}
Use positive Perron vectors of $-H_j$ and $T_j$ on component $j$, and extend $v_j$ only to descendants and $w_j$ only to ancestors. These extensions exist and are unique for the given local vectors. Indeed, on a descendant $k$ with fast variables, the equation for $v_j$ uses $(H_k-a_jI)^{-1}\ge0$ since $b_k>a_j$. On an ancestor $i$ with slow variables the row equation for $w_j^t$ uses $(a_jI-T_i)^{-1}\ge0$ since $a_i<a_j$. In the corresponding triangular orders the right sides are nonnegative by the off-diagonal signs.

Let $V_*,W_*$ have columns $v_j,w_j$ in component order, and set $K_*=W_*^t U V_*$. Thus $(K_*)_{ji}=0$ for $i\ne j$ unless $i\sto j$, and $(K_*)_{jj}>0$ by $U_j\ne0$. Only the local vectors contribute to this diagonal entry since any other contribution would give a cycle between components.

\begin{theorem}\label{thm:criticalmod}
Fix finite data satisfying~\eqref{eq:exist} and~\eqref{eq:sep}. If $\mathcal J$ is empty then $S-S_L=O(e^{-cL})$ for some $c>0$. Otherwise there are constants $c>0$ and $d_j\in\R$ such that, as $L\to\infty$,
\begin{equation}\label{eq:criticalmod}
 \begin{aligned}
 S-S_L&=V_* C(L)^{-1}W_*^t+O(e^{-cL})
       =\frac1L\sum_{j\in\mathcal J}\frac{v_jw_j^t}{(K_*)_{jj}}+O(L^{-2}),\\
 C_{ji}(L)&=
 \begin{cases}
 (K_*)_{jj} L+d_j,&i=j,\\
 (K_*)_{ji}/(a_j-a_i),&i\sto j,\\
 0,&\text{otherwise},
 \end{cases}\qquad i,j\in\mathcal J .
 \end{aligned}
\end{equation}
Each $d_j$ is obtained from a linear system on component $j$. For this calculation restrict all matrices to $j$, omit its index and use the local parts $v,w$ of $v_j,w_j$. Take positive vectors $q,p$ with
\[
 q^t H=a q^t,\qquad T p=a p,\qquad q^t v=w^t p=1 .
\]
For $\kappa=w^t U v$ let $Z$ solve
\begin{equation}\label{eq:regularpart}
 TZ-ZH=\kappa p q^t-U,\qquad w^t Z v=0 .
\end{equation}
The solution is unique. With an indeterminate $x$ we have
\begin{equation}\label{eq:lossconstant}
 \det(I+S Z+x S p q^t)=\delta_0+x\delta_1,\qquad
 \delta_1>0,\qquad d_j=\delta_0/\delta_1 .
\end{equation}
For fields with H\"older continuous first derivatives the graph derivative is H\"older continuous with some positive exponent in the first case. In the second case it has modulus $O(1/\log(1/d))$ at distance $d$ as $d\downarrow0$. The analytic system~\eqref{eq:rotate} attains this order at the equilibrium phase.
\end{theorem}

The length evolution below is a nonsymmetric matrix Riccati equation. On one mixed component its coefficient matrix in the convention of Guo and Yu~\cite[(1)--(3), Theorems~9--10 and (45)]{GY} is $-W_j(y)$ for any $y\in I_j$. The scalar shifts cancel. For a nonsingular or irreducible singular $M$-matrix they prove convergence from zero to the minimal nonnegative solution. In their critical case they obtain at least linear convergence with rate $1/2$ under doubling of time. At a singleton their criticality condition holds, since the derivative of the Perron eigenvalue vanishes as in Lemma~\ref{lem:green}. We need the matrix asymptotic across components, even when there is no common admissible shift.

\begin{proof}
We derive an equation in the truncation length, isolate the slowly decaying part on each diagonal block and then extend it to the full matrix.

\partproof{Step 1. The error equation.}
The matrix $S_L$ is smooth in $L$ since the linear boundary map in~\eqref{eq:twoend} is invertible in the unknown initial fast vector. For the solution with $v(0)=I$, $w(0)=S_{L+h}$, $w(L+h)=0$, restriction to $[h,L+h]$ gives $w(h)=S_L v(h)$. Differentiating in $h$ at zero yields
\[
 S_L'=V-DS_L+S_L A+S_L U S_L .
\]
Consequently $E=S-S_L$ satisfies
\begin{equation}\label{eq:lossflow}
 E'=-HE+ET-EUE,\qquad E(0)=S .
\end{equation}
We have $0\le E\le S$ and $E\to0$ by~\eqref{eq:sumwalk} and monotone convergence. Its support permits only the same component pairs as $S$. Thus each diagonal block satisfies~\eqref{eq:lossflow} with local matrices. On a strict mixed component, omitting $-EUE$ gives the upper bound $e^{-H_j L} S_j e^{T_j L}$ by positivity, exponentially small by~\eqref{eq:rates}.

\partproof{Step 2. A singleton.}
Use the local notation of~\eqref{eq:regularpart} on a component $j\in\mathcal J$. The scalar $m=q^t E p$ satisfies
\[
 -C m^2\le m'=-q^t E U E p\le0
\]
since $E\ge0$ and hence $\norm E\le C m$. In particular $m(L)\ge c/(1+L)$ since $S>0$.

To compute the constant in $1/m$, put
\[
 M_L=\int_0^L e^{T t}U e^{-H t}\dd t,\qquad B_L=I+S M_L .
\]
Then
\begin{equation}\label{eq:lossboundary}
 E(L)=e^{-H L}B_L^{-1} S e^{T L}.
\end{equation}
Indeed write the slow and fast solutions in~\eqref{eq:twoend} as $\xi,\eta$, with zero inputs and $\eta(L)=0$. Since $(\eta-S\xi)'=H(\eta-S\xi)$, for $r=S\xi(L)$ we have
\[
 \eta(t)-S\xi(t)=-e^{-H(L-t)}r,\qquad
 \xi(L)=e^{T L}\xi(0)-M_L r .
\]
Thus $B_L r=S e^{T L}\xi(0)$. A vector $r$ in the kernel would give a solution with both boundary data zero by integrating $\xi'=T\xi-Ue^{-H(L-t)}r$ from $\xi(0)=0$ and defining $\eta$ by the first identity. Uniqueness gives $r=0$, proving invertibility and~\eqref{eq:lossboundary}. Starting from $\det B_0=1$, we obtain
\[
 (\log\det B_L)'=\operatorname{tr}(B_L^{-1}S e^{T L}U e^{-H L})
                  =\operatorname{tr}(U E(L))\ge0 .
\]

By~\eqref{eq:rates} the matrices $e^{(T-aI)t},e^{(aI-H)t}$ converge exponentially to $p w^t,v q^t$, respectively. Consequently
\[
 M_L=\kappa L p q^t+Z+O(e^{-cL}),\qquad
 Z=\int_0^\infty (e^{T t}U e^{-H t}-\kappa p q^t)\dd t .
\]
Integration of the derivative of the integrand gives~\eqref{eq:regularpart}, with $w^t Z v=0$ by the normalization. For a difference $Y$ of two solutions, $e^{T t}Y e^{-H t}=Y$ for all $t$, and the limit is $p w^t Y v q^t=0$. This proves uniqueness. Since $\det B_L\ge1$ and the entries of $B_L$ are $O(1+L)$, its inverse grows at most polynomially by the adjugate formula. Thus~\eqref{eq:lossboundary} gives, reducing $c>0$ if needed,
\[
 E(L)=m(L)v w^t+O(e^{-cL}),\qquad m(L)=q^t B_L^{-1}S p .
\]
The second identity is exact by the eigenvector equations.

The determinant in~\eqref{eq:lossconstant} is affine by the rank-one perturbation. For fixed $x$,
\[
 (\det B_L)(1+x m(L))=\det(B_L+x S p q^t)
       =\delta_0+(\kappa L+x)\delta_1+O(e^{-cL}),
\]
where polynomial factors are again absorbed by reducing $c$. Comparing the constant and linear coefficients gives
\[
 \det B_L=\delta_0+\kappa L\delta_1+O(e^{-cL}),\qquad
 (\det B_L)m(L)=\delta_1+O(e^{-cL}) .
\]
Since $(\det B_L)m(L)\ge c'/(1+L)$, we have $\delta_1>0$. Taking the ratio yields $1/m(L)=\kappa L+d_j+O(e^{-cL})$ for some possibly smaller $c>0$. This proves the diagonal assertion.

\partproof{Step 3. Propagation and regularity.}
Let $\Lambda=\diag(a_j:j\in\mathcal J)$. For nonempty $\mathcal J$, $C(L)$ is invertible for large $L$ by triangularity. Its entries give
\[
 C'=C\Lambda-\Lambda C+K_*,\qquad
 (C^{-1})'=-\Lambda C^{-1}+C^{-1}\Lambda-C^{-1}K_* C^{-1}.
\]
Consequently $\widehat E=V_* C^{-1}W_*^t$ solves~\eqref{eq:lossflow} without the initial condition by~\eqref{eq:criticaldiag}. Its support permits only reachable pairs and diagonal blocks since $C^{-1}$ also has this property. Its diagonal blocks agree with $E$ up to exponentially decaying errors by Steps~1 and~2. When $\mathcal J$ is empty take $\widehat E=0$.

For $F=E-\widehat E$ we have
\[
 F'=-HF+FT-FUE-\widehat E U F .
\]
For $i\sto j$ with a nonempty block $F_{ji}$ the homogeneous evolution $Y\mapsto e^{-H_jt}Y e^{T_it}$ decays exponentially by~\eqref{eq:sep}. The additional terms involving $F_{ji}$ itself are
$-F_{ji}U_i E_{ii}-\widehat E_{jj}U_j F_{ji}$, with coefficients tending to zero. All other terms use blocks of $F$ with smaller index differences, multiplied by bounded coefficients. Assume inductively that these inputs decay exponentially. Choose $2c>0$ as a common decay rate for them and the homogeneous evolution. Variation of constants for $L\ge L_0$ gives
\[
 e^{c L}\norm{F_{ji}(L)}
   \le C_{L_0}+\eta_{L_0}\int_{L_0}^L e^{-c(L-t)}e^{ct}\norm{F_{ji}(t)}\dd t,
 \qquad \eta_{L_0}\to0 \quad(L_0\to\infty).
\]
For $\eta_{L_0}<c/2$, taking the supremum up to $L$ proves exponential decay of $F_{ji}$. This proves the first equality in~\eqref{eq:criticalmod}. Expanding $C^{-1}$ at infinity gives the second.

Take $L$ a sufficiently small positive multiple of $\log(1/d)$ in~\eqref{eq:uppermod}. The second term is then $O(d^\eta)$ for some $\eta>0$, giving the asserted upper bounds. If $\mathcal J$ is nonempty the coefficient of $1/L$ in~\eqref{eq:criticalmod} is nonzero. Use a sufficiently large multiple of $\log(1/d)$ in~\eqref{eq:lowermod} for~\eqref{eq:rotate}. In that proof one may replace $\Omega(d)$ by $\sup_{0\le t\le d}\norm{D\psi(t\one)-D\psi(0)}$, since Taylor's formula uses only this segment. The resulting lower bound is $c/\log(1/d)$.
\end{proof}

\subsection{Loss of derivative regularity as the network grows}
The logarithmic loss of Theorem~\ref{thm:criticalmod} can arise uniformly over a family even when all components at every finite size have intervals of positive length. We first compute the common modulus for the paths~\eqref{eq:localchain} and then give connected graphs with a limit that fails to be differentiable.

For~\eqref{eq:localchain} the derivative at zero equals $S=I-\sqrt{I-V}$. Indeed $2S=V+S^2$ and the displayed polynomial is the least solution by iteration from zero or by comparing coefficients up to the nilpotency order. The variational equation at zero is~\eqref{eq:exactvar} and the argument of Section~\ref{sec:rotation} applies. We have
\begin{equation}\label{eq:chainloss}
 \Delta(L)=1/(1+L)
\end{equation}
over all sizes. To see this, expand~\eqref{eq:sumwalk}. Each term in $S-S_L$ is a sum of nonnegative multiples of powers of $V$, with scalar coefficients independent of $n$. Its largest row sum is at site zero, where powers up to $n$ contribute one and higher powers vanish. Taking the supremum over $n$ therefore amounts to putting $V=1$ and using the scalar comparison with $A=U=V=1$, $D=3$. In this comparison $S=1$. The scalar solution of~\eqref{eq:twoend} with $R=L$, $v_0=1$ and $w_R=0$ gives $S_L=L/(1+L)$. This proves~\eqref{eq:chainloss}. The field derivatives are uniformly Lipschitz. Taking $L$ a small multiple of $\log(1/d)$ in~\eqref{eq:uppermod} and a large multiple in~\eqref{eq:lowermod} gives the sharp uniform order
\[
 \Omega(d)\asymp 1/\log(1/d).
\]

For the second family use $\eps=1$ and fast sites $0\le j\le n$. At each $j$ take a separate slow chain of length $j+1$. In forward time let
\begin{equation}\label{eq:nondiff}
 \begin{aligned}
 x_{j,l}'&=-\sin x_{j,l}-2\sin x_{j,l+1} &&(0\le l\le j),\\
 z_j'&=-2z_j+\beta_j z_{j+1}+2^{-j}\sin x_{j,0},
       &\qquad \beta_j&=8^{-(j+1)} .
 \end{aligned}
\end{equation}
Omit the missing terms at the ends, putting $\beta_n=0$ in the finite system. Use unit fast radii, $f_j=2-\beta_j$, $C_a=0$, $U=0$ and the absolute coefficients for $A,B,V=u$, with $\Gamma=2I$. The equations are analytic with uniform bounds on each order of derivatives. For $w=\one$ the second inequality of~\eqref{eq:super} holds. For the first use
\[
 R_{j,(k,l)}
  =\left(\prod_{i=j}^{k-1}\beta_i\right)2^{l-k}
                 \binom{k-j+l}{l}\quad(k\ge j),\qquad
 R_{j,(k,l)}=0\quad(k<j).
\]
Indeed $DR=V+RA$ by Pascal's identity, with the empty product equal to one. At $k=j$ the sum over $l$ is at most two. At $k>j$ the product is at most $8^{-k}$ and the binomial coefficient is at most $4^k$. Thus $\norm R_\infty$ is uniformly bounded.

Root at $z_0$ and let $n\to\infty$. In the limit change only the terminal value of $x_{j,j}$ from the zero phase. Then all fast sites with index above $j$ stay zero by the decoupled slow chains and exponential stability of the fast tail. The derivative of the graph value at $z_j$ in this direction is
\[
 2^{-j}\int_0^\infty e^{-2t}e^t(2t)^j/j!\dd t=1 .
\]
The factor $e^t(2t)^j/j!$ is the backward variation in $x_{j,0}$, and also bounds the difference quotient in modulus by the slow comparison, justifying integration for fixed $j$. But the graph value at $z_j$ is bounded by $2^{-j-1}$ for every such phase change. Taking changes of size $2^{-j/2}$ as $j\to\infty$ contradicts Fr\'echet differentiability at zero in the supremum norm. Thus the common Lipschitz and attraction bounds alone do not give $C^1$ regularity in the rooted limit.

Keep the bounds of~\eqref{eq:nondiff} and replace the field by $x'=0$, $z_j'=-2z_j$. Every graph is now zero. To compute the comparison error, fix $j\le n$. No slow variable in chain $j$ reaches a fast site of index greater than $j$. Thus for $s_l=S_{j,(j,l)}$ the equation $DS=V+SA$ reduces to $s_0=2^{-j}$ and $s_l=2s_{l-1}$ for $1\le l\le j$. Hence $s_j=1$. Every walk from $x_{j,j}$ to $z_j$ needs at least $j$ slow edges and one edge to $z_j$. By~\eqref{eq:radius}, $(R_k)_{j,(j,j)}=0$ for $k<j+1$. The tail starting at $j+1$ therefore retains the entire unit entry. As $j$ grows, uniform decay in~\eqref{eq:tailtest} fails although all graph derivatives vanish.

\subsection{The uniform fast-time scale as \texorpdfstring{$\eps\to0$}{epsilon tends to zero}}
For small $\eps$ the criterion for a common exponential rate simplifies if the unscaled data remain bounded. It becomes a condition on the fast network alone. The test by bounded solutions on limiting graphs is related to the injectivity tests of limit-operator theory, for instance~\cite[Theorem~3.1]{CL} on the axis. We give a direct proof for the positive comparison matrices on graphs of bounded degree.

\begin{corollary}\label{cor:small}
Let $\eps\to0$ along a sequence of data of Definition~\ref{def:class}. Assume common bounds on $\gamma_i$, $f_i$ and on the row sums of $B,L,P,u,\sum_a C_a$. Then Theorem~\ref{thm:uniform}\textup{(1)} holds on a tail if and only if
\begin{equation}\label{eq:Dinv}
 \sup\norm{D^{-1}}_\infty<\infty .
\end{equation}
In that case $\sup_x\norm{\abs{\psi(x)}}_\infty+\Lip\psi=O(\eps)$, and the strengthened matrix inequalities of Theorem~\ref{thm:local} hold on a tail for some fixed $\theta>0$.

If the fast networks have bounded degree,~\eqref{eq:Dinv} is equivalent to the absence of a bounded nonzero nonnegative field $v$ satisfying $Dv=0$ on any rooted limit of a subsequence with indices tending to infinity. For these limits use just the fast adjacency and the marks $\gamma_i,B_{ij}$, with arbitrary fast roots.
\end{corollary}

\begin{proof}
The necessity of~\eqref{eq:Dinv} follows from $0\le e^{-Ds}\le e^{-Hs}$ and the uniform estimate on $e^{-Hs}$ in the proof of Theorem~\ref{thm:uniform}. Conversely let $D_\theta=D-\theta B$. For sufficiently small fixed $\theta>0$ the inverse
\[
 D_\theta^{-1}=(I-\theta D^{-1}B)^{-1}D^{-1}
\]
is uniformly bounded and nonnegative by the Neumann series. The matrices $A,U,V$ are $O(\eps)$ in row norm, since $h$ is uniformly bounded. With $A_+,U_+,V_+$ denoting their multiples by $1+\theta$, the map
\[
 R\longmapsto D_\theta^{-1}(V_++R A_++R U_+R)
\]
preserves a nonnegative ball $\norm R_\infty\le C\eps$ for a sufficiently large fixed $C$ and all sufficiently small $\eps$. Monotone iteration from zero gives a solution. Another Neumann series gives a uniformly bounded nonnegative $w=(D_\theta-RU_+)^{-1}\one$. These matrices also satisfy~\eqref{eq:super} for the original data. The graph bounds follow from its product and $Z\le RX$.

If~\eqref{eq:Dinv} fails, choose a subsequence on which $\norm{D^{-1}\one}_\infty\to\infty$. Root at a maximizing site and normalize this column to maximum one. Bounded degree and bounded marks give a subsequential local limit, including the normalized column, by diagonal extraction on the balls. In the limit $Dv=0$ and the root value is one. Conversely suppose such a field exists, normalized to supremum one. Reroot at a site where the value exceeds $1/2$. Multiply the field by $(1-\dist(\cdot,o)/k)_+$. The resulting field has $\norm{Dv}_\infty\le C/k$ after truncation by the row sum bound. Copy the field on this ball to sufficiently late finite networks, with zero extension. All affected rows lie in the ball of radius $k+1$, so the residual is at most $(C+1)/k$ there. Letting $k\to\infty$ contradicts~\eqref{eq:Dinv}.
\end{proof}

Corollary~\ref{cor:small} concerns exponential decay in fast time with a common prefactor. Tracking on bounded slow intervals and existence at each finite index can persist when~\eqref{eq:Dinv} fails. We next determine two distinct scales in this case.

\section{Graph and tracking scales for substochastic propagation}\label{sec:length}

We measure the effective length of the fast network by its largest response to steady unit forcing. When $D\one\ge0$, the semigroup $e^{-sD}$ has row sums at most one. Even in this case a change in a frequency at a fast site can have a large cumulative effect before a signal returns to the slow equation.

\subsection{A slow equation with a bounded observation}
Take a single slow block of arbitrary positive dimension, with
\begin{equation}\label{eq:lengthdata}
 f=\one,\qquad u=0,\qquad C_1=I,\qquad
 h=D^{-1}\one,\qquad R=\norm h_\infty,\qquad D\one\ge0.
\end{equation}
Use the fast bounds in~\eqref{eq:class}. On the slow row require
\[
 \sym D_x F\ge-lI,\qquad \norm{D_zF}_{\infty\to2}\le b
 \qquad(l,b>0).
\]
Here the input norm is the maximum of the fast block lengths. The observation may vary with the state. In particular we impose no separate fixed caps on the observed sites.

\begin{proposition}\label{prop:observed}
For this class the exact guarantee of an invariant graph is
\begin{equation}\label{eq:obs}
 \eps l+\eps^2 b\,\norm{v(y)}_\infty\le y
 \quad\text{for some }0<y<d,\qquad
 v(y)=(D-yI)^{-1}h .
\end{equation}
When the test holds the graph is unique, Lipschitz with block constants $\eps v_i(y)$, and attracts exponentially at the given index. Failure can be realized with a fixed linear combination of saturated scalar fast inputs.
\end{proposition}

\begin{proof}
Suppose~\eqref{eq:obs} holds and put $v=v(y)>0$. In backward time we have
\[
 X'\le\eps l X+\eps b\norm Z_\infty,\qquad
 Z'\ge DZ-\eps h X.
\]
For $Y=Z-\eps v X$ this gives
\[
 Y'\ge D Y-\eps^2 b\, v\norm{Y_+}_\infty ,
\]
where $Y_+$ denotes the positive part. Indeed $Dv=h+yv$ and $\norm Z_\infty\le\eps\norm v_\infty X+\norm{Y_+}_\infty$. In forward time the positive maximum of $Y_i/v_i$ decays at rate at least $y-\eps^2 b\norm v_\infty\ge\eps l$. This follows by taking an active row and using $Dv\ge yv$ there. Thus on bounded pasts $Z\le\eps v X$. Existence, uniqueness and the Lipschitz bound follow by the construction in Section~\ref{sec:components}. For the forward deviation from this graph, comparison over a short interval as in Lemma~\ref{lem:assembly} gives
\[
 D^+e\le-De+\eps^2 b\,v\norm e_\infty.
\]
The same maximum argument gives exponential attraction.

Conversely $v_i(y)$ are increasing convex functions by~\eqref{eq:inv}, and $\norm{v(y)}_\infty\to\infty$ as $y\uparrow d$ by pairing with a nonnegative left eigenvector of $D$ at $d$. If~\eqref{eq:obs} fails, the function
\[
 \max_i\{\eps l+\eps^2 b\,v_i(y)-y\}
\]
has a strictly positive minimum on $[0,d)$. At an interior minimum the smallest and largest active derivatives straddle zero, by the left and right derivatives of a finite maximum. At zero the largest active derivative is nonnegative. Thus a convex combination of the active functions has the same minimum by convexity. Mixing its weights slightly with the uniform weights gives $g>0$, $g^t\one=1$, with
\[
 \eps l+\eps^2 b\,g^t v(y)>y\quad(0\le y<d).
\]
Indeed the other combination is bounded below by $-d$. With $P=bg^t$ the influence graph consists of a single mixed component since $K=h>0$. The counterexample of Section~\ref{sec:obstruction} satisfies the observation bound because the sum of the block bounds is $b$.
\end{proof}

\subsection{The role of the steady displacements}
Fix the whole list $h>0$ in~\eqref{eq:lengthdata} and allow all $D$ satisfying~\eqref{eq:D} and~\eqref{eq:lengthdata}. Let the distinct entries and their successive spacings be
\[
 0=r_0<r_1<\dots<r_q=R,\qquad
 L_j=r_j-r_{j-1},\qquad Q_h(y)=\prod_{j=1}^{q}(1-yL_j)^{-1},
\]
where $q$ denotes the number of distinct positive entries. For each such $D$ the parameters $\eps>0$ satisfying~\eqref{eq:obs} form an interval. We compute its two extremes to locate the graph threshold throughout this class.

\begin{theorem}\label{thm:gtvolume}
Over the stated matrices $D$, the largest interval is given by
\begin{equation}\label{eq:gtlargest}
 \eps l+\eps^2 b\,\frac{Q_h(y)-1-y R}{y^2}\le y
              \qquad\text{for some }0<y<1/\max_j L_j.
\end{equation}
The smallest is given by
\begin{equation}\label{eq:gtsmallest}
 \eps l R+2\eps\sqrt{b R^3}\le1 .
\end{equation}
Both are attained. At fixed $q,R$ the largest interval uses $Q_h(y)=(1-yR/q)^{-q}$.
\end{theorem}

Let $\tau$ be the absorption time of the chain with transient generator $-D$ started at a state of mean $R$. Ordering the states by their mean absorption times, Aldous and Shepp~\cite[\S2, (2.8)--(2.9), p.~472]{AS} obtain $\operatorname{Var}\tau\ge\sum_j L_j^2$, since ties contribute zero spacings. This is the second-moment comparison in~\eqref{eq:gtorder} at the highest level. Indeed $\sum_j L_j=R$ and
\[
 Q_h(y)=1+Ry+\tfrac12\Big(R^2+\sum_j L_j^2\Big)y^2+O(y^3).
\]
For an absorption time of fixed phase-type order the Erlang comparison in convex order is classical~\cite{OCph}. Barritz~\cite[Proposition~11]{BarPH} gives this comparison at fixed conditional mean under a cap on the number of stages in a simple successful path, allowing loops and mixtures. In~\eqref{eq:gtlargest} the product retains each spacing of the distinct state means. The argument below uses a supporting line at every state.

\begin{proof}
Add an absorbing state $0$ with $h_0=0$ and use transition rates $B_{ij}$ and absorption rates $(D\one)_i$. For a function $F$ with value $F_0$ at absorption, the generator on live states is $\mathcal Q F=-DF+(D\one)F_0$. Thus $\mathcal Q h=-\one$. For $0<y<\min(d,1/\max_j L_j)$ set $F_0=1$ and
\[
 F_i=\prod_{k=1}^j(1-y L_k)^{-1}\qquad(h_i=r_j).
\]
The piecewise linear interpolant of $F$ against $h$ has left slope $y F_i$ at each positive $h_i$. The successive slopes increase, so each of these slopes gives a supporting line. Applying this line inequality to each jump from $i$, including absorption, gives $\mathcal Q F\ge-y F$. Hence
\begin{equation}\label{eq:gtorder}
 F\le (D-y I)^{-1}D\one=\one+y h+y^2 (D-y I)^{-1}h .
\end{equation}
We have $d\le1/\max_j L_j$, since otherwise the right side would stay finite at the first pole on the left. At the last level~\eqref{eq:gtorder} gives the lower bound on $\norm{v(y)}_\infty$ used in~\eqref{eq:gtlargest}.

For attainment give each site with $h_i=r_j$ loss $1/L_j$ and just one predecessor with value $r_{j-1}$ and coefficient $1/L_j$ when $j>1$. There is no predecessor for $j=1$. Then $D^{-1}\one=h$, $d$ is the smallest loss and all the supporting lines give equality on the transitions used. The maximum of $(F_i-1-y h_i)/y^2$ is at the top level since the successive slopes exceed $y$. At fixed $q,R$, Jensen's inequality for $-\log(1-y L)$ minimizes the product at equal spacings, which also maximize the interval before the first pole.

On the other side, $\norm{D^{-1}}_\infty=R$ implies $d\ge1/R$ and $\norm{v(y)}_\infty\le R^2/(1-y R)$ for $0<y<1/R$ by the Neumann series. Independent sites of losses $1/h_i$ give equality and $d=1/R$. For $\eps lR<1$ the maximum of $(y-\eps l)(1-y R)$ on $0<y<1/R$ is $(1-\eps lR)^2/(4R)$. Otherwise no such $y$ can pass. This gives~\eqref{eq:gtsmallest}.
\end{proof}

Thus for fixed $l,b>0$ and $R\to\infty$ the threshold for $\eps$ is of order $R^{-3/2}$ uniformly over the networks in~\eqref{eq:lengthdata}. Indeed~\eqref{eq:gtsmallest} suffices at a small multiple of this scale. Conversely $Q_h(y)\ge e^{yR}$ gives the necessary bound
\[
 \eps^2 b R^3\le\max_{v>0}\frac{v^3}{e^v-1-v}<\infty .
\]

For this class, uniform tracking from $z(0)=0$ in the maximum norm on a fixed positive slow interval requires exactly $\eps R\to0$. To see necessity put $U=T/\eps$ and $r(U)=\norm{\int_0^U e^{-sD}\one\dd s}_\infty$. Since $e^{-sD}\one$ decreases componentwise, $\norm{e^{-UD}}_\infty\le r(U)/U$. If $\eps r(U)\to0$, then $r(U)/U\to0$ and splitting the integral at $U$ gives $R\le r(U)/(1-r(U)/U)$. Sufficiency follows from~\eqref{eq:track}.

\section{An exact graph threshold for a family of directed networks}\label{sec:gtdelay}

The preceding scales are guarantees over classes. We now determine both thresholds for individual nonlinear systems. Two networks transmit different signals. A tree carries a common frequency to a collection of rotating sites. These sites interact through a second directed network, and one of them feeds back into the phase at the entrance to the tree.

\subsection{A common frequency and a directed transport equation}
Use $D=\Gamma-B$ as in~\eqref{eq:D} with $D\one\ge0$ on $m\ge2$ sites and choose an observation site $o$. Assume that every site can reach $o$ along the arrows of $B$. Put $h=D^{-1}\one$ and $R=\norm h_\infty$. Write
\begin{equation}\label{eq:survive}
 k_i(v)=(e^{-vD}\one)_i=\Pr(\tau_i>v),\qquad
 h_i=\mathbb E\tau_i,\qquad v\ge0 .
\end{equation}
Here $\tau_i$ is the absorption time from site $i$ for the generator with transient part $-D$ and absorption rates $D\one$. Thus a Markov jump from $i$ to $j$ follows a transmission arrow in reverse. The survival functions are strictly decreasing, since they are nonincreasing, analytic, equal to one at zero and tend to zero. The semigroup identity gives
\begin{equation}\label{eq:survivalratio}
 k_i(v+u)\le k_i(v)\max_j k_j(u)
       \le k_i(v)\min(1,R/u)\qquad(u>0).
\end{equation}

Take a directed binary tree with $m$ terminals all at depth $r\ge1+\lceil\log_2 m\rceil$, counting the root as depth one. Single children are allowed, and one can use $O(m+r)$ vertices by retaining consecutive leaves and their ancestors at minimum depth and inserting a stem. There is one terminal per transport site. The slow phase $x$ is adjacent to the root and to $o$. At each tree vertex put a real fast coordinate $w$, with parent value $\sin x$ at the root. Write $w_i^*$ for terminal $i$. At transport site $i$ put a slow phase $\theta_i$ and two complex fast coordinates $Q_i,z_i$.

Fix $b,l>0$, and take $H_0,\chi$ from~\eqref{eq:saturate}. In fast time the equations are
\begin{equation}\label{eq:gdmodel}
 \begin{aligned}
 \theta_i'&=\eps,\qquad
 x'=-\eps\{l H_0(x)+b\chi(x)\im z_o\},\\
 Q_i'&=-Q_i+e^{\iu\theta_i},\qquad w'=-w+w_{\rm parent},\\
 z_i'&=-(Dz)_i+\iu w_i^* z_i-\im(e^{-\iu\theta_i}Q_i).
 \end{aligned}
\end{equation}
For bounded degree of the transport graph and uniformly bounded $\gamma_i$, these are bounded-degree networks with common bounds on all derivatives of each fixed order on fixed bounded tubes for $\eps\le1$. The frozen fast derivative is block triangular in $Q,w,z$. The last diagonal block generates a flow bounded in lengths by $e^{-sD}$ by the skew frequency term. Hence the frozen spectral abscissa is at most $-\min(1,d)$. If the transport network is acyclic with $\Gamma=I$, every frozen fast eigenvalue has real part $-1$ at every configuration.

In this section an invariant graph means a continuous graph of all fast variables over $(x,\theta)$, with no prescribed size restriction, invariant under the flow. The critical graph consists of the fast equilibria for frozen phases at $\eps=0$. In order, the critical graph and the values of $Q_i$ on any bounded complete history at $\eps>0$ are
\begin{align}
 &Q_i=e^{\iu\theta_i},\qquad w=\sin x,\qquad z_i=0 ,
      \label{eq:gdcrit}\\
 &Q_i=q(\theta_i)=e^{\iu\theta_i}/(1+\iu\eps),\qquad
 -\im(e^{-\iu\theta_i}Q_i)=\nu=\eps/(1+\eps^2).
      \label{eq:gdq}
\end{align}
Indeed $q(\theta_i)$ solves the driven equation for $Q_i$, and a nonzero difference would be unbounded in the past. Thus slow rotation of $\theta_i$ generates the same real forcing at each transport site. On~\eqref{eq:gdcrit} the reduced equations in slow time are $\dot x=-l H_0(x)$ and $\dot\theta_i=1$. Tracking measures the maximum of the fast distances from~\eqref{eq:gdcrit} at the instantaneous phases.

For an exponential weight $y$ on past histories define
\begin{equation}\label{eq:gdtilt}
 \begin{aligned}
 S_{D,r}(y)&=(1-y)^{-r}\big((D-yI)^{-1}h\big)_o\\
   &=(1-y)^{-r}\,\frac{\EE e^{y\tau_o}-1-y h_o}{y^2},
       \qquad 0\le y<\min(1,d).
 \end{aligned}
\end{equation}
The second expression uses continuity at zero. It follows by integrating~\eqref{eq:survive} twice, since for $J(v)=\int_v^\infty k_o(t)\dd t=(e^{-vD}h)_o$ the transform $\int_0^\infty e^{yv}J(v)\dd v$ equals the fraction in~\eqref{eq:gdtilt}. The function $S_{D,r}$ is strictly increasing, strictly convex and diverges at the right endpoint. For the last claim when $d<1$, take a nonnegative nonzero eigenvector of $-D$ at $-d$. Its entry at $o$ is positive by reachability, and $h$ dominates a positive multiple of it.

\begin{theorem}\label{thm:gddelay}
For the individual system~\eqref{eq:gdmodel} the following hold.
\begin{enumerate}
 \item Along any sequence with $\eps\to0$, uniform tracking of~\eqref{eq:gdcrit} from initial states on it over a fixed positive slow interval in maximum norm holds if and only if
 \begin{equation}\label{eq:gdtracking}
   \eps(R+r)\longrightarrow0 .
 \end{equation}
 For all initial fast errors bounded by $a_\eps$ one needs in addition $a_\eps\to0$. The slow trajectories then converge uniformly to the reduced trajectories on that interval.
 \item For any $\eps>0$ an invariant graph over the entire torus of $(x,\theta)$ exists if and only if
 \begin{equation}\label{eq:gdcondition}
  \eps l+\eps b\nu S_{D,r}(y)\le y
       \qquad\text{for some }0<y<\min(1,d) .
 \end{equation}
 Whenever it exists, the graph is unique, $C^1$ and exponentially attracting, including at equality. The attraction constants can depend on the index. If the test fails there is no continuous invariant graph over these phases anywhere.
\end{enumerate}
\end{theorem}

\begin{proof}
\partproof{(1)}
The error in $Q$ relative to~\eqref{eq:gdcrit} is at most $\eps+(a_\eps+\eps)e^{-s}$ by~\eqref{eq:gdq}. In the transport equation the homogeneous length comparison $e^{-sD}$ has row sums at most one. The steady input $\nu$ and the decaying initial error therefore give
\[
 \max_i\abs{z_i(s)}\le 2a_\eps+\eps+\nu R .
\]
When $a_\eps+\eps R$ stays bounded, the drift of $\sin x$ is $O(\eps)$ in fast time. Successive comparison along the tree gives errors $O(a_\eps+\eps r)$. The slow velocity in slow time differs from the reduced one by at most $b\abs{z_o}$, proving sufficiency.

For necessity start on~\eqref{eq:gdcrit} at $x=0$. The tree stays zero, $z$ remains real and $x$ stays zero. At time $s$ the transport response differs in maximum norm by at most $\eps$ from
\[
 \nu\int_0^s e^{-vD}\one\dd v ,
\]
since the initial mismatch with~\eqref{eq:gdq} gives a decaying input. At $s=T/\eps$ the splitting argument after Theorem~\ref{thm:gtvolume} gives necessity of $\eps R\to0$, as $\nu/\eps\to1$.

If $\eps R\to0$ and $\eps r$ stays bounded below by a positive number on a subsequence, take $x(0)=\pi/4$. The phase follows $\dot x=-lH_0(x)$ up to $o(1)$ on fixed slow intervals. This motion is strictly decreasing at first. At a fixed positive slow time within the interval and below half the lower bound on $\eps r$, the terminal tree signals still differ from their initial value by $o(1)$. Indeed the response to a bounded boundary change is bounded by a constant times the lower tail of a gamma variable of mean $r$ and variance $r$, evaluated at $s\le r/2$. This contradicts tracking. Taking the initial error as large as $a_\eps$ shows the necessity of $a_\eps\to0$ already at time zero.

\partproof{(2)}
We first compare complete histories near the stationary phases. We then prove sufficiency on the intervening arcs by changing the phase coordinate. Finally we use two reflected histories to rule out a graph if the test fails.

\partproof{Step 1. The stationary phases.}
Impose~\eqref{eq:gdq}. The equations for $x,w,z$ are then autonomous. The product
\begin{equation}\label{eq:gdbox}
 \abs w\le1\ \text{on the tree},\qquad \abs{z_i}\le\nu h_i\quad (1\le i\le m)
\end{equation}
is forward invariant and contains all bounded complete histories by scalar comparison in the tree and the bound $e^{-sD}$ for transport differences with prescribed frequencies. Every phase $x$ has a bounded past in this product by the finite-interval shooting in Section~\ref{sec:components}. The tree signals at each depth coincide on such pasts, by uniqueness for a prescribed boundary path. Through a given $x$ history all bounded tree and transport states are determined in the same way.

Let $\mathcal D$ be the matrix on all tree and transport sites with unit tree diagonal, entries $-1$ from parent to child, transport block $D$ and coefficient $-\nu h_i$ from terminal $i$ to transport site $i$. Take $V=e_{\rm root}$ at the tree root. Differences in fast lengths in~\eqref{eq:gdbox} satisfy the forward derivative bound $-\mathcal D Z+V\abs{\sin x-\sin\tilde x}$. In fact the common part of the frequency term on a difference is skew, and a change in the frequency costs at most $\nu h_i$ times the change in its tree signal. By substitution along the tree,
\begin{equation}\label{eq:gdlip}
 L(y)=(\mathcal D-yI)^{-1}V,\qquad
 L_{\rm tree}(k;y)=(1-y)^{-k},\qquad
 L_o(y)=\nu S_{D,r}(y)
\end{equation}
at depth $k$ and at the observation site, respectively.

At $x=\pm\pi/2$ the phase is stationary. Around either value choose a small closed interval $J$ on which the derivative in $x$ of the unscaled slow field is at least $l/2$ throughout~\eqref{eq:gdbox}. This is possible since $\chi$ and its derivative vanish at the center and $H_0'=-1$ there. All pasts through phases of $J$ stay in $J$ and tend to its center backwards. For two such pasts, integration of the forward fast comparison and the backward phase inequality gives
\begin{equation}\label{eq:face}
 \sup Z\le L(0)\sup X,\qquad
 \sup X\le X(0)+\frac{2b}{l}\max_J\chi\, L_o(0)\sup X ,
\end{equation}
where $X$ is the absolute phase difference in $J$, the suprema are over the past, and the terminal time is zero. We shrink $J$ so the last multiplier is below $1/2$. Thus these pasts are unique for fixed terminal phase, independently of any graph test, and depend Lipschitz continuously on that phase in the uniform norm. The same estimates on bounded variational histories give uniqueness for prescribed terminal direction. The compact-interval difference quotient argument of Proposition~\ref{prop:c1} gives $C^1$ dependence of the fast value through the stationary phase.

\partproof{Step 2. The open arcs.}
On either open arc between the stationary phases use a real coordinate $\xi$ with $\mathrm d\xi/\mathrm dx=1/\chi(x)$. The endpoints are at infinite distance and cannot be reached in finite time by uniqueness. In this coordinate
\[
 \xi'=-\eps\left(l\,H_0(x)/\chi(x)+b\im z_o\right).
\]
With $t_0=\sin^2 x$ we have
\begin{equation}\label{eq:stretch}
 \frac{\mathrm d(H_0/\chi)}{\mathrm d\xi}
   =1-2t_0+\frac{4t_0^2}{1+t_0}\le1,\qquad
 \left|\frac{\mathrm d(\sin x)}{\mathrm d\xi}\right|\le1 .
\end{equation}
Thus the derivative bounds on this arc are exactly of the form used for~\eqref{eq:diff}, with $A=\eps l$, $U=\eps b\,e_o^t$ at the observation site, and $\mathcal D,V$ from Step~1. All sites belong to a single mixed component, since every tree vertex has a terminal descendant and every transport site has a path to $o$. By~\eqref{eq:gdlip} the condition~\eqref{eq:resolvent} is precisely~\eqref{eq:gdcondition}.

Suppose the test passes and let $a$ be the smaller interval endpoint. Lemma~\ref{lem:ric} gives $S=L(a)$, since $T=A+US$ is the scalar $a$ and $(\mathcal D-aI)S=V$. For two bounded fast histories on the same arc, apply Lemma~\ref{lem:comp} on each finite interval with $X=\abs{\xi-\tilde\xi}$. Only $Z$ needs to be bounded at the remote end, as the term $-S X$ was discarded. We obtain $Z\le S X$ and $X(t)\le e^{at}X(0)$ in backward time. This proves uniqueness and gives the required difference quotient bounds for Lemma~\ref{lem:uniqvar} and Proposition~\ref{prop:c1}, locally on the arc. We conclude that the entire graph $\psi(x)$ for the tree and transport is $C^1$, with
\[
 \chi(x)\abs{\psi'(x)}\le L(a)
\]
also at the stationary phases by Step~1. Adjoining~\eqref{eq:gdq} gives the unique full graph.

For an arbitrary trajectory let $E$ be the column of tree and transport distances to $\psi(x)$ and put $e_Q=\max_j\abs{Q_j(0)-q(\theta_j(0))}$. Differentiating the errors along the graph gives
\[
 D^+ E\le (-\mathcal D+L(a)U)E+\one e^{-s} e_Q .
\]
Indeed the frequency difference multiplies a graph value bounded by $\nu h_i$, and the change of slow velocity is bounded by $\eps b\chi(x)E_o$. The estimate therefore holds even outside~\eqref{eq:gdbox}. Lemma~\ref{lem:ric} gives exponential decay since $\sa(-\mathcal D+L(a)U)<0$, and the additional input decays at rate one.

\partproof{Step 3. A collision above a common phase.}
Assume now that~\eqref{eq:gdcondition} fails. On any full graph~\eqref{eq:gdq} holds. Pick $x_0<\pi/2$ in the interior of the upper interval of Step~1, sufficiently close to $\pi/2$ that $-x_0$ lies in the lower interval. The unique bounded histories through these phases are related by
\[
 x\mapsto-x,\qquad w\mapsto-w,\qquad z\mapsto\overline z
\]
since the reduced equations after~\eqref{eq:gdq} have this symmetry. The two histories can be taken with identical $\theta$ lists on a proposed graph, by uniqueness in Step~1.

Follow the trajectory from $x_0$ while the phase is positive. The common terminal signal $w^*$ is the convolution of $\sin x$ with the unit-mass kernel $e^{-v}v^{r-1}/(r-1)!$ on $v\ge0$. If $x$ has decreased from $\pi/2$ up to the current time while positive, $w^*$ is positive and nonincreasing throughout the past. Since the sites have a common rotation, integration from the past gives
\begin{equation}\label{eq:gdsine}
 \im z_i(s)=\nu\int_0^\infty k_i(v)
             \sin\left(\int_0^v w^*(s-t)\dd t\right)\dd v>0 .
\end{equation}
To see the sign, change variable to the argument of the sine. It increases to infinity with positive nondecreasing derivative. The new weight is integrable and strictly decreasing by~\eqref{eq:survive}. Pairing successive positive and negative half-periods proves the inequality. Thus a first zero of the phase velocity on the positive arc is impossible, and~\eqref{eq:gdsine} holds also at a first hit of $x=0$.

If there is no hit, $x(s)\downarrow0$ by the drift term. Then $w^*\to0$ and $z_i\to\nu h_i$ by integration against the stable kernels. Write $Y$ for the tree signals and imaginary transport coordinates and $\mathcal D=\widehat\Gamma-\mathcal B$ for the diagonal and off-diagonal splitting. For every small $\tau>0$, eventually
\begin{equation}\label{eq:gdlog}
 -x'\ge(1-\tau)(Ax+UY),\qquad
 Y'\ge-\big(\widehat\Gamma-(1-\tau)\mathcal B\big)Y+(1-\tau)Vx
\end{equation}
in forward time. Indeed $H_0(x)/x,\chi(x),\sin(x)/x\to1$ and the input to the imaginary part at site $i$ from the tree is $w_i^*\re z_i$. For small $\tau$ this is impossible by Lemma~\ref{lem:tail} and persistence of the empty interval.

Hence there is a finite first hit. All imaginary components are positive there by~\eqref{eq:gdsine}. The reflected trajectory reaches zero at the same time with negative imaginary coordinates and the same $\theta$ list. These two points cannot lie on one graph.
\end{proof}

\subsection{Joint limits of the two lengths}\label{sec:joint}
Since $\eps\nu=\eps^2/(1+\eps^2)$ increases strictly, the test~\eqref{eq:gdcondition} passes precisely for $0<\eps\le\eps_c$. Here $\eps_c>0$ is determined by a unique tangency. In fact the difference between the left and right sides is strictly convex with positive values at zero and near the upper endpoint, and its minimum passes strictly through zero as $\eps$ increases. The tracking criterion contains only $R$ and $r$. The asymptotics of $\eps_c$ can also depend on tails of the law in~\eqref{eq:survive}.

Assume $R\to\infty$ and $\inf h_o/R>0$. Denote the scale $R$ by $N$ when used as a sequence index. It need not be an integer. Put
\begin{equation}\label{eq:gdmoment}
 T_N=\tau_o/N,\qquad \mu=\tfrac12\EE\tau_o^2=(D^{-2}\one)_o
                  \asymp N^2 .
\end{equation}
The last comparison follows from Jensen's inequality and $\norm{D^{-1}}_\infty=N$. For $0<y<1$,
\begin{equation}\label{eq:gdneumann}
 \EE e^{y T_N}\le(1-y)^{-1}
\end{equation}
by~\eqref{eq:gdtilt} and the Neumann series. In particular the laws are tight and their means are uniformly integrable.

When $r/N\to\rho<\infty$, assume $T_N\Rightarrow T$. We need the exponential moments of $T$ and two bounds on the moments before the limit. Define
\begin{equation}\label{eq:beta}
 \begin{aligned}
 \beta&=\sup\{y>0:\limsup_N\EE e^{yT_N}<\infty\},\\
 \widehat\beta&=\sup\{y>0:\liminf_N\EE e^{yT_N}<\infty\},\\
 b_T&=\sup\{y>0:\EE e^{yT}<\infty\}.
 \end{aligned}
\end{equation}
Thus $1\le\beta\le\widehat\beta\le b_T$ by~\eqref{eq:gdneumann} and lower semicontinuity. The first bound on moments holds eventually along the sequence and the second along a subsequence, at each strictly smaller positive argument. Put
\begin{equation}\label{eq:gdlimM}
 M(y)=e^{\rho y}\frac{\EE e^{yT}-1-y\EE T}{y^2},\quad
 m_z=\sup_{0<y<z}\frac y{M(y)}\quad (1\le z\le\infty),\quad
 m_{\rm law}=m_\infty ,
\end{equation}
with continuous extension of $M$ at zero and $y/\infty=0$ for $y>0$. Since $\EE T>0$, Jensen's inequality gives vanishing of the ratio at zero and infinity. By lower semicontinuity of $M$ the maximum of $y/M(y)$ is attained at some finite positive $y$. The maximizer is unique by strict convexity of $M$ on its domain of finiteness, as seen by writing the fraction in $M$ as $\EE\int_0^T(T-t)e^{yt}\dd t$. The ratio increases strictly to its maximum and then decreases as long as $M$ remains finite, by the sign of $M-yM'$. At $b_T<\infty$ we have $M(b_T)=\lim_{y\uparrow b_T}M(y)$ by monotone convergence. Thus $m_z$ is continuous and nondecreasing, with $m_{b_T}=m_{\rm law}$.

We distinguish the limits of $r/N$ in $[0,\infty]$. For $r/N\to\infty$ the second moment in~\eqref{eq:gdmoment} suffices. Put $q_*=r/\mu$.

\begin{theorem}\label{thm:gdscales}
For the data just specified the following limits hold.
\begin{enumerate}
 \item If $r/N\to\rho<\infty$ and $T_N\Rightarrow T$, then
 \begin{equation}\label{eq:gdscale}
  \liminf_N b\eps_c^2 N^3=m_\beta,\qquad
  \limsup_N b\eps_c^2 N^3=m_{\widehat\beta}.
 \end{equation}
 \item Let $r/N\to\infty$. If $q_*\to0$, then $\eps_c\sqrt{\mu r}\to1/\sqrt{be}$. If $q_*\to\kappa\in(0,\infty)$, then $\eps_c r$ tends to the unique $c>0$ satisfying
 \[
 \min_{y\ge0}\big(c l+(b c^2/\kappa)e^y-y\big)=0 .
 \]
 \item If $q_*\to\infty$, then
 \begin{equation}\label{eq:gdlong}
 \eps_c r l=\log q_*-2\log\log q_*+\log\frac{l^2}{b e}+o(1).
 \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\partproof{(1)}
With $y$ now the scaled rate, put
\begin{equation}\label{eq:finiteM}
 M_N(y)=N^{-2}S_{D,r}(y/N)
      =(1-y/N)^{-r}\frac{\EE e^{yT_N}-1-y\EE T_N}{y^2} .
\end{equation}
This expression is finite on $0\le y<N\min(1,d)$ and we take $M_N=+\infty$ beyond that interval on the positive axis. Indeed the divergence at the first pole was verified after~\eqref{eq:gdtilt}. On every compact subinterval of $[0,\beta)$, $M_N\to M$ uniformly, by weak convergence with a common exponential moment at a larger argument. For each $0<y<\widehat\beta$ the same convergence holds on $[0,y]$ along some subsequence. The graph inequality is
\begin{equation}\label{eq:scaledtest}
 a_N+B_N M_N(y)\le y,\qquad
 a_N=\eps N l,\qquad B_N=b\eps\nu N^3 .
\end{equation}
For $\eps=c N^{-3/2}$ with $c>0$ we have $a_N\to0$ and $B_N\to bc^2$. If $bc^2<m_\beta$, a fixed $y<\beta$ passes strictly for all large $N$. If $bc^2<m_{\widehat\beta}$, a fixed $y<\widehat\beta$ passes strictly along a subsequence. These give both lower bounds in~\eqref{eq:gdscale}.

Conversely suppose the test passes along a subsequence at rates $y_N$. These rates stay away from zero and infinity by~\eqref{eq:finiteM} and Jensen's inequality with $\inf\EE T_N>0$. Write $y_0$ for their lower limit along this subsequence. For every $0<y<y_0$ the moments $\EE e^{yT_N}$ are bounded there for large $N$ by~\eqref{eq:finiteM}--\eqref{eq:scaledtest}. Thus $y_0\le\widehat\beta$, and even $y_0\le\beta$ if the test passes along the entire tail. Along indices with $y_N\to y_0$, lower semicontinuity and $M_N(y)\le M_N(y_N)$ give $bc^2 M(y)\le y_0$. Letting $y\uparrow y_0$ gives $bc^2\le m_{\widehat\beta}$, or $bc^2\le m_\beta$ in the entire-tail case. These are the required upper bounds.

\partproof{(2)}
At scale $y/r$ write
\[
 P_r(y)=S_{D,r}(y/r)/\mu .
\]
Throughout its positive domain $P_r(y)\ge e^y$ by~\eqref{eq:gdtilt}. Locally uniformly for $y\ge0$, $P_r(y)\to e^y$ since the resolvent differs from its value at zero by a relative $O(yN/r)$ in the observed response. More explicitly the absolute difference in $\big((D-(y/r)I)^{-1}h\big)_o$ is at most $N^2(yN/r)/(1-yN/r)$ for $yN/r<1$, and $\mu\asymp N^2$. The graph test becomes
\begin{equation}\label{eq:longtest}
 \eps r l+\frac{b\eps^2\mu r}{1+\eps^2}P_r(y)\le y .
\end{equation}
For $q_*\to0$ test $\eps=c/\sqrt{\mu r}$, for which $\eps r\to0$. For $q_*\to\kappa>0$ finite test $\eps=c/r$. The lower bound by $e^y$ confines candidate rates to a compact set for each $c>0$. Passing to the minimum of the limiting difference gives the assertions, using $\max_{y\ge0} y e^{-y}=1/e$ in the first case. In the second case the minimum is continuous for $c>0$, strictly increasing, negative for small $c$ and positive for large $c$, and the zero is attained at an interior rate.

\partproof{(3)}
Set $a=\eps r l$. Then~\eqref{eq:longtest} reads
\[
 a+\frac{b a^2}{l^2 q_*(1+\eps^2)}P_r(y)\le y .
\]
For $y=O(\log q_*)$ we have $P_r(y)=(1+o(1))e^y$ uniformly, by the estimate in part~(2) and $yN/r+y^2/r=o(1)$. Since $\max_{y\ge a}(y-a)e^{-y}=e^{-1-a}$, the test passes at $a=(\log q_*)/2$ with $y=1+a$ and fails at $a=2\log q_*$ by $P_r(y)\ge e^y$. Thus at $a_c=\eps_c r l$ the maximum of $(y-a_c)/P_r(y)$ is $(1+o(1))e^{-1-a_c}$ by testing $1+a_c$. At tangency this yields
\[
 \frac b{l^2 q_*}a_c^2 e^{1+a_c}=1+o(1) .
\]
Taking logarithms gives $a_c\sim\log q_*$ and then~\eqref{eq:gdlong}.
\end{proof}

In~\eqref{eq:gdscale} take $\eps=cN^{-3/2}$ with $bc^2>m_{\widehat\beta}$. There is tracking from~\eqref{eq:gdcrit} with no continuous invariant graph. In~\eqref{eq:gdlong} take $\eps r\to c>0$ finite. The graph exists, but at $x=\pi/4$ its terminal tree value tends to $\sin x(-c)$ for the reduced motion $\dot x=-lH_0(x)$ through that phase at time zero. Indeed $\abs{z_o}\le\nu N=o(1)$ everywhere on the graph, so its phase history converges on each bounded backward slow interval by Gronwall. The terminal signal averages $\sin x$ on this history against a gamma lag of slow mean $\eps r\to c$ and variance $\eps^2 r\to0$. The limit is strictly greater than $\sin(\pi/4)$. In this regime even the values of the invariant graph fail to approach the critical graph.

\section{First crossing and the information lost in a weak limit}\label{sec:gdpassage}

The reduced motion from a small positive phase approaches zero without crossing it. We now ask when the actual phase first reaches zero. For the initial states in Theorem~\ref{thm:gpzero} the finite system has the graph threshold of Theorem~\ref{thm:gddelay}. For shrinking initial phases the limiting first-zero threshold depends on the limiting absorption law and the limiting relative depth of the tree.

\subsection{The phase equation with memory}\label{sec:memory}
Take $N=R\ge2$, fix $0<A\le1$ and start~\eqref{eq:gdmodel} at $x_0=A/N$ with all tree values $\sin x_0$, transport states $z=0$ and arbitrary initial $\theta_i$. We consider both $Q_i=q(\theta_i)$ from~\eqref{eq:gdq} and the critical preparation $Q_i=e^{\iu\theta_i}$ from~\eqref{eq:gdcrit}. In time $u=s/N$ set
\begin{equation}\label{eq:gppar}
 X_N=Nx,\qquad Y_N=z_o/(\nu N),\qquad
 a_N=\eps N l,\qquad B_N=b\eps\nu N^3 .
\end{equation}
Use a continuous real lift and extend $X_N$ by $A$ before zero. For $t\ge0$ put
\begin{align}
 h_N(X)&=\tfrac N2\sin(2X/N),\qquad g_N(X)=N\sin(X/N),\qquad
 c_N(X)=\chi(X/N),\nonumber\\
 K_N(t)&=k_o(Nt)=\Pr(T_N>t),\qquad
 \mu_N(\dd t)=N e^{-Nt}(Nt)^{r-1}\dd t/(r-1)! .\label{eq:gpkernels}
\end{align}
Write $W_N=\mu_N*g_N(X_N)$ for causal convolution using the entire past. Direct solution of the $Q$ equation, the tree filters and the common rotation in the transport equation gives
\begin{equation}\label{eq:gpexact}
 \begin{aligned}
 X_N'&=-a_N h_N(X_N)-B_N c_N(X_N)\im Y_N ,\\
 Y_N(u)&=\int_0^u K_N(t)d_N(u-t)
       \exp\left(\iu\int_0^t W_N(u-j)\dd j\right)\dd t ,\\
 d_N(v)&=1\quad\text{or}\quad
   1-e^{-Nv}\big(\cos(\eps N v)-\eps\sin(\eps N v)\big),
 \end{aligned}
\end{equation}
respectively for the two preparations. Indeed $Nw_i^*=W_N$ at all terminals, and $\iu w_i^*$ is the same scalar at every site. The matrix factor in the transport propagator is therefore $e^{-NtD}$. In the second preparation the initial difference $e^{\iu\theta_i(0)}-q(\theta_i(0))$ decays at rate one in fast time, giving the second $d_N$.

For a sequence as in Theorem~\ref{thm:gdscales}\textup{(1)} put $K(t)=\Pr(T>t)$. The linear response to a small phase after the initial forcing transient uses the kernels
\begin{equation}\label{eq:gpm}
 \begin{aligned}
 L_N(v)&=\int_v^\infty K_N(t)\dd t,\qquad p_N=\mu_N*L_N,\\
 L(v)&=\int_v^\infty K(t)\dd t,\qquad p(v)=L(v-\rho)
 \end{aligned}
\end{equation}
with $L_N,L$ set to zero for $v<0$. Their positive exponential transforms are $M_N,M$ of~\eqref{eq:finiteM} and~\eqref{eq:gdlimM}, respectively, for $p_N,p$. This follows by Fubini and the gamma transform. In particular $p$ has positive mass on an interval of positive lags.

\begin{proposition}\label{prop:gplimit}
Under the hypotheses of Theorem~\ref{thm:gdscales}\textup{(1)}, suppose $\eps N^{3/2}\to\lambda\ge0$ and put $B_*=b\lambda^2$. On compact $u$ intervals in $[0,\infty)$ we have $X_N\to X$ in $C^1$ and $Y_N\to Y$ uniformly, where
\begin{equation}\label{eq:gplimit}
 \begin{aligned}
 X'&=-B_*\im Y,\qquad X|_{(-\infty,0]}=A ,\\
 Y(u)&=\int_0^u K(t)
       \exp\left(\iu\int_0^t X(u-\rho-j)\dd j\right)\dd t .
 \end{aligned}
\end{equation}
For every $0\le y<\beta$ the kernels $K_N,p_N$ converge to $K,p$ in $L^1(e^{yt}\dd t)$. The transforms $M_N$ and all fixed derivatives converge locally uniformly in the complex half-plane $\re y<\beta$.
\end{proposition}

\begin{proof}
Survival functions converge at every continuity point of $K$. The bound at a larger exponential weight from~\eqref{eq:beta} controls the tails for $K_N$ and $L_N$. The gamma laws $\mu_N$ have mean $r/N\to\rho$ and variance $r/N^2\to0$, with bounded moments at any fixed exponential weight on a tail. Thus $p_N\to p$ in the stated norms by translation continuity applied to $L$ and concentration of $\mu_N$. Using a slightly larger weight again gives the assertions on transforms and derivatives.

In~\eqref{eq:gpexact} one has $\norm{d_N-1}_{L^1(0,\infty)}=O(1/N)$. Since $\int K_N\le1$ and $a_N\to0$, the phases are uniformly bounded and Lipschitz on each fixed interval, including the extension by $A$. The moment bounds give $W_N(u)=X_N(u-\rho)+o(1)$ uniformly there. Thus substitution of the limiting kernels and scalar nonlinearities costs $o(1)$ uniformly. The remaining difference of right sides is bounded by $o(1)$ plus a constant times the supremum of the phase error up to the given time. This gives both convergence assertions by Gronwall. The same Lipschitz estimate gives existence and uniqueness for~\eqref{eq:gplimit} by successive approximations.
\end{proof}

\subsection{A finite-index equivalence and its limit}\label{sec:hit}
For deterministic $T=1$ and $\rho>0$, $p(v)=(1+\rho-v)\one_{[\rho,\rho+1]}(v)$. The equivalence between oscillation of all solutions of the autonomous \emph{linear} equation with delay kernel $B_*p$ and absence of real characteristic roots is covered by~\cite[Theorem~3.1]{MalSab} for $B_*>0$. We study the nonlinear first zero for specified histories, allowing $\rho=0$, unbounded support of the delay, and the initial transient in~\eqref{eq:gpexact}.

\begin{theorem}\label{thm:gpzero}
Take initial values $w=\sin x_0$, $z=0$ and arbitrary phases $\theta_i$.
\begin{enumerate}
 \item At finite size take any $R>0$ and $0<x_0<\pi/2$. Use $Q_i=q(\theta_i)$ with any $\eps>0$, or use $Q_i=e^{\iu\theta_i}$ with $R\sin x_0\le1$ and $0<\eps\le\eps_0(l)$ for a sufficiently small constant independent of the network and $b$. Then $x$ has a finite first zero if and only if~\eqref{eq:gdcondition} fails.
 \item In~\eqref{eq:gplimit} with $0<A\le1$ a finite first zero occurs exactly when $B_*>m_{\rm law}$. Every first zero in \textup{(1)} and \textup{(2)} has strictly negative phase derivative.
 \item For either preparation of Section~\ref{sec:memory} with $x_0=A/N$, under the assumptions of Proposition~\ref{prop:gplimit}, the first zero times in units $u$ converge to the first zero time in~\eqref{eq:gplimit}, with $+\infty$ allowed for absence of a hit.
\end{enumerate}
\end{theorem}

\begin{proof}
\partproof{(1)}
We prove positivity of the imaginary part, then control the transient on the side where a graph exists. For the critical preparation it suffices, in addition to $R\sin x_0\le1$, to take
\[
 0<\eps\le\tfrac14,\qquad \eps l\le\tfrac14,\qquad
 4e^{-1/(4\eps)}\le e^{-2}\eps l .
\]
Indeed $e^{-1/(4\eps)}/\eps$ tends to zero at zero and is increasing up to $1/4$, since its logarithmic derivative is $(1-4\eps)/(4\eps^2)$. Thus the three restrictions hold on an interval depending only on $l$. The preparation $Q_i=q(\theta_i)$ allows every $\eps>0$.

\partproof{Step 1. Monotonicity until the hit.}
For the critical preparation write $d(s)=d_N(s/N)$ in fast time. For $0<\eps\le1/4$,
\begin{equation}\label{eq:dtrans}
 d(s)>0\quad(s>0),\qquad
 (d(s)-1)_+\le2e^{-s}\one_{\{s\ge1/(2\eps)\}} .
\end{equation}
Indeed $d(0)=0$ and $d'(s)=(1+\eps^2)e^{-s}\cos(\eps s)>0$ up to $1/(2\eps)$. On this interval $\cos(\eps s)-\eps\sin(\eps s)>0$, so $d(s)<1$. Thereafter $\abs{d(s)-1}\le2e^{-s}\le2e^{-2}<1$. For the first preparation take $d=1$.

In fast time the formula for each imaginary coordinate is
\begin{equation}\label{eq:imagtrans}
 \im z_i(s)=\nu\int_0^s k_i(v)d(s-v)
     \sin\left(\int_0^v w^*(s-t)\dd t\right)\dd v .
\end{equation}
While $x$ is positive and decreasing, $0<w^*\le\sin x_0$ and $w^*$ is nonincreasing by the tree convolution with constant past. As in~\eqref{eq:gdsine}, pair each negative sine contribution with the positive one a half-period earlier in angle. The Jacobian is nonincreasing, and for $d=1$ strict positivity follows from the strict decrease of $k_i$.

For the critical preparation, the corresponding lags $v'>v$ satisfy $v'-v\ge\pi/\sin x_0\ge\pi$. By~\eqref{eq:survivalratio} and $R\sin x_0\le1$,
\[
 \frac{k_i(v')}{k_i(v)}\le\frac1\pi,\qquad d(s-v)\ge 1-2e^{-\pi}.
\]
By~\eqref{eq:dtrans}, $d(s-v')\le1+2e^{-2}<\pi(1-2e^{-\pi})$. Thus the negative contribution is strictly smaller in modulus than its positive partner.

This proves $\im z_i>0$ at every positive time through a first zero, initially for small times and then by excluding a first loss of strict decrease. Indeed $x'(0)<0$ by the drift term, and the tree signal stays strictly positive even at a first hit. At that hit $x'<0$.

If there is no hit, the positive phase tends to zero by the drift term. Then $w^*\to0$ and $z_i\to\nu h_i$ by stability, since the extra real forcing in~\eqref{eq:gpexact} decays. Thus~\eqref{eq:gdlog} holds on a tail, the transient being absent from the imaginary equations. The same argument with Lemma~\ref{lem:tail} as in Theorem~\ref{thm:gddelay} requires~\eqref{eq:gdcondition}.

\partproof{Step 2. A barrier including the initial transient.}
Suppose~\eqref{eq:gdcondition} holds. Use fast time $s$ and let $y$ be the smaller root, including a double root, of
\[
 y=\eps l+c S_{D,r}(y),\qquad c=\eps b\nu .
\]
Then $c S_{D,r}'(y)\le1$. In the second preparation we assume $\eps l\le1/4$. Since $S_{D,r}'/S_{D,r}\ge r/(1-y)$ and $r\ge2$, we have
\begin{equation}\label{eq:boundedrate}
 y\le(1+r\eps l)/(1+r)\le1/2
\end{equation}
in this preparation.

Let $g_r$ be the unit-rate gamma density of shape $r$, $J(v)=\int_v^\infty k_o(t)\dd t$ for $v\ge0$, and $P=g_r*J$, with both factors zero at negative lags. Its transform is $S_{D,r}$. Extend $x$ by $x_0$ before zero. Up to a first hit,~\eqref{eq:gpexact} implies
\begin{equation}\label{eq:translower}
 x'\ge-\eps l x-c(P*x)-c x_0 J_+(s),\quad
 J_+(s)=\int_0^s k_o(v)v(d(s-v)-1)_+\dd v .
\end{equation}
Indeed the sine of a nonnegative angle is at most the angle. In the term using $d=1$ we bound $w^*$ by $g_r*x$, extend the positive integral to all lags and exchange integrals, obtaining $P*x$. The extra positive part costs at most $v x_0$ per unit of forcing since the tree signal is at most $x_0$. Also $0\le H_0(x)\le x$ and $0\le\chi(x)\le1$ here.

Write $Z(s)=e^{ys}x(s)/x_0$ and $g(s)=c e^{ys}J_+(s)$. By~\eqref{eq:translower},
\[
 Z'(s)\ge c\int_0^\infty e^{yv}P(v)\big(Z(s)-Z(s-v)\big)\dd v-g(s).
\]
Put $W=Z-1$ on $s\ge0$ and $W=0$ on $s<0$. For $v>s$ the difference in parentheses equals $W(s)-W(s-v)+1-e^{-y(v-s)}$. Integrating from $0$ to $s$ and using $W(0)=0$ gives
\begin{equation}\label{eq:barrier}
 \begin{aligned}
 W(s)&\ge (k*W)(s)+\int_0^s(F(v)-g(v))\dd v,\\
 k(t)&=c\int_t^\infty e^{yv}P(v)\dd v,\qquad
 F(t)=c\int_t^\infty e^{yv}P(v)(1-e^{-y(v-t)})\dd v .
 \end{aligned}
\end{equation}
For $d=1$ we already have $g=0$.

For the critical preparation we compare the two cumulative inputs over the same range of lags. By~\eqref{eq:dtrans}, $g$ vanishes up to $1/(2\eps)\ge1$. For $s\ge1$, applying Fubini and~\eqref{eq:boundedrate} gives
\begin{equation}\label{eq:errorcumul}
 \int_0^s g(t)\dd t
 \le 4c e^{-1/(4\eps)}\int_0^{s-1} k_o(v)\,v e^{yv}\dd v .
\end{equation}
Indeed the remaining integral of $2e^{-(1-y)t}$ from $1/(2\eps)$ to infinity is at most $4e^{-1/(4\eps)}$.

Let $U$ have density $g_r$. By the definitions of $P$ and $J$,
\[
 F(t)=c\int_0^\infty k_o(v)\int_0^v
          \EE\big[(e^{y(U+j)}-e^{yt})_+\big]\dd j\dd v .
\]
Restrict to $v\le s-1$, $0\le t\le j+1$ and $U\ge2$. The last event has probability at least $e^{-2}$ and on it the integrand inside the expectation is at least $y e^{yj}$. Hence
\[
 \int_0^s F(t)\dd t\ge c e^{-2} y\int_0^{s-1} k_o(v)
        \int_0^v(1+j)e^{yj}\dd j\dd v
 \ge c e^{-2} y\int_0^{s-1} k_o(v)\,v e^{yv}\dd v ,
\]
since $(j e^{yj})'\le(1+j)e^{yj}$. This dominates~\eqref{eq:errorcumul} because $4e^{-1/(4\eps)}\le e^{-2}\eps l\le e^{-2}y$. Thus $\int_0^s(F-g)\ge0$ for every $s$. By~\eqref{eq:barrier} the negative part of $W$ is bounded above by its convolution with $k$, hence vanishes by Gronwall on every finite interval before a hit. It follows that $x(s)\ge x_0 e^{-ys}$ and no finite hit occurs.

\partproof{(2)}
When $B_*=0$ the solution is constant. For $B_*>0$ the sign argument of Step~1 applies to~\eqref{eq:gplimit}. Indeed $K(t')\le K(t)/(t'-t)$ for $t'>t$ by~\eqref{eq:survivalratio}, first at continuity points and then by right continuity. The angle increases with lag with nondecreasing derivative, bounded by $A$ as long as $X$ is positive and decreasing. The sine integral is strictly positive since $K$ has positive mass near zero. This starts the decrease for small $u>0$ by continuity and positivity of the small angles. The argument still applies at a first hit, using positive lags for the angle change if $\rho=0$. Thus the first derivative there is strictly negative. If there is no hit, $X\downarrow0$, since a positive limit $x_*$ would give $\im Y\to\int_0^\infty K(t)\sin(x_*t)\dd t>0$ by the same pairing.

For $0<B_*\le m_{\rm law}$ choose $y>0$ with $B_*M(y)\le y$. Until a first hit the positive-angle estimate gives $X'\ge-B_*(p*X)$ with the constant past. Consequently the derivative of $e^{yu}X$ is positive at zero and cannot first vanish. At such a time $u$ we would have $X(u-v)<e^{yv}X(u)$ for all $v>0$, by earlier strict increase including the negative history. Integration against $p$ would still give a positive derivative. This rules out the hit.

Conversely suppose no hit occurs. Fix $L>0$ and $0<\delta<1$. At late times
\begin{equation}\label{eq:limcut}
 -X'(u)\ge(1-\delta)B_*
       \int_0^L K(t)\int_0^t X(u-\rho-j)\dd j\dd t .
\end{equation}
To justify truncation despite the sine, take $J>L$ large. At late times all angles for lags at most $J$ are uniformly small. A negative contribution paired with a positive one at lag $t\le L$ must come from a lag beyond $J$, and its relative size is at most $1/(J-L)$ by the kernel bound. Pairs with positive lag beyond $L$ have nonnegative net contribution. Taking $J$ large and then the angles small proves~\eqref{eq:limcut}.

Set $\alpha=\liminf_{u\to\infty}(-X'/X)$. By restricting~\eqref{eq:limcut} to a set of lags bounded away from zero with positive mass, we have $-X'(u)\ge c X(u-h)$ at late times for some $c,h>0$. Thus $\alpha>0$ and
\[
 X(u)\ge (ch/2) X(u-h/2)
\]
by integration up to $u+h/2$. This precludes $\alpha=\infty$. For any $\xi>0$ we have $X(u-v)/X(u)\ge e^{(\alpha-\xi)v}$ eventually on $0\le v\le\rho+L$. Divide~\eqref{eq:limcut} by $X(u)$ and take the lower limit. Sending $\xi,\delta$ to zero and $L$ to infinity gives $\alpha\ge B_*M(\alpha)$ by monotone convergence. Hence $B_*\le m_{\rm law}$.

\partproof{(3)}
Compact convergence in Proposition~\ref{prop:gplimit} and the strict derivative at a finite first hit give convergence of the first times. When the limit stays positive there is a positive minimum on each compact interval, which gives divergence of the first times in the extended sense.
\end{proof}

\subsection{Which limits and graph thresholds occur?}\label{sec:attain}
The limiting equation~\eqref{eq:gplimit} uses only the survival function $K$ and the limiting delay $\rho$ besides the initial value and $B_*$. The graph test~\eqref{eq:gdscale} also uses the range of bounded exponential moments. We now determine exactly how much freedom remains in this test for fixed $K$ and $\rho$.

\begin{theorem}\label{thm:attain}
Fix $0\le\rho<\infty$. In the setting of Theorem~\ref{thm:gdscales}\textup{(1)}, a nonnegative law $T$ occurs as a weak limit if and only if its survival function satisfies
\begin{equation}\label{eq:residual}
 \EE T>0,\qquad L(t)=\int_t^\infty K(v)\dd v\le K(t)
                   \quad(t\ge0).
\end{equation}
For each such law every pair $1\le\beta\le\widehat\beta\le b_T$ in~\eqref{eq:beta} occurs. The possible sets of subsequential limits of $b\eps_c^2N^3$ are exactly the nonempty closed subsets of $[m_1,m_{\rm law}]$.

For a fixed law and delay these possibilities can all be realized on the same sequence of acyclic transport graphs of bounded degree with unit losses and with the same columns $h$. Only two incoming coefficients at $o$ need vary. The differences in maximum row sum norm and in total variation of the absorption laws can both be made $O(e^{-\sqrt N})$.
\end{theorem}

We adapt the approximation of a positive law by Erlang mixtures with shapes given by rounding up on a grid and a common rate equal to the inverse mesh (Tijms, as stated in~\cite[Theorem~2]{CLMM}). We need control of the mean from \emph{every} intermediate site, and an independent way to vary exponential moments without changing those means.

\begin{proof}
We prove necessity, construct the networks and then determine the moments.

\partproof{Step 1. Remaining time.}
Uniform integrability gives $\EE T=\lim h_o/N>0$. By $h\le N\one$,
\[
 \EE(T_N-t)_+=N^{-1}(e^{-NtD}h)_o\le K_N(t).
\]
Passing to the limit at continuity points and using right continuity gives~\eqref{eq:residual}, including at atoms. Conversely~\eqref{eq:residual} implies $\eta=\EE T\le1$ and $L(t)\le\eta e^{-t}$, since $L'=-K\le-L$ almost everywhere. Hence $b_T\ge1$ by integrating $L$ against $e^{yt}$ for $y<1$.

\partproof{Step 2. Two experiments with equal conditional means.}
For integers $n$ sufficiently large use independent unit-rate exponential holding times. After the wait at $o$ choose between two experiments with probabilities $1-\delta_n$ and $\delta_n$, where $0<\delta_n\to0$. In the first experiment the number $J_n$ of further stages is supported on $0,\ldots,n^2$ with
\[
 \Pr(J_n\ge j)=K(j/n),\quad 1\le j\le n^2,\qquad
 \bar J_n=\EE J_n=\sum_{j=1}^{n^2}K(j/n)\le n\eta .
\]
This is a single path, entering with probability $K(1/n)$ and continuing from stage $j$ with probability $K((j+1)/n)/K(j/n)$ up to the cutoff. We omit unreachable stages. At any retained stage $j$ the mean remaining time is
\[
 1+\frac{\sum_{k=j+1}^{n^2}K(k/n)}{K(j/n)}
 \le 1+n\frac{L(j/n)}{K(j/n)}\le1+n .
\]
We can couple $J_n$ to $T$ by counting the grid points $j/n<T$ with $1\le j\le n^2$. Thus $J_n/n\to T$ almost surely and $\bar J_n/n\to\eta$ by domination.

In the second experiment use a path of $s_n$ stages, where $v_n=s_n/n\to\infty$ and $s_n=O(n^2)$. We use $s_n=n^2$ for the limit sets and allow other lengths for the crossing times in Section~\ref{sec:rare}. Choose $\ell_n\sim n$ such that
\begin{equation}\label{eq:branchprob}
 \pi_n=1-1/\ell_n,\quad
 \bar I_n=\ell_n(1-\pi_n^{s_n})=n+O(1),\quad \bar I_n\ge \bar J_n,\quad
 \vartheta_n=\bar J_n/\bar I_n .
\end{equation}
One can take $\bar I_n=n$. Indeed $\sum_{j=0}^{s_n-1}(1-1/\ell)^j$ is strictly increasing in $\ell>1$, is below $n$ at $\ell=n$ and exceeds $n$ at $\ell=(1+\sigma)n$ for any fixed $\sigma>0$ and large $n$. With probability $\vartheta_n$ enter this path, continuing after each stage with probability $\pi_n$ up to the cutoff. Otherwise absorb at once. The mean time from its first stage is $\bar I_n$ and the other means are smaller. Thus $h_o=1+\bar J_n$ for every weight, $\vartheta_n\to\eta>0$ and
\[
 \bar I_n\le N=\norm h_\infty\le\max(\bar I_n,n+1),\qquad N=n+O(1).
\]
All other entries of $h$ are fixed. In the transmission direction all sites reach $o$, with only the incoming coefficients $(1-\delta_n)K(1/n),\delta_n \vartheta_n$ varying. At the same $n$ two weights $\delta,\tilde\delta$ give row norm difference at most $2|\delta-\tilde\delta|$ and total variation distance at most $|\delta-\tilde\delta|$ by the mixture representation. We use the larger of $\lceil\rho n\rceil$ and the minimum tree depth, which is $O(\log n)$ since there are $O(n^2)$ transport sites.

\partproof{Step 3. Exponential moments.}
Conditionally on $J_n$ the first duration including the wait at $o$ has mean and variance $1+J_n$. Thus after division by $N$ it converges in law to $T$, and $T_N\Rightarrow T$. Write $q=(1-y/N)^{-1}$ for fixed $y>0$ and large $n$. The conditional transforms given the two experiments are
\begin{equation}\label{eq:branchmgf}
 \EE q^{1+J_n},\qquad
 q\left[1+\vartheta_n(q-1)\sum_{j=0}^{s_n-1}(\pi_n q)^j\right].
\end{equation}
Indeed the conditional probability of using at least $j+1$ further stages in the second experiment is $\vartheta_n \pi_n^j$. For $y<b_T$ the first transform is uniformly bounded on a tail since $J_n\le nT$ in the coupling and $n\log q\to y$. For $y>b_T$ it tends to infinity by weak convergence. For fixed $y>1$ the second transform is $\exp((y-1+o(1))v_n)$, since
\[
 n\log(\pi_n q)\to y-1,\qquad
 (q-1)\sum_{j=0}^{s_n-1}(\pi_n q)^j
 =\frac{q-1}{\pi_n q-1}\big((\pi_n q)^{s_n}-1\big),\qquad
 \frac{q-1}{\pi_nq-1}\to\frac{y}{y-1}.
\]

Write $\kappa_n=v_n^{-1}\log(1/\delta_n)$. Along any subsequence on which $\kappa_n\to\kappa\in[0,\infty]$, the two endpoints in~\eqref{eq:beta} for that subsequence coincide at $\min(b_T,1+\kappa)$, by~\eqref{eq:branchmgf}, monotonicity and~\eqref{eq:gdneumann}. Hence the threshold tends to $m_{1+\kappa}$ in the normalization of~\eqref{eq:gdscale}. For the full sequence,
\[
 \beta=\min(b_T,1+\liminf_n\kappa_n),\qquad
 \widehat\beta=\min(b_T,1+\limsup_n\kappa_n).
\] Indeed any failure of boundedness below the smaller extreme, or of divergence above the larger, persists on a subsequence with a limit of $\kappa_n$.

Take $s_n=n^2$ and $\delta_n=\exp(-\sqrt n-n t_n)$ with $t_n\ge0$. Alternating two limits of $t_n$, allowing divergence to infinity, realizes any prescribed pair. More generally its set of limit points in $[0,\infty]$ can be any nonempty closed set, by visiting successive finite nets in the coordinate $t/(1+t)$ and approximating infinity by finite values. The continuous map $\kappa\mapsto m_{1+\kappa}$ has image $[m_1,m_{\rm law}]$. Using the inverse image of a prescribed closed subset proves the assertion about limit sets. No other set is possible by~\eqref{eq:gdscale}.
\end{proof}

Even without the full limiting law, knowledge of the mean gives a sharp test of whether the graph threshold can depend on exponential moments lost in the limit. Denote the values of~\eqref{eq:gdlimM} for deterministic $T=\eta$ by $M^{\rm det},m_z^{\rm det}$, with the same delay $\rho$.

\begin{corollary}\label{cor:depth}
At fixed $\EE T=\eta\in(0,1]$ and $\rho\ge0$ the possible limits of $b\eps_c^2N^3$ fill the interval
\begin{equation}\label{eq:meanrange}
 \left[
   \max_{0<y<1}\frac{y(1-y)e^{-\rho y}}{\eta},
   \quad m_\infty^{\rm det}
 \right].
\end{equation}
For every law of this mean satisfying~\eqref{eq:residual},
\begin{equation}\label{eq:gapratio}
 1\le\frac{m_{\rm law}}{m_1}
   \le \frac{m_\infty^{\rm det}}{m_1^{\rm det}}.
\end{equation}
Consequently the weak limit and delay determine the limiting graph threshold for \emph{every} such law if and only if
\begin{equation}\label{eq:depth}
 \rho\ge 3-\frac{\eta(e^\eta-1)}{e^\eta-1-\eta}.
\end{equation}
\end{corollary}

\begin{proof}
Since $-1\le L'\le-L$ almost everywhere,
\[
 L_{\rm det}(t)=(\eta-t)_+\le L(t)\le \eta e^{-t}.
\]
Also $M(y)=e^{\rho y}\int_0^\infty e^{yt}L(t)\dd t$. Both bounds on $L$ are attainable. The upper one corresponds to mass $1-\eta$ at zero and mass $\eta$ distributed exponentially with mean one. It gives the lower endpoint of~\eqref{eq:meanrange}. Mixing these two laws preserves~\eqref{eq:residual}. Along the mixture $m_1$ varies continuously up to $m_1^{\rm det}$. Indeed $y/M(y)\to0$ as $y\uparrow1$, uniformly when the proportion of the second law in the mixture is bounded away from zero. At zero weight use $m_1\le m_1^{\rm det}$ and test each $y<1$. Theorem~\ref{thm:attain} now gives the whole interval, using the deterministic law from $m_1^{\rm det}$ to $m_\infty^{\rm det}$.

To prove~\eqref{eq:gapratio}, $L(t)/(\eta-t)$ is nondecreasing for $0\le t<\eta$ because $L(t)\ge K(t)(\eta-t)$. Hence $M(y)/M^{\rm det}(y)$ is nondecreasing where finite. Indeed, on multiplying out the comparison at $y_2>y_1$ and pairing the regions $t>s$ and $t<s$, the integrand for $t>s$ has factors
\[
 (e^{y_2t+y_1s}-e^{y_1t+y_2s})
 (L(t)L_{\rm det}(s)-L(s)L_{\rm det}(t))\ge0 .
\]
If $m_{\rm law}>m_1$, the maximizer lies above one and $m_1=1/M(1)$. For $y\ge1$ we thus have
\[
 \frac{y/M(y)}{m_1}\le \frac{yM^{\rm det}(1)}{M^{\rm det}(y)} .
\]
In this case the deterministic maximizer also lies above one, so $m_1^{\rm det}=1/M^{\rm det}(1)$. This proves~\eqref{eq:gapratio}. The deterministic ratio equals one exactly when $(M^{\rm det})'(1)\ge M^{\rm det}(1)$, which gives~\eqref{eq:depth}. When it exceeds one, Theorem~\ref{thm:attain} realizes distinct limits for $T=\eta$.
\end{proof}

\subsection{Different graph thresholds on the same directed graph}\label{sec:branch}
For $T=1$ and $\rho=0$,~\eqref{eq:depth} fails. We give a finite-size distinction between the two sides of the graph test in this case. The proof uses explicit inequalities throughout a range of sizes.

Use the construction of Theorem~\ref{thm:attain} with the minimum tree depth, $s_n=n^2$ and $\ell_n=n$. Now $J_n=n-1$, so there are $n+n^2$ transport sites. For every integer $n\ge2$,
\[
 \pi_n=1-1/n,\qquad \vartheta_n=\frac{n-1}{n(1-\pi_n^{n^2})}<1
\]
since $n\pi_n^{n^2}<1$. The observer has $h_o=n$, all other means are smaller and $N=n$. The incoming coefficients are $1-\delta_n$ and $\delta_n \vartheta_n$. The entire column $h$ and the frozen fast spectrum are independent of $\delta_n\in(0,1)$ for a given configuration. In~\eqref{eq:gdlimM},
\begin{equation}\label{eq:chain}
 M(y)=\frac{e^y-1-y}{y^2},\qquad m_1=1/(e-2).
\end{equation}
For $\delta_n\to0$ with $\log(1/\delta_n)/n\to\kappa$ the threshold $b\eps_c^2 n^3$ tends to $m_{1+\kappa}$, by Step~3 of Theorem~\ref{thm:attain}.

\begin{theorem}\label{thm:branch}
Let $l=b=1$ and $\eps^2 n^3=8/5$. For every $n\ge1024$ the network with $\delta_n=2^{-4n}$ has a $C^1$ graph and that with $\delta_n=2^{-\lceil n/8\rceil}$ has no continuous graph. Only the latter has a first zero for $Q_i=q(\theta_i)$ as in Theorem~\ref{thm:gpzero}. The same distinction holds for the critical preparation for all sufficiently large $n$ with $R\sin x_0\le1$.
\end{theorem}

\begin{proof}
Here $a_N<0.04$, $1.59<B_N<1.6$ in~\eqref{eq:scaledtest} and $r\le2\log_2 n+3$. For $\delta_n=2^{-4n}$ take $y=2$ and $q=(1-y/n)^{-1}$. Since $\log q\le 2/(n-2)$ and the second experiment uses at most $n^2+1$ stages in total,
\[
 q^r<1.05,\qquad
 \EE e^{2T_N}\le e^{2n/(n-2)}+2^{-4n}e^{2(n^2+1)/(n-2)}<7.5 .
\]
Hence $a_N+B_N M_N(2)<0.04+1.6\cdot1.05\cdot4.5/4<2$.

For $\delta_n=2^{-\lceil n/8\rceil}$, Jensen's inequality gives $M_N(y)\ge M(y)$. On $0<y\le6/5$,
\[
 \frac y{M_N(y)}\le \frac{y}{1/2+y/6+y^2/24}\le\frac{30}{19}<B_N .
\]
Now reset $y=6/5$ and $q=(1-y/n)^{-1}$. Consider just the event of traversing the entire second path. Since $\vartheta_n\ge1/2$ and $\log \pi_n\ge-1/(n-1)$,
\[
 \EE e^{yT_N}\ge\delta_n \vartheta_n \pi_n^{n^2-1}q^{n^2+1}
 \ge\exp\big(6n/5-(n+1)-(n/8+2)\log 2\big)>e^{n/10}.
\]
Thus $M_N(6/5)>n$, excluding the entire remaining range $6/5\le y<n$ by monotonicity. Theorems~\ref{thm:gddelay} and~\ref{thm:gpzero} now give the graph and first-zero assertions. In fact the critical preparation with $R\sin x_0\le1$ works throughout $n\ge1024$. For $l=1$ the exponential inequality in the proof of Theorem~\ref{thm:gpzero}\textup{(1)} at $\eps=1/32$ reduces to $128\le e^6$. By the monotonicity proved there, it also holds for $\eps=\sqrt{8/5}\,n^{-3/2}<1/32$.
\end{proof}

The two networks in Theorem~\ref{thm:branch} track on every fixed slow interval by~\eqref{eq:gdtracking}. Their limiting phase stays positive, since $m_{\rm law}\ge8/(e^2-3)>8/5$. For the larger weight the first zero therefore tends to infinity in $u$ units. The one-row change preserves all rooted limits of the marked coefficients. There is no uniform bound on $\norm{D^{-1}}_\infty=n$ as in Corollary~\ref{cor:small}.

Figure~\ref{fig:branch} illustrates the size of the change. The left panel uses the Poisson probabilities for the two paths, including the cutoff at $n^2$. For $n=1024$ the two survival functions differ by less than $3\cdot10^{-39}$ everywhere. On the right we use~\eqref{eq:branchmgf} and solve for tangency in~\eqref{eq:scaledtest}. At $b=l=1$ the equations are
\[
 \eps_c=(n^3 M_N'(y)-1)^{-1/2},\qquad
 n\eps_c+M_N(y)/M_N'(y)-y=0 .
\]
The last expression is strictly decreasing on the domain of the first. Bisection with 320-bit interval arithmetic at $n=2^j$, $5\le j\le20$, gives $1.70736<\eps_c^2 n^3<1.70738$ and $1.36921<\eps_c^2 n^3<1.36923$ at $n=1024$, in the order of Theorem~\ref{thm:branch}.

\begin{figure}
\centering
\includegraphics[width=\linewidth]{figures/branch.pdf}
\caption{Survival probabilities and graph thresholds for the two weights in Theorem~\ref{thm:branch}.}
\label{fig:branch}
\end{figure}

\section{Time and velocity of the first crossing}\label{sec:times}

We analyze two mechanisms by which a first zero can escape every compact interval of $u$. Near an interior tangency the two dominant real roots of the characteristic equation merge. In the construction of Theorem~\ref{thm:attain} a small part of the transport response can decay more slowly than the limiting phase. We compute the time and velocity when either or both mechanisms are present. The estimates give the first time up to an additive $o(1)$ and the velocity up to a relative $o(1)$.

Throughout this section we use either preparation of Section~\ref{sec:memory}, with $N=R\to\infty$, $x_0=A/N$ and fixed $0<A\le1$. Assume the hypotheses of Proposition~\ref{prop:gplimit}, in particular $r/N\to\rho<\infty$, $T_N\Rightarrow T$ with $\EE T>0$, and $\eps N^{3/2}\to\lambda$. We require $B_*=b\lambda^2>0$. Denote the first zero by $U_N$, taking $U_N=\infty$ in its absence. In either setting below the limiting phase stays positive, so $U_N\to\infty$ by Theorem~\ref{thm:gpzero}. Write
\begin{equation}\label{eq:spec}
 \mathcal D(z)=z+B_* M(-z),\qquad
 \mathcal D_N(z)=z+a_N+B_N M_N(-z).
\end{equation}
These scalar characteristic functions refer to the phase equation. We use a positive rate $\alpha$ with
\begin{equation}\label{eq:root}
 B_*M(\alpha)=\alpha,\qquad B_* M'(\alpha)\le1 .
\end{equation}
In each case $M$ is finite on a neighborhood of $\alpha$. The root is simple for strict inequality and double for equality, since $M''(\alpha)>0$.

The constants depend on the limiting nonlinear trajectory in~\eqref{eq:gplimit}. Let
\begin{equation}\label{eq:gpnum}
 \begin{aligned}
 \mathcal R(u)&=B_*\big[(p*X)(u)-\im Y(u)\big],\\
 E(u)&=\mathcal R(u)-B_* A\int_u^\infty p(v)\dd v ,\\
 \mathcal N(z)&=A+\int_0^\infty e^{-zu} E(u)\dd u .
 \end{aligned}
\end{equation}
The subtraction converts the constant negative-time history to zero history. We prove convergence near $-\alpha$ in Section~\ref{sec:decay}.

\subsection{Two roots near an interior tangency}\label{sec:double}
For the fundamental solution of $x'(u)+a x(u-1)=0$ with $a\downarrow 1/e$ from above, Pituk and Stavroulakis~\cite[Theorems~5--6 and (3.21)]{Pit} obtained a first zero at $\pi/\omega-1/3+o(1)$, where $\omega$ is the positive imaginary part of the leading pair. Here both the kernel and the pair vary with the network. The additive correction will involve the nonlinear trajectory through~\eqref{eq:gpnum}.

Suppose $B_*=m_{\rm law}$ and its maximizing rate $\alpha$ is strictly below $\beta$ in~\eqref{eq:beta}. Thus $m_\beta=m_{\rm law}$ and equality holds in~\eqref{eq:root}. For large $N$ define
\begin{equation}\label{eq:gpspec}
 \Delta_N=\min_{0<y<N\min(1,d)}\mathcal D_N(-y),\qquad
 \zeta_N=\mathop{\rm argmin}_{0<y<N\min(1,d)}\mathcal D_N(-y) .
\end{equation}
Strict convexity and local derivative convergence around $\alpha$ give a unique interior minimizer with $\zeta_N\to\alpha$ and $\Delta_N\to0$. With derivatives evaluated at $-\alpha$, put
\begin{equation}\label{eq:gpamp}
 A_*=\frac{2\mathcal N}{\mathcal D''},\qquad
 C_*=\frac{2\mathcal N'}{\mathcal D''}
        -\frac{2\mathcal N\mathcal D'''}{3(\mathcal D'')^2}.
\end{equation}

\begin{theorem}\label{thm:gptime}
At the interior tangency $A_*>0$ and
\begin{equation}\label{eq:critdecay}
 X(u)=e^{-\alpha u}\big(A_*u+C_*+o(1)\big)\qquad(u\to\infty).
\end{equation}
For either preparation and all sufficiently large indices, $U_N<\infty$ exactly when $\Delta_N>0$. At these indices the roots of $\mathcal D_N$ near $-\alpha$ are $-\sigma_N\pm\iu\omega_N$ with $\omega_N>0$, and
\begin{align}
 \sigma_N&=\zeta_N+O(\Delta_N),\qquad
 \omega_N=\sqrt{2\Delta_N/(B_N M_N''(\zeta_N))}+O(\Delta_N^{3/2}),\nonumber\\
 U_N&=\pi/\omega_N-C_*/A_*+o(1),\qquad
 X_N'(U_N)=-(A_*+o(1))e^{-\sigma_N U_N} .\label{eq:gptime}
\end{align}
\end{theorem}

In particular $\im Y_N(U_N)=(A_*/B_*+o(1))e^{-\sigma_N U_N}$. The finite real part is needed since its error is multiplied by $U_N$ in the exponent. Along a crossing sequence the first slow time $\eps N U_N$ tends to zero if $N\Delta_N\to\infty$ and to infinity if $N\Delta_N\to0$. For $N\Delta_N\to c\in(0,\infty)$ it tends to
\begin{equation}\label{eq:slowscale}
 \pi\sqrt{B_*/b}\sqrt{\frac{B_* M''(\alpha)}{2c}} .
\end{equation}
Throughout this transition~\eqref{eq:gdtracking} holds. The real parts stay negative, so the transition is a crossing of the phase through zero while both characteristic modes decay.

For Figure~\ref{fig:gppassage} take a single chain of $n$ transport sites with unit losses, unit transmission from $j$ to $j+1$ and $o=n$. Thus $\tau_o$ is gamma of shape $n$ and rate one. We use $N=n=64$, $r=7$, $b=l=1$, $A=0.8$ and preparation~\eqref{eq:gdcrit}. The plotted ratios use the critical parameter rounded to floating-point precision. The square marks the smaller real root in the $y$ variable, the circle the double root and the diamond the computed first zero. The exponential weight preserves signs and enlarges the late crossing. We integrated~\eqref{eq:gdmodel} by DOP853 after eliminating $Q$, equating tree coordinates at the same depth and applying the exponential weight to the phase, tree and imaginary coordinates. Decreasing the relative tolerance from $10^{-10}$ to $4\cdot10^{-13}$, with absolute tolerance one hundredth as large, changed the weighted phases by less than $2\cdot10^{-10}$ on a uniform grid of 401 points and the displayed hit time by less than $10^{-8}$.

\begin{figure}
\centering
\includegraphics[width=\linewidth]{figures/graph-passage.pdf}
\caption{Characteristic function and numerical phase histories for the 64-site chain at three ratios $\eps/\eps_c$.}
\label{fig:gppassage}
\end{figure}

\subsection{A small component with slower decay}\label{sec:rare}
A small part of the kernel may be lost in the weak limit even though it determines the first crossing. We now allow either a simple or a double root in~\eqref{eq:root}. In the double case the oscillation due to splitting of the two roots can compete with the contribution from this small part. We need its decay law only on an interval of lags long enough to include the crossing.

Let
\begin{equation}\label{eq:mix}
 K_N=(1-\delta_N)K_N^0+\delta_N K_N^1,\qquad
 0<\delta_N\to0 ,
\end{equation}
where the two terms are survival functions before weighting. Assume that for some $\Lambda>\alpha$ the integrals $\int_0^\infty e^{\Lambda t} K_N^0(t)\dd t$ are uniformly bounded. Suppose $\xi_N\to\xi\in(0,\alpha)$ and, for some $L>1/(\alpha-\xi)$ and $a>0$,
\begin{equation}\label{eq:rare}
 \begin{aligned}
 H_N&=L\log(1/\delta_N),\qquad
 \sup_{N,\,0\le t\le H_N} e^{\xi_N t}K_N^1(t)<\infty,\\
 e^{\xi_N t_N}K_N^1(t_N)&\longrightarrow a
 \quad\text{whenever }t_N\to\infty,\quad 0\le t_N\le H_N .
 \end{aligned}
\end{equation}
Here the superscripts distinguish two parts of a transport law, independently of the choice of initial $Q$.

Let $p_N^0$ be obtained as in~\eqref{eq:gpm} using $K_N^0$ alone, including the tree filter. Denote its exponential transform by $M_N^0(y)=\int_0^\infty e^{yv}p_N^0(v)\dd v$ on its own domain of convergence. Define
\begin{equation}\label{eq:raredisp}
 \mathcal D_N^0(z)=z+a_N+B_N(1-\delta_N)M_N^0(-z).
\end{equation}
Since the first law has the same weak limit as $T_N$ and the additional exponential bound, $\mathcal D_N^0$ converges with derivatives to $\mathcal D$ near $-\alpha$. In particular we can follow the root or roots near $-\alpha$ counting multiplicities. The second law need not have a uniform exponential moment at $\alpha$.

Put
\begin{equation}\label{eq:amplitude}
 J_\xi=\int_0^\infty e^{\xi v}
       \sin\left(\int_v^\infty X(t-\rho)\dd t\right)\dd v,\qquad
 P_\xi=\frac{aB_*J_\xi}{\mathcal D(-\xi)}.
\end{equation}
Here $\mathcal D(-\xi)>0$ by~\eqref{eq:root}. The sign of $J_\xi$ determines whether the second part of the response opposes the leading positive mode. Monotonicity of the limiting phase will give a strict sign even for a large accumulated angle.

The first time will be determined by the balance between a solution of a second-order scalar equation and a growing exponential. To specify its coefficients we distinguish two possibilities in~\eqref{eq:root}.
\begin{itemize}
\item If $B_*M'(\alpha)<1$, write $-\sigma_N$ for the simple root of $\mathcal D_N^0$ near $-\alpha$, real by conjugation. Put
\[
 q_N=0,\qquad A_*=0,\qquad C_*=\frac{\mathcal N(-\alpha)}{\mathcal D'(-\alpha)} .
\]
\item If $B_*M'(\alpha)=1$, use~\eqref{eq:gpamp} and write the two roots of $\mathcal D_N^0$ near $-\alpha$ as $-\sigma_N\pm\sqrt{-q_N}$. Thus $\sigma_N,q_N$ are real and $q_N$ can have either sign or vanish.
\end{itemize}
In both cases $\sigma_N\to\alpha$ and $q_N\to0$. Define $F_N$ and a time $\widehat U_N$ by
\begin{align}
 F_N''+q_N F_N&=0,\qquad F_N(0)=C_*,\quad F_N'(0)=A_* ,\label{eq:finitepair}\\
 F_N(\widehat U_N)&=\delta_N P_\xi e^{(\sigma_N-\xi_N)\widehat U_N}.
 \label{eq:balance}
\end{align}
Take the first solution of~\eqref{eq:balance} after a sufficiently large fixed time. This prescription uses only the limiting trajectory, the mixture data and the roots for the first part of the kernel.

\begin{theorem}\label{thm:raretime}
Assume~\eqref{eq:root} and~\eqref{eq:mix}--\eqref{eq:rare}. Then $0<J_\xi<\infty$ and
\[
 X(u)=e^{-\alpha u}(A_*u+C_*+o(1))\qquad (u\to\infty)
\]
with $C_*>0$ at a simple root and $A_*>0$ at a double root. For each sufficiently large fixed starting time, $\widehat U_N$ exists for all large $N$. Any two such choices agree on a tail. For both preparations $U_N<\infty$ eventually and
\begin{equation}\label{eq:rareformula}
 \begin{aligned}
 U_N&=\widehat U_N+o(1),\\
 X_N'(U_N)&=-(1+o(1))e^{-\sigma_N U_N}
        \big(A_*+(\alpha-\xi)F_N(\widehat U_N)\big).
 \end{aligned}
\end{equation}
\end{theorem}

An accurate crossing time in~\eqref{eq:rareformula} can coexist with a substantial relative error in the speed at finite $N$. At $\widehat U_N$ the derivative of the right side of~\eqref{eq:balance} minus that of the left is $(\sigma_N-\xi_N)F_N(\widehat U_N)-F_N'(\widehat U_N)$. At a double limiting root, Step~4 of the proof gives $F_N'(\widehat U_N)\to-A_*$ if $F_N(\widehat U_N)$ stays bounded near the first oscillatory zero. Along sequences with $F_N(\widehat U_N)\to\infty$, we have $F_N'(\widehat U_N)=o(F_N(\widehat U_N))$. For example, when $q_N=0$ we have $F_N'=A_*$. Replacing $-F_N'$ by $A_*$ in this case changes the difference by $2A_*$, negligible only in relative terms.

At a simple root $F_N=C_*$, so
\begin{equation}\label{eq:simpletime}
 U_N=\frac{\log(1/\delta_N)+\log(C_*/P_\xi)}{\sigma_N-\xi_N}+o(1).
\end{equation}
At a double root there is no restriction on the relative sizes of the splitting and the small weight. Two consequences of~\eqref{eq:balance} illustrate the change in time. Put $h=\log(1/\delta_N)$. If $|q_N|h^2\to0$, then
\begin{equation}\label{eq:loglog}
 U_N=\frac{h+\log h+\log\big(A_*/((\alpha-\xi)P_\xi)\big)}
               {\sigma_N-\xi_N}+o(1).
\end{equation}
Indeed $F_N(u)\sim A_* u$ for $u\asymp h$, by~\eqref{eq:finitepair}. The first solution after a large fixed time lies between $h/(2(\alpha-\xi))$ and $2h/(\alpha-\xi)$, since $F_N$ stays positive there and the ratio of the two sides of~\eqref{eq:balance} decreases up to the first zero of $F_N$, as proved below. Taking logarithms first gives $\widehat U_N\sim h/(\alpha-\xi)$ and then~\eqref{eq:loglog}.

If $q_N>0$, let $t_N=\pi/\sqrt{q_N}-C_*/A_*$. Suppose $\delta_N e^{(\sigma_N-\xi_N)t_N}\to d_0<\infty$. Then
\begin{equation}\label{eq:transition}
 U_N=t_N-v+o(1),\qquad
 v e^{(\alpha-\xi)v}=d_0P_\xi/A_*,\qquad v\ge0 .
\end{equation}
Indeed $F_N(t_N-w)\to A_* w$ on bounded sets of shifts $w$. The other side tends to $d_0 P_\xi e^{-(\alpha-\xi)w}$. The unique intersection gives~\eqref{eq:transition} by comparison at shifts on either side, since $F_N$ is a sinusoid with its first zero after the fixed starting time at $t_N+o(1)$.

We can now prescribe the first crossing time even when the limiting phase is at its tangency threshold. We hold fixed the limiting absorption law, delay and both thresholds. The lengths and probabilities of the second path may depend on the prescribed times.

\begin{corollary}\label{cor:clock}
Let $T$ satisfy~\eqref{eq:residual}, fix $\rho\ge0$, and suppose
\begin{equation}\label{eq:rareband}
 \kappa\ge0,\qquad m_{1+\kappa}<B_*=b\lambda^2\le m_{\rm law}.
\end{equation}
At equality on the right assume that the maximizing rate $\alpha$ is strictly below $b_T$. In the construction of Theorem~\ref{thm:attain} take $\eps=\lambda N^{-3/2}$ for $B_*<m_{\rm law}$. At equality use the critical $\eps$ of the first conditional experiment alone, specified in the proof, with $\eps N^{3/2}\to\lambda$.
For every sequence $u_n\to\infty$ with $u_n=O(n)$, requiring $u_n=o(n)$ when $\kappa=0$, we can achieve
\begin{equation}\label{eq:hiddenclock}
 b\eps_c^2N^3\to m_{1+\kappa},\qquad U_N=u_n+o(1)
\end{equation}
for both preparations with the same fixed $A$. Thus any limit in $[0,\infty]$ is possible for the slow first time $\eps N U_N$, with tracking on every fixed slow interval.
\end{corollary}

\begin{proof}
We first check the two conditional laws, then choose the time-scale ratio and the mixture weight.

\partproof{Step 1. The interval of slower decay.}
Suppose $\delta_n\to0$ with $\log(1/\delta_n)/v_n\to\kappa$ in~\eqref{eq:branchprob}. The rate $\alpha$ in~\eqref{eq:root} satisfies $1+\kappa<\alpha<b_T$, by~\eqref{eq:rareband} and strict increase of $y/M(y)$ up to its maximizer. Use $\delta_N=\delta_n$ and the two conditional laws including the wait at $o$ in~\eqref{eq:mix}. The first transform in~\eqref{eq:branchmgf} is bounded at any fixed $\Lambda\in(\alpha,b_T)$ on a tail.

In the second experiment, ignore the truncation at $s_n$ stages for a moment. Conditional on entering the path, its duration is exponential of rate $1/\ell_n$ by thinning a unit Poisson process. Including the first stage and the chance of immediate absorption gives survival at time $Nt$ equal to
\[
 (1-\vartheta_n)e^{-Nt}+\vartheta_n\,\frac{\ell_n e^{-\xi_N t}-e^{-Nt}}{\ell_n-1},
 \qquad \xi_N=N/\ell_n\to1 .
\]
Choose $L>1/(\alpha-1)$ with $L\kappa<1$. For $0\le t\le L\log(1/\delta_n)$ the truncation error is bounded by the probability of at least $s_n$ jumps of a unit-rate Poisson process in time $Nt\le (L\kappa+o(1))s_n$. The exponential Markov bound is $e^{-c s_n}$ for some $c>0$, also negligible after multiplication by $e^{\xi_N t}$. This proves~\eqref{eq:rare} with $\xi=1$ and $a=\eta=\EE T$. In particular we can use $\delta_n=\exp(-\sqrt{v_n}-\kappa v_n)$ to conclude $P_1>0$ and $A_*u+C_*>0$ for large $u$ by Theorem~\ref{thm:raretime}. These constants depend only on the limiting problem.

\partproof{Step 2. The rate at zero mixture weight.}
For $\kappa>0$ take $s_n=\lceil n(\alpha-1)u_n/\kappa\rceil$. For $\kappa=0$ take $s_n=n^2$. Fix $\bar I_n=n$ as in Step~2 of Theorem~\ref{thm:attain}. Then $N,\xi_N$ and the transform $M_N^0$ of the first experiment are independent of $\delta_n$. We retain this normalization $N$ and the same tree filter even at zero weight. Write
\[
 D_N^*(y)=a_N+B_N M_N^0(y)-y .
\]
For $B_*<m_{\rm law}$ and $\eps=\lambda N^{-3/2}$ this function has a simple zero $\bar\alpha_N\to\alpha$ by~\eqref{eq:root}.

At equality choose $\eps$ so that $D_N^*$ has a double zero $\bar\alpha_N\to\alpha$. Indeed writing $\eps=\lambda_N N^{-3/2}$, the equations at $y=\bar\alpha_N$ are
\[
 \lambda_N=\big(b(M_N^0)'(y)-N^{-3}\big)^{-1/2},\qquad
 \frac{l\lambda_N}{\sqrt N}+\frac{M_N^0(y)}{(M_N^0)'(y)}-y=0 .
\]
Near $\alpha$ the left side of the second equation after substitution is strictly decreasing by strict convexity. It converges uniformly to $M/M'-y$, which crosses zero at $\alpha$ with negative derivative. Thus the stated choice exists and $\lambda_N\to(bM'(\alpha))^{-1/2}=\lambda$.

\partproof{Step 3. Choice of the weight.}
For all large $n$ set
\[
 \delta_n=\frac{A_*u_n+C_*}{P_1}\,
              e^{-(\bar\alpha_N-\xi_N)u_n}.
\]
This tends to zero and $\log(1/\delta_n)/v_n\to\kappa$. Step~3 of Theorem~\ref{thm:attain} therefore gives the graph threshold in~\eqref{eq:hiddenclock}. The roots of $\mathcal D_N^0$ near $-\alpha$ differ from $-\bar\alpha_N$ by $O(\sqrt{\delta_n})$. Indeed $\mathcal D_N^0(-y)-D_N^*(y)=O(\delta_n)$ on a fixed disk, and $D_N^*(y)$ divided by $(y-\bar\alpha_N)$ to the multiplicity of its zero is bounded away from zero there by local analytic convergence. Thus
\[
 (\sigma_N-\bar\alpha_N)u_n\to0,\qquad |q_N|u_n^2\to0 .
\]
At $u_n$ the ratio of the two sides of~\eqref{eq:balance} tends to one by~\eqref{eq:finitepair}. At $u_n+w$ with $w$ fixed it tends to $e^{-(\alpha-1)w}$. The function $F_N$ stays positive from a sufficiently large fixed time up to $u_n+w$, by $|q_N|u_n^2\to0$ and~\eqref{eq:finitepair}. On this interval the ratio is strictly decreasing by Step~3 of the proof of Theorem~\ref{thm:raretime}. Taking fixed shifts of either sign gives $\widehat U_N=u_n+o(1)$. Theorem~\ref{thm:raretime} proves the assertion for $U_N$.

The slow time is asymptotic to $\lambda u_n/\sqrt n$. Taking $u_n=n^{1/4},c\sqrt n,n^{3/4}$ with $c>0$ realizes all stated limits. Tracking follows from~\eqref{eq:gdtracking}.
\end{proof}

In particular, for fixed $s_n=n^2$ as in Theorem~\ref{thm:branch}, if $\delta_n\to0$, $\log(1/\delta_n)/n\to\kappa$ and both inequalities on $B_*$ in~\eqref{eq:rareband} are strict, then $U_N\sim\log(1/\delta_n)/(\alpha-1)$ by~\eqref{eq:simpletime}. For positive $\kappa$ the slow time diverges in this fixed construction.

\subsection{Uniform decay up to the first zero}\label{sec:decay}
The two time laws require estimates at times tending to infinity with the index. Compact convergence controls the beginning of a trajectory. We use positivity to control the rest up to its first hit, without assuming any decay after the hit.

\begin{lemma}\label{lem:prehit}
In either Theorem~\ref{thm:gptime} or Theorem~\ref{thm:raretime}, for every fixed $0<\gamma<\alpha$ and all sufficiently large $N$,
\begin{equation}\label{eq:gptail}
 0\le X_N(u)\le C_\gamma e^{-\gamma u}
               \qquad (0\le u\le U_N).
\end{equation}
The same bound holds for $X$ on $[0,\infty)$.
\end{lemma}

\begin{proof}
Fix $L>0$, $H>\rho$ and $0<\tau<1$. For all large $N$, at sufficiently late times in the interval before the first hit,
\begin{equation}\label{eq:gpiterate}
 -X_N'(u)\ge(1-\tau)B_N
  \int_0^L K_N(t)\int_0^t\int_0^H
     X_N(u-j-v)\mu_N(\dd v)\dd j\dd t .
\end{equation}
Here the time beyond which this holds is independent of $N$. Indeed take $J>L$ large as in~\eqref{eq:limcut}. Up to lag $J$ the angles tend uniformly to zero as the lower time bound and $N$ increase. To see this, $X$ decreases to zero, so~\eqref{eq:gplimit} and monotonicity of $X_N$ give uniform smallness at late times up to $U_N$. Lags $v\le H$ in the tree filter then sample small values after $J+H$ further units, and the mass at $v>H$ is arbitrarily small by concentration. Each negative sine contribution paired with a lag in $[0,L]$ therefore costs at most a factor $C/(J-L)$ by~\eqref{eq:survivalratio} and~\eqref{eq:dtrans}. All other pairs have nonnegative total by the proof of Theorem~\ref{thm:gpzero}. On $[0,L]$ use the small-angle lower estimate for the sine and $d_N(u-t)\to1$ uniformly for $u\ge L+1$. The ratios $g_N(X)/X$ and $c_N(X)$ tend uniformly to one for $0\le X\le A$. Dropping the nonnegative contributions from $v>H$ proves~\eqref{eq:gpiterate}.

Starting at zero, iteration of $\eta\mapsto B_*M(\eta)$ increases to $\alpha$ by~\eqref{eq:root} and strict convexity. Take finitely many iterations to exceed $\gamma$. For large $L$, small $\tau$ and then all large $N$, the same number of iterations exceeds $\gamma$ for the map given by the right side of~\eqref{eq:gpiterate} with $e^{\eta(j+v)}$ in place of $X_N(u-j-v)$. This follows by convergence on the bounded lag intervals and then monotone convergence in $L$ for the limiting map. If $-X_N'/X_N\ge\eta$ holds after some time up to the hit, then
\[
 X_N(u-j-v)/X_N(u)\ge e^{\eta(j+v)}
\]
after $L+H$ further units before the hit. Thus~\eqref{eq:gpiterate} gives the next lower bound. Starting with monotonicity gives~\eqref{eq:gptail} after adjusting the prefactor on a fixed initial interval. Passing to the limit gives the bound for $X$.
\end{proof}

For Theorem~\ref{thm:gptime} take $\delta_N=0$, $K_N^0=K_N$, $\mathcal D_N^0=\mathcal D_N$ and omit all terms from $K_N^1$. We may use any $\Lambda\in(\alpha,\beta)$ there. In both cases let $Y_N^j$ be the integral for $Y_N$ in~\eqref{eq:gpexact} with $K_N^j$ and the \emph{actual} phase history. Put $B_N^0=B_N(1-\delta_N)$. Up to $U_N$ define
\begin{equation}\label{eq:gpres}
 \begin{aligned}
 \mathcal R_N(u)&=a_N(X_N-h_N(X_N))
       +B_N^0\big[(p_N^0*X_N)(u)-c_N(X_N)\im Y_N^0(u)\big],\\
 E_N(u)&=\mathcal R_N(u)-B_N^0 A\int_u^\infty p_N^0(v)\dd v .
 \end{aligned}
\end{equation}
We extend $E_N$ by zero after a finite $U_N$. The constant past is included in $\mathcal R_N$. Thus up to $U_N$,
\begin{equation}\label{eq:gpvol}
 X_N'=-a_N X_N-B_N^0\int_0^u p_N^0(v)X_N(u-v)\dd v
       + E_N-\delta_N B_N c_N(X_N)\im Y_N^1 .
\end{equation}
We shall invert the part involving $a_N$ and $p_N^0$. The last input in~\eqref{eq:gpvol} may decay more slowly than the phase of the limiting equation.

\begin{lemma}\label{lem:residue}
There are $\kappa>\alpha$ and a constant $C_0$ such that $\abs{E_N(u)}+\abs{E(u)}\le C_0 e^{-\kappa u}$ for $u\ge0$ on a tail of the sequence. The functions
\[
 \mathcal N_N(z)=A+\int_0^\infty e^{-zu}E_N(u)\dd u
\]
and their derivatives converge to $\mathcal N$ and its corresponding derivatives on compact subsets of $\re z>-\kappa$. Moreover $\mathcal N(-\alpha)>0$.
\end{lemma}

\begin{proof}
Choose $\alpha/3<\gamma<\alpha$ and $\alpha<\kappa<\min(3\gamma,\Lambda)$. The bound in~\eqref{eq:gptail} extends to negative times as an upper bound. By the gamma moment estimates,
\[
 (\mu_N*X_N)(s)\le C_0 e^{-\gamma s},\qquad
 \int_0^t(\mu_N*X_N)(u-j)\dd j
      \le C_0 e^{-\gamma u}t e^{\gamma t}
\]
for $s,u\le U_N$. In particular
\[
 (p_N^0*X_N)(u)=\int_0^\infty K_N^0(t)
                       \int_0^t(\mu_N*X_N)(u-j)\dd j\dd t .
\]
The part $t>u$ is $O(e^{-\kappa u})$ since the inner integral is bounded by $At$ and $K_N^0$ has a common exponential integral at $\Lambda$. The cost of the factor $d_N(u-t)-1$ on $t\le u$ in~\eqref{eq:gpexact} is also $O(e^{-\kappa u})$ by its bound $2e^{-N(u-t)}$.

Put $q=\kappa/\gamma\in(1,3)$. The errors in $g_N(X),h_N(X)$ are bounded by $C_0|X|^q$ on $[0,A]$, and $\abs{\sin v-v}\le C_0|v|^q$ for all real $v$. In the inner integral we therefore bound the error from $g_N$ by $C_0 e^{-\kappa u}t e^{\kappa t}$ and the sine error by $C_0 e^{-\kappa u}t^q e^{\kappa t}$. Both are integrable against $K_N^0$ with the required bound. The factor $1-c_N(X_N)$ costs $O(e^{-2\gamma u})$ times an angular integral of order $e^{-\gamma u}$. Finally $\int_u^\infty p_N^0=O(e^{-\kappa u})$ by the moment bound. These estimates prove the assertion for $E_N$.

By compact convergence and $U_N\to\infty$ we have $E_N(u)\to E(u)$ at fixed $u$. The estimates pass to $E$, and the transform convergence follows by domination. Since $\mathcal R\ge0$ by the positive-angle upper estimate in Theorem~\ref{thm:gpzero},
\begin{equation}\label{eq:gpnumpos}
 \mathcal N(-\alpha)\ge A\left(1-\frac{B_*(M(\alpha)-M(0))}{\alpha}\right)
     =A B_* M(0)/\alpha>0 .
     \qedhere
\end{equation}
\end{proof}

\subsection{Separating the dominant roots}\label{sec:invert}
Let $G_N$ be the fundamental solution of the scalar Volterra equation in~\eqref{eq:gpvol} with initial value one and both inputs removed. Set
\begin{equation}\label{eq:pure}
 P_N(u)=A G_N(u)+(G_N*E_N)(u).
\end{equation}
Here and below convolutions of functions specified on the positive half-line use zero extension unless a past is given. In Theorem~\ref{thm:gptime}, $P_N=X_N$ through the first hit. In Theorem~\ref{thm:raretime} the remaining convolution will be evaluated separately.

\begin{lemma}\label{lem:invert}
For some $c>0$ the only roots of $\mathcal D_N^0$ in $\re z\ge-\alpha-2c$ for large $N$ are the roots near $-\alpha$, counted with its multiplicity in $\mathcal D$. Let $\mathcal C$ be a sufficiently small positively oriented circle about $-\alpha$ lying in $\re z>-\alpha-c$. Then
\begin{equation}\label{eq:contour}
 P_N(u)=\frac1{2\pi\iu}\int_{\mathcal C}
       e^{zu}\frac{\mathcal N_N(z)}{\mathcal D_N^0(z)}\dd z
         +O(e^{-(\alpha+c)u}),\qquad u\ge0 .
\end{equation}
The derivative of the contour integral approximates $P_N'$ with the same error through $U_N$, using the left derivative there. The formula holds also for $G_N$ and $G_N'$ on the whole positive half-line with numerator one. In the limit the analogous formula with $\mathcal N,\mathcal D$ holds for $X$.
\end{lemma}

\begin{proof}
We locate the roots, invert the fundamental solution and estimate the error from the input.

\partproof{Step 1. The limiting root.}
The only zero of $\mathcal D$ in $\re z\ge-\alpha$ is $-\alpha$. For a nonreal zero the imaginary part would give
\[
 1<B_*\int_0^\infty v p(v)e^{\alpha v}\dd v
   =B_*M'(\alpha)\le1
\]
by $\abs{\sin(tv)}<\abs{tv}$ for $tv\ne0$ and positive mass at positive lags. The real assertion follows from~\eqref{eq:root} and strict convexity. Choose $c>0$ with $\alpha+2c<\kappa$. On $\re z\ge-\alpha-2c$ all zeros have uniformly bounded modulus, since $a_N+B_N^0 M_N^0(-z)$ is uniformly bounded there by the kernel moments. Taking $c$ smaller if needed, convergence on compact sets and the argument principle give exactly the indicated roots in this half-plane.

\partproof{Step 2. Inversion.}
Direct integration of the equation for $G_N$, initially for large $\re z$, gives its Laplace transform $1/\mathcal D_N^0(z)$. A common exponential growth bound follows from Gronwall and the bounded masses of $p_N^0$. Subtract $1/(z+d_0)$ with $d_0>\alpha+2c$. On the strip from a fixed inversion line to $\re z=-\alpha-c$ the difference is $O(\abs{\im z}^{-2})$ at large imaginary part, uniformly by the same moment bound. On the final line it is uniformly bounded also at small imaginary part by Step~1 and compact convergence. Fourier inversion after the subtraction and the residue theorem give~\eqref{eq:contour} for $G_N$ with numerator one. The subtracted exponential decays faster than the stated error.

\partproof{Step 3. The forcing and differentiation.}
Substitute the formula for $G_N$ into~\eqref{eq:pure}. The exponentially small error keeps its order under convolution with $E_N$ by Lemma~\ref{lem:residue}. In the circle integral extend the input transform from $[0,u]$ to $[0,\infty)$. The cost is $O(e^{-\kappa u})$ since $\re z>-\kappa$ there and the denominators on the circle are bounded away from zero. This gives~\eqref{eq:contour}.

The contour term solves the homogeneous equation with convolution over the entire past. Indeed applying the equation's left side under the integral multiplies by $\mathcal D_N^0$ and leaves an analytic integrand. Its extension to $u<0$ is bounded by $C_0 e^{-(\alpha+c)u}$ by the circle representation. The cost of deleting that past at $u\ge0$ is at most
\[
 C_0 B_N^0 e^{-(\alpha+c)u}
       \int_u^\infty e^{(\alpha+c)v}p_N^0(v)\dd v .
\]
This is of the stated order. Subtracting the Volterra equations gives the derivative estimates by~\eqref{eq:contour}, the exponential moment bound and Lemma~\ref{lem:residue}. For $X$ the identical inversion uses~\eqref{eq:gpnum} and the limiting kernel.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gptime}]
The double-pole residue in Lemma~\ref{lem:invert} is $e^{-\alpha u}(A_*u+C_*)$ with the constants of~\eqref{eq:gpamp}. By~\eqref{eq:gpnumpos}, $A_*>0$. The zero criterion follows from Theorem~\ref{thm:gpzero} and~\eqref{eq:scaledtest}. It remains to analyze $\Delta_N>0$.

At the real minimum we have
\[
 \mathcal D_N(-\zeta_N+v)=\Delta_N+\tfrac12 B_N M_N''(\zeta_N)v^2+O(v^3).
\]
The quadratic coefficient is bounded away from zero. The analytic factor of $v^2$ after subtracting $\Delta_N$ has a square root positive at zero in a fixed neighborhood, with uniform analytic bounds. Multiplying $v$ by this square root gives a locally invertible coordinate with a uniformly bounded inverse series on a smaller disk. Evaluating that series at $\pm\iu\sqrt{\Delta_N}$ gives the root estimates in~\eqref{eq:gptime}, since the quadratic correction is real.

The two residues in~\eqref{eq:contour} now give, up to the first zero,
\begin{equation}\label{eq:gppair}
 X_N(u)=e^{-\sigma_N u}
    \left(A_N^*\,\frac{\sin(\omega_N u)}{\omega_N}
             +C_N^*\cos(\omega_N u)\right)
            +O(e^{-(\alpha+c)u}).
\end{equation}
The coefficients $C_N^*,A_N^*$ are the values at zero of the contour term and of its image under $\partial_u+\sigma_N$, respectively. Convergence on the fixed circle gives $C_N^*\to C_*$ and $A_N^*\to A_*$.

For a large fixed $K_0$, the sine term in parentheses is bounded below by a positive constant times $K_0$ on $K_0\le u\le\pi/\omega_N-K_0$. It dominates the cosine term and the error after division by the exponential there. On $[0,K_0]$ we have compact convergence to a positive limit. At $\pi/\omega_N+K_0$ the sign would be negative if positivity persisted. Thus $U_N=\pi/\omega_N+O(1)$. On this bounded shift the parentheses are
\[
 -A_*(u-\pi/\omega_N)-C_*+o(1)
\]
uniformly, with derivative tending to $-A_*$. Lemma~\ref{lem:invert} gives the differentiated estimate, whose error after division by $e^{-\sigma_N U_N}$ tends to zero. Evaluating at the first zero proves~\eqref{eq:gptime}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:raretime}]
Lemma~\ref{lem:invert} gives the stated expansion of $X$ by the limiting residue. At a simple root $C_*>0$ by~\eqref{eq:gpnumpos} and $\mathcal D'(-\alpha)=1-B_*M'(\alpha)>0$. At a double root use~\eqref{eq:gpamp} and~\eqref{eq:gpnumpos}. In particular $J_\xi$ is absolutely convergent since $\xi<\alpha$. Put $\Theta(v)=\int_v^\infty X(t-\rho)\dd t$. The phase $X$ is positive and nonincreasing, including its constant past. Thus $\Theta$ decreases strictly to zero. In the variable $\theta=\Theta(v)$,
\[
 J_\xi=\int_0^{\Theta(0)}
       \frac{e^{\xi v(\theta)}}{X(v(\theta)-\rho)}
             \sin\theta\dd\theta ,
 \qquad v(\theta)=\Theta^{-1}(\theta).
\]
The weight is positive and strictly decreasing in $\theta$ since $\xi>0$. Pair each negative half-period, including any final partial one, with its predecessor. The integral is strictly positive.

We compute the response to the second kernel, compare it to the leading modes of the first kernel and locate the first zero.

\partproof{Step 1. The slowly decaying input.}
Choose $\xi<\gamma<\alpha$. For $0\le t\le U_N$,~\eqref{eq:gptail} and the gamma moments give $0\le W_N(t)\le C_0 e^{-\gamma t}$. Changing variables from lag to initial time in~\eqref{eq:gpexact}, we obtain
\begin{equation}\label{eq:slowsignal}
 e^{\xi_N u}\im Y_N^1(u)=\int_0^u e^{\xi_N v}
  \big[e^{\xi_N(u-v)}K_N^1(u-v)\big]d_N(v)
  \sin\left(\int_v^u W_N(t)\dd t\right)\dd v .
\end{equation}
For $0\le u\le\min(U_N,H_N)$ the integrand is bounded by $C_0 e^{-(\gamma-\xi)v/2}$ for large $N$. Along any $u=u_N\to\infty$ in that range the bracket tends to $a$ for fixed $v$, $d_N(v)\to1$ for $v>0$, and the angle tends to $\int_v^\infty X(t-\rho)\dd t$ by compact convergence and the tail bound. Dominated convergence gives, with $f_N=B_N c_N(X_N)\im Y_N^1$,
\begin{equation}\label{eq:slowinput}
 e^{\xi_N u} f_N(u)\longrightarrow aB_*J_\xi
\end{equation}
along every such sequence. The weighted inputs are uniformly bounded throughout the indicated intervals.

\partproof{Step 2. The response and the leading modes.}
Let $G$ be the limiting fundamental solution. Lemma~\ref{lem:invert} on a circle of radius smaller than $\alpha-\gamma$ gives a uniform $O(e^{-\gamma u})$ bound on $G_N,G_N'$. The convergence $G_N\to G$ and $G_N'\to G'$ on compact intervals follows by the Volterra equations, $L^1$ convergence of $p_N^0$ and Gronwall. Therefore~\eqref{eq:slowinput} gives
\begin{equation}\label{eq:slowresponse}
 e^{\xi_N u}(G_N*f_N)(u)\longrightarrow
          aB_*J_\xi\int_0^\infty e^{\xi v}G(v)\dd v
          =P_\xi
\end{equation}
along the same sequences. Indeed the integrand at lag $v$ is dominated by $C_0e^{-(\gamma-\xi)v/2}$. The transform identity holds at $-\xi$ by exponential decay. For the derivative of the convolution the corresponding limit is $-\xi P_\xi$, since $G_N(0)=1$ and
\[
 1+\int_0^\infty e^{\xi v}G'(v)\dd v
     =-\xi\int_0^\infty e^{\xi v}G(v)\dd v .
\]

Write $s_q,c_q$ for the solutions of $f''+qf=0$ with initial pairs $(f(0),f'(0))=(0,1),(1,0)$, respectively. Thus $s_q'=c_q$ and $c_q'=-q s_q$. At $q>0$ they are $\sin(\sqrt q\,u)/\sqrt q$ and $\cos(\sqrt q\,u)$. At $q<0$ use $\sinh$ and $\cosh$ with $\sqrt{-q}$ in place of $\sqrt q$, and at $q=0$ use $u$ and one. The contour term for $P_N$ in Lemma~\ref{lem:invert} is
\[
 e^{-\sigma_N u}\widetilde F_N(u),\qquad
 \widetilde F_N=A_N^* s_{q_N}+C_N^* c_{q_N}.
\]
Indeed these are the two modes at the indicated roots, with the affine factor at a repeated root. In the simple case $A_N^*=0$. Evaluating the weighted contour term and its derivative at zero gives $C_N^*\to C_*$ and $A_N^*\to A_*$ by convergence on the fixed circle.

Define $R_N(u)=\delta_N P_\xi e^{(\sigma_N-\xi_N)u}$. Since $X_N=P_N-\delta_N G_N*f_N$ up to $U_N$, at every sequence of times tending to infinity through $\min(U_N,H_N)$ we have
\begin{equation}\label{eq:weightedbalance}
 \begin{aligned}
 e^{\sigma_N u}X_N(u)&=\widetilde F_N(u)-(1+o(1))R_N(u)+o(1),\\
 \big(e^{\sigma_N u}X_N(u)\big)'&=\widetilde F_N'(u)
                         -(\alpha-\xi+o(1))R_N(u)+o(1).
 \end{aligned}
\end{equation}
The additive errors tend to zero by the exponential remainder in~\eqref{eq:contour}. No rate is assumed for the convergence of the two contour coefficients.

\partproof{Step 3. The first solution of~\eqref{eq:balance}.}
At a large fixed $K_0$ we have $F_N(K_0)\to A_*K_0+C_*>0$ and $F_N'(K_0)/F_N(K_0)<(\alpha-\xi)/3$ for large $N$. While $F_N$ stays positive, its logarithmic derivative $r$ satisfies $r'=-q_N-r^2$. As $q_N\to0$, the derivative is strictly negative at $r=(\alpha-\xi)/3$, so $r$ stays below this level. Thus $F_N/R_N$ decreases at a logarithmic rate at least $(\alpha-\xi)/2$ up to the first zero of $F_N$ after $K_0$. The ratio tends to infinity at each fixed $u\ge K_0$. Also, for $u\ge0$,
\[
 |F_N(u)|\le C_0(1+u)e^{\sqrt{|q_N|}u}.
\]
By~\eqref{eq:rare} this bound divided by $R_N(u)$ tends to zero at $u=H_N-w$ for every fixed $w$. Consequently there is a unique crossing on this positive interval. It tends to infinity, is unchanged for any other sufficiently large fixed $K_0$ on a tail, and satisfies $H_N-\widehat U_N\to\infty$.

\partproof{Step 4. The first phase zero.}
In the simple case $\widetilde F_N$ is constant in time and tends to $C_*>0$. In the double case we need two estimates because the contour coefficient errors may multiply large functions. Consider any sequence $u\to\infty$ with $K_0\le u\le\widehat U_N$. Pass to a subsequence so that $F_N(u)$ is bounded or tends to infinity.
\begin{itemize}
\item If $F_N(u)$ is bounded then $q_N>0$ eventually. Indeed, at $q_N\le0$ we have $s_{q_N}(u)\ge u$ and $c_{q_N}(u)/s_{q_N}(u)\le1/u+\sqrt{|q_N|}$. For $q_N>0$, boundedness requires $s_{q_N}(u)$ bounded and $c_{q_N}(u)\to-1$, since the first zero after $K_0$ is $\pi/\sqrt{q_N}-C_*/A_*+o(1)$ and $u\to\infty$. Thus on any bounded set of shifts $v$,
\begin{equation}\label{eq:shortshift}
 \widetilde F_N(u+v)=F_N(u)-A_*v+o(1),\qquad
 \widetilde F_N'(u+v)=-A_*+o(1).
\end{equation}
The same formulas hold with $F_N$ on the left, and also in the simple case with $A_*=0$.
\item If $F_N(u)\to\infty$, then $c_{q_N}(u)=o(s_{q_N}(u))$ by the same bounds. Hence
\begin{equation}\label{eq:largeshift}
 \widetilde F_N(u+v)/F_N(u)\to1,\qquad
 \widetilde F_N'(u+v)/F_N(u)\to0
\end{equation}
uniformly for bounded $v$. Indeed these limits hold at $v=0$ and the shifted equation has coefficient $q_N\to0$.
\end{itemize}

Fix $\eta>0$. If $U_N\le\widehat U_N-\eta$ along a subsequence, then $U_N\to\infty$ and
\[
 R_N(U_N)\le e^{-(\alpha-\xi)\eta/2} F_N(U_N)
\]
by Step~3. In the bounded case $F_N(U_N)$ stays away from zero. For a double root this follows from~\eqref{eq:shortshift} and $F_N(U_N+\eta)>0$, and for a simple root from $C_*>0$. Equations~\eqref{eq:shortshift}--\eqref{eq:largeshift} at $v=0$ now contradict~\eqref{eq:weightedbalance} at the hit in both cases.

If $U_N\ge\widehat U_N+\eta$ along a subsequence, use~\eqref{eq:weightedbalance} at $\widehat U_N+\eta$. Since $R_N(\widehat U_N)=F_N(\widehat U_N)$, the bounded case gives the weighted phase
\[
 -A_*\eta-\big(e^{(\alpha-\xi)\eta}-1\big)F_N(\widehat U_N)+o(1),
\]
strictly negative for large $N$. In the unbounded case dividing by $F_N(\widehat U_N)$ gives the negative limit $1-e^{(\alpha-\xi)\eta}$. This proves $U_N=\widehat U_N+o(1)$. At the hit $R_N(U_N)\sim F_N(\widehat U_N)$. The differentiated estimates~\eqref{eq:shortshift} and~\eqref{eq:largeshift} with $u=\widehat U_N$, $v=U_N-\widehat U_N$ in~\eqref{eq:weightedbalance} give the relative velocity in~\eqref{eq:rareformula}.
\end{proof}

\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.


\begin{thebibliography}{99}
\bibitem{AS}
D.~Aldous and L.~Shepp, \href{https://doi.org/10.1080/15326348708807067}{The least variable phase type distribution is Erlang},
Comm. Statist. Stochastic Models \textbf{3} (1987), 467--473.
\bibitem{Anidel}
M.~Anikushin, Frequency theorem and inertial manifolds for neutral delay equations,
\href{https://arxiv.org/abs/2003.12499v7}{arXiv:2003.12499v7}.
\bibitem{BarPH}
R.~Barritz, Testing bounds on Markov path length with exponential deadlines,
\href{https://hexagonmath.org/2612.07304v1}{Hexagon 2612.07304v1} (2026).
\bibitem{BdlL}
D.~Blazevski and R.~de la Llave, Localized stable manifolds for whiskered tori in coupled map lattices with decaying interaction,
\href{https://arxiv.org/abs/1307.2374v1}{arXiv:1307.2374v1}.
\bibitem{BuHa}
G.~Buza and G.~Haller, Existence of spectral submanifolds in time delay systems,
\href{https://arxiv.org/abs/2512.22062v1}{arXiv:2512.22062v1}.
\bibitem{CL}
S.~N.~Chandler-Wilde and M.~Lindner,
\href{https://www.personal.rdg.ac.uk/~sms03snc/FC_JFA.pdf}{Sufficiency of Favard's condition for a class of band-dominated operators on the axis},
preprint (2007).
\bibitem{Chen}
D.~Chen, Existence and regularity of invariant graphs for cocycles in bundles, partial hyperbolicity case,
\href{https://arxiv.org/abs/1903.07483v2}{arXiv:1903.07483v2}.
\bibitem{CLMM}
H.~Cossette, D.~Landriault, E.~Marceau and K.~Moutanabbir,
\href{https://doi.org/10.66573/001c.127583}{Moment-based approximation with mixed Erlang distributions},
Variance \textbf{10} (2017), 166--182.
\bibitem{Duan}
C.~Duan, T.~Nishikawa, D.~Eroglu and A.~E.~Motter, Network structural origin of instabilities in large complex systems,
\href{https://arxiv.org/abs/2207.07680v2}{arXiv:2207.07680v2}.
\bibitem{Fenichel}
N.~Fenichel, \href{https://doi.org/10.1016/0022-0396(79)90152-9}{Geometric singular perturbation theory for ordinary differential equations},
J. Differential Equations \textbf{31} (1979), 53--98.
\bibitem{Guo}
C.-H.~Guo, On algebraic Riccati equations associated with $M$-matrices,
\href{https://arxiv.org/abs/1212.6461v1}{arXiv:1212.6461v1}.
\bibitem{GY}
C.-H.~Guo and B.~Yu,
\href{https://uregina.ca/~chguo/TJM_GuoYu0412.pdf}{A convergence result for matrix Riccati differential equations associated with $M$-matrices},
Taiwanese J. Math. \textbf{19} (2015), 77--89. Numbering in the linked author manuscript.
\bibitem{HK}
F.~Hummel and C.~Kuehn, Slow manifolds for infinite-dimensional evolution equations,
\href{https://arxiv.org/abs/2008.10700v1}{arXiv:2008.10700v1}.
\bibitem{HLW}
Y.~Huang, J.~Li and L.~Wang, On the sharpness of the $C^1$-norm threshold for perturbations in the normally hyperbolic invariant manifold theorem---a toy model perspective,
\href{https://arxiv.org/abs/2608.04862v1}{arXiv:2608.04862v1}.
\bibitem{KdlL}
F.~Kogelbauer and R.~de la Llave, Existence and regularity of stable resonant spectral submanifolds and linearization maps,
\href{https://arxiv.org/abs/2609.18236v2}{arXiv:2609.18236v2}.
\bibitem{KMW}
D.~Kong, J.~E.~Massetti and L.~Wang, Quantitative persistence and regularity of invariant graphs for dissipative twist maps,
\href{https://arxiv.org/abs/2610.35068v1}{arXiv:2610.35068v1}.
\bibitem{KZ}
A.~Kostianko and S.~Zelik, \href{https://doi.org/10.1007/s10884-020-09913-9}{Kwak transform and inertial manifolds revisited},
J. Dynam. Differential Equations \textbf{34} (2022), 2975--2995.
\bibitem{KM}
C.~Kuehn and F.~Murphy, Emergent higher-order structure from fast adaptive networks,
\href{https://arxiv.org/abs/2603.19382v1}{arXiv:\allowbreak 2603.19382v1}.
\bibitem{KMS}
C.~Kuehn, F.~Murphy and J.-E.~Sulzbach, Compatibility of higher-order slow-manifold reduction and continuum limits in adaptive networks,
\href{https://arxiv.org/abs/2606.12607v1}{arXiv:2606.12607v1}.
\bibitem{KS}
C.~Kuehn and J.-E.~Sulzbach, Renormalized invariant manifolds,
\href{https://arxiv.org/abs/2609.37005v1}{arXiv:2609.37005v1}.
\bibitem{LN}
G.~Latouche and G.~T.~Nguyen, Analysis of fluid flow models,
\href{https://arxiv.org/abs/1802.04355v1}{arXiv:1802.04355v1}.
\bibitem{LuTransfer}
H.~Lu, Mode transfer and entry--exit laws for coupled slow--fast systems with spectral crossings,
\href{https://hexagonmath.org/2612.09038v1}{Hexagon 2612.09038v1} (2026).
\bibitem{Mag}
M.~Maghenem, E.~Panteley and A.~Lor\'ia,
Singular-perturbations-based analysis of dynamic consensus in directed networks of heterogeneous nonlinear systems,
\href{https://arxiv.org/abs/2205.15646v1}{arXiv:2205.15646v1}.
\bibitem{MalSab}
V.~Malygina and T.~Sabatulina,
\href{https://doi.org/10.14232/ejqtde.2016.1.116}{On oscillation of solutions of differential equations with distributed delay},
Electron. J. Qual. Theory Differ. Equ. (2016), No.~116, 1--15.
\bibitem{MKG}
A.~Mironchenko, C.~Kawan and J.~Gl\"uck, Nonlinear small-gain theorems for input-to-state stability of infinite interconnections,
\href{https://arxiv.org/abs/2007.05705v4}{arXiv:2007.05705v4}.
\bibitem{NM}
T.~Nishikawa and A.~E.~Motter, Synchronization is optimal in non-diagonalizable networks,
\href{https://arxiv.org/abs/cond-mat/0605619v2}{arXiv:cond-mat/0605619v2}.
\bibitem{Nuss}
R.~D.~Nussbaum, \href{https://doi.org/10.1016/0024-3795(86)90233-8}{Convexity and log convexity for the spectral radius},
Linear Algebra Appl. \textbf{73} (1986), 59--122.
\bibitem{OCph}
C.~A.~O'Cinneide,
\href{https://doi.org/10.1214/aoap/1177005935}{Phase-type distributions and majorization},
Ann. Appl. Probab. \textbf{1} (1991), 219--227.
\bibitem{ORS}
R.~I.~Oliveira, G.~H.~Reis and L.~M.~Stolerman, Interacting diffusions on sparse graphs, hydrodynamics from local weak limits,
\href{https://arxiv.org/abs/1812.11924v2}{arXiv:1812.11924v2}.
\bibitem{Pit}
M.~Pituk and J.~I.~Stavroulakis, \href{https://doi.org/10.1016/j.jmaa.2021.125789}{The first positive root of the fundamental solution is an optimal oscillation bound for linear delay differential equations},
J. Math. Anal. Appl. \textbf{507} (2022), 125789.
\bibitem{SW}
A.~Sorrentino and L.~Wang, On the destruction of invariant Lagrangian graphs for conformal symplectic twist maps,
\href{https://arxiv.org/abs/2504.06773v2}{arXiv:2504.06773v2}.
\bibitem{Stark}
J.~Stark, \href{https://doi.org/10.1017/S0143385799126555}{Regularity of invariant graphs for forced systems},
Ergodic Theory Dynam. Systems \textbf{19} (1999), 155--199.
\bibitem{Zelik}
S.~Zelik, Inertial manifolds and finite-dimensional reduction for dissipative PDEs,
\href{https://arxiv.org/abs/1303.4457v1}{arXiv:1303.4457v1}.
\end{thebibliography}
\end{document}